\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,top=26mm,bottom=26mm,left=27mm,right=27mm,headsep=7mm,footskip=7mm]{geometry}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}

\definecolor{inkblue}{HTML}{1E4767}
\definecolor{inkgreen}{HTML}{106055}
\definecolor{inkamber}{HTML}{9A5B13}
\definecolor{softblue}{HTML}{EBF2F7}
\definecolor{softgreen}{HTML}{E8F3F0}
\definecolor{slate}{HTML}{4A5568}
\definecolor{plotblue}{HTML}{2A6496}
\definecolor{plotamber}{HTML}{B86A12}

\tikzset{
  every picture/.style={>={Latex[length=2mm,width=1.5mm]},line width=0.6pt,font=\small},
  sys/.style={circle,draw=slate,fill=white,inner sep=0pt,minimum size=6.8mm,font=\footnotesize},
  measured/.style={sys,draw=slate!70,fill=slate!18},
  dropped/.style={sys,draw=slate!70,densely dashed,text=slate!80},
  pairbox/.style={draw=inkgreen,fill=softgreen,rounded corners=2.5pt,line width=0.9pt}}

\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkgreen,urlcolor=inkblue,
  pdftitle={Constrained de Finetti theorems for general probabilistic theories},
  pdfauthor={Julius A. Zeiss, Aabhas Gulati},pdfdisplaydoctitle]{hyperref}
\usepackage{bookmark}

\allowdisplaybreaks[1]
\setlist[enumerate]{itemsep=2pt,topsep=4pt}
\setlist[itemize]{itemsep=2pt,topsep=4pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\newtheorem{example}[lemma]{Example}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}

\newcommand{\minT}{\mathbin{\dot\otimes}}
\newcommand{\maxT}{\mathbin{\hat\otimes}}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\id}{\mathrm{id}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\conv}{\operatorname{conv}}

\newcommand{\aff}{\operatorname{aff}}
\newcommand{\spanof}{\operatorname{span}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\sign}{\operatorname{sign}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Prod}{\mathcal P}
\newcommand{\SDP}{\mathrm{SDP}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}

\title[Constrained de Finetti theorems]{Constrained de Finetti theorems for\\ general probabilistic theories}
\author[J.~A.~Zeiss]{Julius A. Zeiss}
\address[J.~A.~Zeiss]{Institute for Quantum Information, RWTH Aachen University, \newline Aachen, Germany}
\email{jzeiss@physik.rwth-aachen.de}
\author[A.~Gulati]{Aabhas Gulati}
\address[A.~Gulati]{Networks and Optimization, Centrum Wiskunde \& Informatica, \newline Amsterdam, The Netherlands}
\date{30 December 2026}

\begin{document}

\begin{abstract}
De Finetti theorems approximate a small part of a permutation-invariant state by mixtures of product states.
In applications such as approximate quantum error correction, these products must satisfy constraints. We
prove a finite de Finetti theorem in which they do, for arbitrary finite-dimensional state spaces and closed
convex constraints that at least one product state satisfies. Consider a symmetric extension to $m$ copies of
$A$ and $n\ge m$ copies of $B$ in which each pair $AB$ satisfies the constraint conditioned on local
measurements of the other copies. For fixed $k$ and fixed dimensions the state of $AB_1\cdots B_k$ has
distance $O(1/n+\omega(1/\sqrt{mn}))$ from a mixture of products $a\otimes b^{\otimes k}$ in which every pair
$(a,b)$ satisfies the constraint. Here $\omega(t)$ measures how far a product that violates the constraint by
$t$ can be from those that satisfy it. In general neither term can be improved. This settles two open
questions. For constraints that couple the two systems, only convergence was known in general. We obtain
rates, namely powers of $1/(mn)$ for quantum systems with semidefinite constraints. For linear equations that
hold for each copy conditioned on all others, we regard the constrained sets as state spaces of other general
probabilistic theories. No constraint is then left, the second term vanishes, and a new argument with a
barrier function gives the optimal rate $1/n$ already for extensions of one system, instead of the previous
general bound $1/\sqrt n$. In particular, the semidefinite programs of Berta, Borderi, Fawzi and Scholz for
error correction have a relative error of order $1/n$, uniformly in the channel's output dimension. All
theorems, propositions, lemmas and corollaries are formally verified in Lean.
\end{abstract}

\maketitle

\begingroup
\small
\tableofcontents
\endgroup

\section{Introduction}\label{sec:intro}

\subsection{Two open questions}\label{sec:questions}

Many problems in quantum information theory are constrained bilinear optimization problems~\cite{BBFS}. The task is to
optimize a function $f(a,b)$, which is affine in each argument, over all states $a$ of a system $A$ and $b$ of a
system $B$ that satisfy certain constraints. In approximate quantum error correction, for example, $a$ is an
encoder, $b$ is a decoder, and $f(a,b)$ is the fidelity with which they protect quantum information against a
given noisy channel. The constraints say that $a$ and $b$ are the Choi matrices of quantum channels. Such problems
also occur outside quantum theory. A quadratic polynomial $p$ on a compact convex set $K$ can be written as
$p(z)=f(z,z)$ with a function $f$ that is affine in each argument. Minimizing $p$ over $K$ then means minimizing
$f(a,b)$ over all $a,b\in K$ with $a=b$~\cite{PLG}. Since $a$ and $b$ vary at the same time, such problems are in
general not convex.

Symmetric extensions provide a hierarchy of convex relaxations~\cite{DPS,BBFS}. At level $n$ the product state
$a\otimes b$ is replaced by a state of $AB_1\cdots B_n$ that is invariant under permutations of
$B_1,\dots,B_n$, and the constraints are imposed on this state. We call this a \emph{one-sided} extension. In a
\emph{two-sided} extension there are several copies of $A$ as well. The optimal value at each level is a bound
for the original problem. By a de Finetti theorem the marginal on $AB_1$ is close to a mixture of product states
$a\otimes b$ if $n$ is large. For a problem with constraints we need more: every product state in the mixture
has to satisfy the constraints. We call such a statement a \emph{constrained de Finetti theorem}. It implies that the bounds
become exact as $n\to\infty$.

Berta, Borderi, Fawzi and Scholz~\cite{BBFS} proved a constrained de Finetti theorem for linear equality
constraints on $a$ and on $b$. The error at level $n$ is of order $1/\sqrt n$, and the theorem yields a
convergent hierarchy of semidefinite programs for approximate quantum error correction. Such constraints are called
\emph{local}, because each restricts only one system. A \emph{global} constraint, such as $a=b$, couples the two
systems~\cite{ZKSP,PlavalaTomography}. Two questions have remained open.

\begin{enumerate}[label=(Q\arabic*),leftmargin=3em]
\item \emph{Is there a finite de Finetti theorem for global constraints?} Suppose that a code is part of a larger
      computation. Its input is then not known, and we need a bound on the error for the worst input. Such a bound is
      a global constraint, because it couples the encoder and the decoder. For global constraints, symmetric
      extensions are known to converge as $n\to\infty$~\cite{PLG,Comment,PlavalaTomography}, but in general no
      convergence rate is known. The proofs for local constraints measure some of the copies and replace the
      conditional state of $AB_1$ by the product of its marginals. This product still satisfies the local constraints,
      but in general it violates global ones. A finite theorem for global constraints is named as an open problem
      in~\cite[Section~7.2]{ZKSP} and~\cite[Section~V]{PlavalaTomography}, see also~\cite[Section~5]{BBFS}.
\item \emph{What is the optimal convergence rate for local constraints?} Without constraints the error is of order
      $1/n$~\cite{CKMR,NOP,CJYZ}. With local constraints the known general bounds for one-sided extensions are of
      order $1/\sqrt n$~\cite{BBFS,ZKSP,KZ}, and it is asked in~\cite[Section~8]{KZ} whether this is optimal.
\end{enumerate}

We answer both questions with one finite de Finetti theorem (Theorem~\ref{thm:main}). It holds for every closed convex
constraint that is satisfied by at least one product state, and for all finite-dimensional state spaces. For global
constraints it gives a convergence rate that depends on the constraint and is a power of $1/n$ for quantum systems with
semidefinite constraints.

For local constraints the optimal rate of one-sided extensions depends on the type of the constraints and on how
they are imposed. It is $1/n$, as without constraints, for linear equality constraints that hold conditioned on
all other systems, that is, for every outcome of local measurements on these systems. This is the case
in~\cite{ZKSP,KZ} and in the semidefinite programs of~\cite{BBFS}. The optimal rate is only $1/\sqrt n$ for
inequality constraints, and also for equality constraints if $A$ is discarded before the constraint on $B$ is
imposed, as in the de Finetti theorem of~\cite{BBFS}.

The rate $1/n$ requires other mixtures than those in~\cite{BBFS,ZKSP,KZ}. The latter consist of products of conditional
states and have the same marginals on $A$ and on $B$ as the given state. For mixtures with this property the rate
$1/\sqrt n$ is optimal, even without constraints (Proposition~\ref{prop:marginals}). Our mixtures preserve only the
marginal on~$A$. Table~\ref{tab:comparison} compares our results with earlier ones on symmetric extensions.
Sum-of-squares hierarchies impose additional positivity conditions, and their optimal values can converge faster
(Section~\ref{sec:related}). Our bounds do not need such conditions. They hold for every state that has a symmetric
extension with the given constraints, and for arbitrary convex state spaces.

\begin{table}[htbp]
\caption{Comparison with earlier results on symmetric extensions with constraints, for $m$ copies of $A$ and
$n\ge m$ copies of $B$ in fixed dimensions. The local constraints hold conditioned on all other systems.}
\label{tab:comparison}
\centering
\small
\setlength{\tabcolsep}{5.5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{37mm}>{\raggedright\arraybackslash}p{53mm}>{\raggedright\arraybackslash}p{56mm}@{}}
\toprule
Problem & Known before & This paper\\
\midrule
Global constraints &
  convergence without a rate~\cite{PLG,Comment,PlavalaTomography} &
  convergence rate for every closed convex constraint, a power of $1/(mn)$ for semidefinite constraints on
  quantum systems, optimal (Theorem~\ref{thm:main}, Proposition~\ref{prop:sharp})\\
\addlinespace[4pt]
Local equality constraints &
  one-sided $n^{-1/2}$~\cite{BBFS,ZKSP,KZ}, two-sided $\sqrt{\log n}/n$~\cite{KZ}, and $n^{-1}$ if the
  constraints say that $a$ and $b$ are fixed points of channels~\cite[Section~5.5]{ZBPPT} &
  $n^{-1}$ for all linear equality constraints and all state spaces, one-sided and two-sided, optimal
  (Proposition~\ref{prop:onesided}, Corollary~\ref{cor:quantum})\\
\addlinespace[4pt]
Local inequality constraints &
  one-sided $n^{-1/2}$~\cite{ZKSP} &
  $(mn)^{-1/2}$, optimal (Proposition~\ref{prop:coupled}, Example~\ref{ex:local-inequalities})\\
\addlinespace[4pt]
Semidefinite programs for error correction &
  additive error of order $n^{-1/2}$ with a factor that is polynomial in the
  dimensions~\cite[Theorem~4.8]{BBFS}, see Section~\ref{sec:related} for the order $n^{-1}$ &
  relative error of order $n^{-1}$, uniformly in the output dimension of the channel
  (Corollary~\ref{cor:coding})\\
\addlinespace[4pt]
The same, but the decoders are only required to have independent and maximally mixed inputs &
  open~\cite[Section~5]{BBFS} &
  convergence with the optimal rate $n^{-1/2}$, also for general linear equality constraints
  (Propositions~\ref{prop:two-copies} and~\ref{prop:weak})\\
\addlinespace[4pt]
Semidefinite programs for the worst-case error of a code &
  a constraint on the marginal only~\cite[Appendix~C]{BBFS}, which is not sufficient for convergence
  (Proposition~\ref{prop:marginal-only}) &
  error of order $n^{-1/2}$ if the constraint holds conditioned on the other copies
  (Corollary~\ref{cor:worst-case})\\
\addlinespace[4pt]
Polynomial constraints on one system &
  convergence without a rate~\cite{PLG,Comment,PlavalaTomography} &
  a power of $1/N$ for $N$ copies of a quantum system (Proposition~\ref{prop:polynomial})\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Constrained sets as state spaces}\label{sec:principle}

Constraints are the reason why we work with arbitrary state spaces. A set of quantum states that is defined by
constraints is in general not the state space of a quantum system. An example is the set of quantum channels,
represented by their Choi matrices. However, this set is compact and convex, and every compact convex set is the
state space of a \emph{general probabilistic theory}~\cite{Plavala2023}. The following idea runs through
this paper:
\begin{quote}
 \emph{We regard a constrained set of states as a state space in its own right.}
\end{quote}
The constraint is then part of the state space, and a de Finetti theorem for arbitrary state spaces applies
directly. We use this in three places.
\begin{itemize}
\item \emph{Global constraints.} The states of $AB$ that satisfy a global constraint form a state space $K_C$. We
      regard $AB_1$ as one system with this state space, and we extend this system by further copies of $A$ and
      $B$ (Definition~\ref{def:extension}).
\item \emph{Local constraints.} The states $a$ and $b$ that satisfy local constraints form two state spaces. If
      they replace the original state spaces of $A$ and $B$, then no constraint is left
      (Section~\ref{sec:onesided}).
\item \emph{Polynomial constraints.} The permutation-invariant states of several copies of a system form a state
      space on which polynomial constraints are linear (Sections~\ref{sec:one-block} and~\ref{sec:polynomial}).
\end{itemize}

The infinite limit $n\to\infty$ shows the idea in its simplest form (Section~\ref{sec:limit}). We regard $AB_1$ as one
system with state space $K_C$ and consider compatible extensions to any number of further copies of $B$. By the de
Finetti theorem without constraints, they are mixtures of product states $q(b)\otimes b^{\otimes n}$, where
$q(b)\in K_C$ is a state of $AB_1$ and therefore satisfies the constraint. Permutation invariance forces $q(b)$ to be a
product $a(b)\otimes b$. Hence every product state in the mixture satisfies the constraint, and it suffices to extend
one of the two systems. In contrast, linear programming hierarchies of Sherali--Adams type use products of
constraints on both systems~\cite{SheraliAdams,SheraliTuncbilek,LasserreRLT}.

For finite $n$ the corresponding states of $AB_1$ are only close to product states, and these product states may violate
the constraint. The error then also depends on how far they are from product states that satisfy it. Our main theorem
makes this precise.

\subsection{The main theorem}\label{sec:results}

Let $K_A$ and $K_B$ be state spaces, that is, nonempty compact convex sets of finite dimension. The joint states of
$A$ and $B$ are the elements of the maximal tensor product $K_A\maxT K_B$, which contains all density matrices if
$A$ and $B$ are quantum systems. We measure distances in the base norm $\norm{\cdot}$ of the maximal tensor product.
It describes how well two states can be distinguished by separable measurements, and for quantum states it is at
most the trace norm. In fixed dimensions all norms are equivalent, so the rates do not depend on this choice. The
definitions are given in Section~\ref{sec:setup}.

A \emph{constraint} on the pair $AB$ is a nonempty closed convex set $K_C\subseteq K_A\maxT K_B$. The states in $K_C$
are called \emph{feasible}, and $(a,b)\in K_A\times K_B$ is called a \emph{feasible pair} if the product state
$a\otimes b$ is feasible. For example, an inequality $g(a,b)\ge0$ with a function $g$ that is affine in each argument is
given by $K_C=\{q:g(q)\ge0\}$, where $g$ is extended linearly to the tensor product. The bound in Question~(Q1) is given by
a convex function on the tensor product (Section~\ref{sec:coding-worst}).

For an extension it is not enough that the marginal on $AB_1$ is feasible. As an example, consider random signs
with values in $\{-1,1\}$ and the constraint $\E A=\E B$. For independent signs it implies $\E AB=(\E A)^2\ge0$. Now
let $A$ be uniform and $B_1=\dots=B_n=-A$. The marginal on every pair $AB_i$ is feasible, but $\E AB_1=-1$ for all
$n$. Here the constraint holds only on average, and it is violated as soon as the value of $B_2$ is known. We
therefore require that it holds conditioned on the other systems. A \emph{feasible $(m,n)$-extension} is a state of
$A_1\cdots A_mB_1\cdots B_n$ that is invariant under permutations of $A_1,\dots,A_m$ and of $B_1,\dots,B_n$ and for
which the state of $A_1B_1$ is feasible conditioned on every outcome of local measurements on the other systems.
By Lemma~\ref{lem:lift} this means that $A_1B_1$ is regarded as one system with state space $K_C$, as described in
Section~\ref{sec:principle}.

The constraint enters the error through a single function. Let $P_C$ be the set of feasible product states, and
suppose that it is not empty. Let $\omega_C\colon[0,\infty)\to[0,\infty)$ be the smallest concave function such
that
\begin{equation}\label{eq:modulus}
 \dist(a\otimes b,P_C)\le\omega_C\bigl(\dist(a\otimes b,K_C)\bigr)\qquad(a\in K_A,\ b\in K_B).
\end{equation}
In optimization, such an estimate is called an \emph{error bound}~\cite{Pang}. It tells us how far a product state
that almost satisfies the constraint can be from the product states that satisfy it. This is the quantitative
information that is missing for global constraints in the earlier proofs~\cite[Section~7.2]{ZKSP}. We require
concavity because the proof averages over measurement outcomes. We always have $\omega_C(t)\to0$ as $t\to0$
(Lemma~\ref{lem:modulus}), and $\omega_C=0$ if and only if all product states are feasible.

\begin{theorem}[Constrained de Finetti theorem]\label{thm:main}
Let $K_C$ be a constraint on $AB$ with at least one feasible pair. Let $y$ be a feasible
$(m,n)$-extension with $m\le n$, and let $1\le k\le n$. Then there is a probability measure $\mu$ on the
set of feasible pairs such that
\begin{equation}\label{eq:main}
 \Bigl\lVert y_{A_1B_1\cdots B_k}-\int a\otimes b^{\otimes k}\dd\mu(a,b)\Bigr\rVert
 \le c\,\biggl(\frac1n+\omega_C\Bigl(\frac1{\sqrt{mn}}\Bigr)\biggr).
\end{equation}
The constant $c$ depends only on $k$ and on the affine dimension of $K_B$.
\end{theorem}

In words, the marginal of a feasible extension on one copy of $A$ and $k$ copies of $B$ is close to a mixture of product
states $a\otimes b^{\otimes k}$ in which every pair $(a,b)$ is feasible. The first term of the error is present even
without a constraint, and the second term is caused by the constraint. If some product state is not feasible, then
$\omega_C(t)\ge t$ for all small $t$ (Lemma~\ref{lem:modulus}), so for large $n$ the second term is at least as large as
the first one. The first term determines the rate if there is no constraint, and also for local equality constraints,
which can be built into the state spaces (Section~\ref{sec:overview}).

The two terms require different proofs (Section~\ref{sec:proof-idea}). The second term follows from the method of the
earlier papers, in which some of the copies are measured, together with~\eqref{eq:modulus}. Without a constraint this
method only gives the error $(mn)^{-1/2}$. The main difficulty is the rate $1/n$ for one-sided extensions over arbitrary
state spaces. We prove it by a new argument with a barrier function.

For $k=1$ the right-hand side of~\eqref{eq:main} can be replaced by the explicit bound
\begin{equation}\label{eq:explicit}
 \frac{84\,d(d+2)}n+4d\,\omega_C\Bigl(\frac1{\sqrt{mn}}\Bigr),\qquad d=\min\{r_A,r_B\},
\end{equation}
where $r_A$ and $r_B$ are the affine dimensions of $K_A$ and $K_B$. For $k\ge2$ the constant $c$ from our proof grows
quickly with $k$. For quantum states without constraints it can be chosen proportional to
$k$~\cite[Theorem~II.7$'$]{CKMR}, and we do not know whether this is possible in general (Section~\ref{sec:outlook}).
For quantum states the theorem also holds in the trace norm, with a larger constant that still depends only on $k$ and
$r_B$, see~\eqref{eq:norm-comparison}. Appendix~\ref{app:dimension} contains bounds for quantum states that depend only
logarithmically on the dimension, but in general with a smaller power of $1/n$.

In general neither term can be improved. For the first term this is shown by states of two qubits without a
constraint (Example~\ref{ex:singlet}). For the second term, let $\varphi$ be an arbitrary concave and strictly
increasing bijection of $[0,1]$. There is a constraint on two classical systems of fixed size such that $\omega_C$
equals $\varphi$ up to constant factors and, for every fixed $k$, the largest error equals $\varphi((mn)^{-1/2})$ up
to constant factors for all $m\le n$ (Appendix~\ref{app:sharp}).

\subsection{Convergence rates}\label{sec:overview}

We now apply Theorem~\ref{thm:main} to global and to local constraints, which answers the two questions.
Figure~\ref{fig:extensions} shows how the constraints are imposed, and Table~\ref{tab:rates} contains the rates.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=7.6mm,y=9.6mm]
  \newcommand{\panel}[4]{%
    \node[anchor=base] at (#1+1.4,-1.13) {(#2) #3};
    \node[anchor=base] at (#1+1.4,-1.72) {error of order $#4$};}
  \draw[pairbox] (-0.58,-0.5) rectangle (0.58,1.5);
  \node[sys] at (0,1) {$A$};
  \node[sys] at (0,0) {$B_1$};
  \node[measured] at (1.15,0) {$B_2$};
  \node at (2.0,0) {$\cdots$};
  \node[measured] at (2.85,0) {$B_n$};
  \panel{0}{a}{global, one-sided}{n^{-\theta/2}}
  \begin{scope}[xshift=39.2mm]
    \draw[pairbox] (-0.58,-0.5) rectangle (0.58,1.5);
    \node[sys] at (0,1) {$A_1$};
    \node[measured] at (1.15,1) {$A_2$};
    \node at (2.0,1) {$\cdots$};
    \node[measured] at (2.85,1) {$A_m$};
    \node[sys] at (0,0) {$B_1$};
    \node[measured] at (1.15,0) {$B_2$};
    \node at (2.0,0) {$\cdots$};
    \node[measured] at (2.85,0) {$B_n$};
    \panel{0}{b}{global, two-sided}{(mn)^{-\theta/2}}
  \end{scope}
  \begin{scope}[xshift=78.4mm]
    \draw[pairbox] (-0.58,-0.5) rectangle (0.58,0.5);
    \node[measured] at (0,1) {$A$};
    \node[sys] at (0,0) {$B_1$};
    \node[measured] at (1.15,0) {$B_2$};
    \node at (2.0,0) {$\cdots$};
    \node[measured] at (2.85,0) {$B_n$};
    \panel{0}{c}{local equality}{n^{-1}}
  \end{scope}
  \begin{scope}[xshift=117.6mm]
    \draw[pairbox] (-0.58,-0.5) rectangle (0.58,0.5);
    \node[dropped] at (0,1) {$A$};
    \node[sys] at (0,0) {$B_1$};
    \node[measured] at (1.15,0) {$B_2$};
    \node at (2.0,0) {$\cdots$};
    \node[measured] at (2.85,0) {$B_n$};
    \panel{0}{d}{as (c), $A$ discarded}{n^{-1/2}}
  \end{scope}
\end{tikzpicture}%
%
\caption{Four ways to impose a constraint on an extension. The systems in the box satisfy the constraint conditioned
on every outcome of local measurements on the grey systems. (a), (b) A global constraint with the exponent $\theta$
from~\eqref{eq:exponent}. (c) A local equality constraint on $B$ that holds conditioned on all other systems. (d) The
same constraint, but $A$ is discarded before it is imposed. The orders of the error are optimal in the sense of
Table~\ref{tab:rates}.}
\label{fig:extensions}
\end{figure}

\begin{table}[htbp]
\caption{Order of the largest error of feasible $(m,n)$-extensions with $m\le n$ for marginals on one copy of $A$ and a
fixed number of copies of $B$, in fixed dimensions. The local constraints are linear and hold conditioned on all other
systems, and $\theta$ is the exponent from~\eqref{eq:exponent}. Each order is optimal in the sense that it is attained
for a constraint of the given type.}
\label{tab:rates}
\centering
\small
\renewcommand{\arraystretch}{1.25}
\setlength{\tabcolsep}{5.5pt}
\begin{tabular}{@{}lcccll@{}}
\toprule
Constraint & $(1,n)$ & $(n,n)$ & $(m,n)$ & Upper bound & Optimality\\
\midrule
none & $n^{-1}$ & $n^{-1}$ & $n^{-1}$ & Prop.~\ref{prop:onesided} & Ex.~\ref{ex:singlet}\\
local equality & $n^{-1}$ & $n^{-1}$ & $n^{-1}$ &
  Prop.~\ref{prop:onesided}, Lemma~\ref{lem:affine} & Ex.~\ref{ex:singlet}, Prop.~\ref{prop:dephasing}\\
local inequality & $n^{-1/2}$ & $n^{-1}$ & $(mn)^{-1/2}$ &
  Prop.~\ref{prop:coupled} & Ex.~\ref{ex:local-inequalities}\\
global, with exponent $\theta$ & $n^{-\theta/2}$ & $n^{-\theta}$ & $(mn)^{-\theta/2}$ &
  Theorem~\ref{thm:main} & Prop.~\ref{prop:sharp}\\
\bottomrule
\end{tabular}
\end{table}

\smallskip
\noindent\textbf{Global constraints.}
Since $\omega_C(t)\to0$ as $t\to0$, one-sided extensions converge for every closed convex constraint with a feasible
pair. If there is no feasible pair, then there are no feasible extensions for large $mn$
(Proposition~\ref{prop:coupled}(iii)). This contains the asymptotic theorem of Pl\'avala~\cite{PlavalaTomography}, for
which Section~\ref{sec:limit} gives a short direct proof.

The convergence rate in Theorem~\ref{thm:main} is determined by the behaviour of $\omega_C$ near zero. Suppose that
$K_A$, $K_B$ and $K_C$ are semialgebraic, that is, described by finitely many polynomial equations and inequalities.
This includes all quantum systems with linear or semidefinite constraints. Then there are $L\ge0$ and a H\"older
exponent $0<\theta\le1$ such that
\begin{equation}\label{eq:exponent}
 \omega_C(t)\le L\,t^\theta\qquad(t\ge0)
\end{equation}
(Lemma~\ref{lem:modulus}), and the error is $O((mn)^{-\theta/2})$. This is $O(n^{-\theta/2})$ for one-sided extensions
and $O(n^{-\theta})$ for two-sided extensions with $m=n$. For a single inequality $g(a,b)\ge0$ one typically has
$\theta=1$ (Example~\ref{ex:inequality}), and the resulting rate $1/\sqrt n$ for one-sided extensions cannot be improved
(Example~\ref{ex:signs}). This answers Question~(Q1).

In general the exponent depends on the constraint and can be small. For every $j\ge1$ there is a semidefinite constraint
with $\theta=2^{-j}$ for which the rate $(mn)^{-\theta/2}$ is attained (Remark~\ref{rem:matrix}). For semidefinite
constraints of given dimensions there is an explicit, but very small, lower bound for $\theta$
(Section~\ref{sec:modulus}).

\smallskip
\noindent\textbf{Local equality constraints.}
The state spaces $K_A$ and $K_B$ in Theorem~\ref{thm:main} are arbitrary, so local constraints can be built into them,
as described in Section~\ref{sec:principle}. If an extension over the original state spaces, for example a density
matrix, satisfies linear equality constraints on $a$ and on $b$ conditioned on all other systems
(Figure~\ref{fig:extensions}(c)), then it is also an extension over the constrained state spaces
(Lemma~\ref{lem:affine}). No constraint is left, and Theorem~\ref{thm:main} with $\omega_C=0$ gives the rate $1/n$
already for one-sided extensions. This rate is optimal, and two-sided extensions do not improve it. For quantum states
the bound~\eqref{eq:explicit} with $\omega_C=0$ also holds in the trace norm (Corollary~\ref{cor:quantum}).

It is essential that the constraints hold conditioned on all other systems. If $A$ is discarded first
(Figure~\ref{fig:extensions}(d)), then the constraint on $b$ is only required conditioned on the other copies of $B$.
This is a constraint on the pair $AB$ with $\omega_C(t)=O(t)$. For one-sided extensions Theorem~\ref{thm:main} gives the
rate $1/\sqrt n$ in this case, and this rate cannot be improved (Example~\ref{ex:signs}).

\smallskip
\noindent\textbf{Local inequality constraints.}
Linear inequality constraints behave differently. An extension over the original state spaces that satisfies them
conditioned on all other systems is in general not an extension over the constrained state spaces. The rates are then
those of a global constraint with exponent $\theta=1$, that is, $1/\sqrt n$ for one-sided extensions
(Example~\ref{ex:local-inequalities}). This answers Question~(Q2).

\smallskip
\noindent\textbf{Several copies of both systems.}
In Theorem~\ref{thm:main} one copy of $A$ is retained in the marginal. The following version covers any number of
retained copies of both systems and does not require $m\le n$.

\begin{theorem}[Several copies of both systems]\label{thm:copies}
Let $K_C$ be a constraint on $AB$ with at least one feasible pair. Let $y$ be a feasible $(m,n)$-extension, and
let $1\le j\le m$ and $1\le k\le n$. Then there is a probability measure $\mu$ on the set of feasible pairs such
that
\begin{equation}\label{eq:both}
\begin{split}
 &\Bigl\lVert y_{A_1\cdots A_jB_1\cdots B_k}-\int a^{\otimes j}\otimes b^{\otimes k}\dd\mu(a,b)\Bigr\rVert\\
 &\hspace{6em}\le c\,\biggl(\frac{j-1}m+\frac{k-1}n+\frac1{\max\{m,n\}}
 +\omega_C\Bigl(\frac1{\sqrt{mn}}\Bigr)\biggr).
\end{split}
\end{equation}
The constant $c$ depends only on $j$ and $k$ and on the affine dimensions of $K_A$ and $K_B$.
\end{theorem}

For $j=1$ and $m\le n$ this is the bound of Theorem~\ref{thm:main}, where the constant does not depend on the
dimension of $K_A$. The first two terms are present if several copies of one system are retained. They occur already for
classical systems without constraints, because drawing without replacement differs from drawing with
replacement~\cite{DiaconisFreedman}. For quantum states without constraints and $j+k\ge3$ the order $(j-1)/m+(k-1)/n$
is known~\cite[Proposition~3]{ZBPPT}. For fixed $j$ and $k$ the order of the right-hand side of~\eqref{eq:both} is optimal
(Example~\ref{ex:additional}). Some of the four terms can be redundant. For example, the third term is at most the sum of
the first two if $j+k\ge3$. Table~\ref{tab:copies} contains the resulting orders.

\begin{table}[htbp]
\caption{Order of the largest error of feasible $(m,n)$-extensions, depending on the retained copies, for all $m$ and $n$
in fixed dimensions. \emph{Several} means a fixed number greater than one. The local equality constraints hold
conditioned on all other systems, and $\theta=1$ includes local inequality constraints. The orders are optimal in the
sense of Table~\ref{tab:rates} (Theorem~\ref{thm:copies}, Lemma~\ref{lem:affine},
Example~\ref{ex:additional}).}
\label{tab:copies}
\centering
\small
\renewcommand{\arraystretch}{1.25}
\setlength{\tabcolsep}{7pt}
\begin{tabular}{@{}lccc@{}}
\toprule
 & no constraint or & \multicolumn{2}{c}{global, with exponent $\theta$}\\
\cmidrule(l){3-4}
Retained copies & local equality & $\theta=1$ & general $\theta$\\
\midrule
one of $A$, one of $B$ & $\max\{m,n\}^{-1}$ & $(mn)^{-1/2}$ & $(mn)^{-\theta/2}$\\
one of $A$, several of $B$ & $n^{-1}$ & $n^{-1}+(mn)^{-1/2}$ & $n^{-1}+(mn)^{-\theta/2}$\\
several of $A$, one of $B$ & $m^{-1}$ & $m^{-1}+(mn)^{-1/2}$ & $m^{-1}+(mn)^{-\theta/2}$\\
several of $A$, several of $B$ & $\min\{m,n\}^{-1}$ & $\min\{m,n\}^{-1}$ &
  $\min\{m,n\}^{-1}+(mn)^{-\theta/2}$\\
\bottomrule
\end{tabular}
\end{table}

\smallskip
\noindent\textbf{Copies of a single system.}
The usual de Finetti theorem for permutation-invariant states of $N$ copies of a single system is a special case of
Theorem~\ref{thm:main}. We divide the copies into two groups of about the same size and use the constraint
$K_C=\{q:q_A=q_B\}$ that both marginals are equal. The feasible pairs are the pairs $(z,z)$, and $\omega_C(t)\le2t$.
For every state space, the marginal on a fixed number $k$ of copies is therefore close to a mixture of the states
$z^{\otimes k}$ with an error of order $1/N$, as in the classical theorem of Diaconis and
Freedman~\cite{DiaconisFreedman}. The companion paper~\cite{ZAG} contains a direct proof with an explicit constant. The
rate $1/N$ is optimal for every state space with more than one point (Section~\ref{sec:polynomial}).

\subsection{Applications}\label{sec:applications}

We apply Theorem~\ref{thm:main} and its proof to two hierarchies from the literature.

\smallskip
\noindent\textbf{Approximate quantum error correction (Section~\ref{sec:coding}).}
Consider codes that encode an $M$-dimensional system into the input system $\bar A$ of a noisy channel. Let $F^*$ be
the optimal entanglement fidelity, and let $\SDP_n$ be the upper bound at level $n$ of the hierarchy in~\cite{BBFS}.
The encoder and the decoder satisfy local equality constraints that hold conditioned on all other systems, so the
convergence rate is $1/n$. Our proof even bounds the relative error. With the dimension $d_{\bar A}$ of $\bar A$ we
obtain
\[
 0\le\frac{\SDP_n-F^*}{F^*}\le\frac{42\,d(d+2)}{n},\qquad d=M^2(d_{\bar A}^2-1).
\]
This bound does not depend on the output dimension of the channel (Corollary~\ref{cor:coding}). For the completely
dephasing channel in dimension $M^2$ the relative error is exactly $(M-1)/n$ (Proposition~\ref{prop:dephasing}), so the
rate $1/n$ is optimal.

As in Section~\ref{sec:overview}, the rate depends on how the constraint on the decoder is imposed. If the encoder is
discarded first, which suffices for the de Finetti theorem in~\cite{BBFS}, then the error for the same channel with
$M=2$ is of order $1/\sqrt n$. The hierarchy converges at this rate even if one only
requires that the inputs of the $n$ decoders are independent and maximally mixed (Proposition~\ref{prop:weak}). This is a
special case of a result on general linear equality constraints, which answers a question from~\cite[Section~5]{BBFS}
(Proposition~\ref{prop:two-copies}).

The error of a code for the worst input, as in Question~(Q1), is described by the diamond norm~\cite[Appendix~C]{BBFS}. We
impose a bound on this error as a global constraint that holds conditioned on the other copies. This gives a hierarchy of
semidefinite programs whose values converge to the smallest worst-case error of a code, with an error of at most
$d(d+1)/\sqrt n$ (Corollary~\ref{cor:worst-case}). If the constraint is only imposed on the marginal, as in~\cite{BBFS}, then
the values converge to $1-F^*$ instead, which can be strictly smaller (Proposition~\ref{prop:marginal-only}).

\smallskip
\noindent\textbf{Polynomial constraints (Section~\ref{sec:polynomial}).}
Permutation-invariant states of $N$ copies of a state space $K$ provide a hierarchy of relaxations for the minimization
of a polynomial over $K$~\cite{PLG}. Without constraints the convergence rate is $1/N$. With polynomial constraints the
error is $O(N^{-\theta})$, where $\theta$ is the exponent in an inequality analogous to~\eqref{eq:exponent}
(Proposition~\ref{prop:polynomial}). For $K=K_A\times K_B$ this covers inequalities that are polynomial in the states of
two systems and answers a further question from~\cite[Section~V]{PlavalaTomography}.

\subsection{Outline of the proof}\label{sec:proof-idea}

The proof of Theorem~\ref{thm:main} has two parts.

\smallskip
\noindent\textbf{First part: measure and repair (Section~\ref{sec:coupled}).}
As in the earlier proofs~\cite{BBFS,ZKSP,KZ}, which build on~\cite{BCY,BrandaoHarrow}, we measure some of the copies.
Conditioned on the outcome, the remaining systems still satisfy the constraint, and on average their state is close to a
product state $a\otimes b^{\otimes k}$. By~\eqref{eq:modulus} we can replace $(a,b)$ by a feasible pair. This gives an
error of order $\delta+\omega_C(\delta)$ with $\delta=(mn)^{-1/2}$. If some product state has distance at least $\delta$
from $K_C$, then $\delta\le\omega_C(\delta)$ by Lemma~\ref{lem:modulus}, and the theorem follows.

\smallskip
\noindent\textbf{Second part: the rate $1/n$ (Section~\ref{sec:onesided}).}
Otherwise the distance of every product state from the feasible ones is at most $\omega_C(\delta)$, and we can first
ignore the constraint. It remains to improve the error $\delta$ to $1/n$ for extensions without constraints. The
mixtures from the first part are not sufficient for this, because they consist of products of conditional states and
preserve both marginals of $y_{A_1B_1}$. Already for two qubits, all mixtures of product states with this property can
have a distance of order $1/\sqrt n$ from $y_{A_1B_1}$ (Proposition~\ref{prop:marginals}).

For the rate $1/n$ we therefore give up the marginal on $B$ and use a different proof. The usual proofs for quantum
states~\cite{CKMR,NOP} rely on the symmetric subspace, which is not available for general state spaces. We instead
measure the copies of $B$ one after the other and follow the conditional state of $A$. In the first part we use that the
mean squared change of this state in each step is at least of the order of the squared error. Since the total change is
bounded, this gives the rate $1/\sqrt n$. Now we measure the change with a barrier function for the cone over $K_A$, a
tool from interior point methods. A trace inequality for the norm defined by its Hessian (Lemma~\ref{lem:trace}) shows
that some measurement of the next copy changes the state of $A$ sufficiently. Since the barrier function is unbounded,
we evaluate it relative to a fixed reference state, so that the total change is again bounded. We use the first half of
the measurements to find a suitable reference state. In the second half the average change in each step is then at least
of the order of the error itself, unless the error is already of order $1/n$. The rate $1/n$ follows by induction
on~$n$.

\smallskip
Theorem~\ref{thm:copies} follows from Theorem~\ref{thm:main} and from a variant of the first part, in which half of the
copies of each system are measured with a fixed measurement (Section~\ref{sec:both}).

\subsection{Related work}\label{sec:related}

\emph{Constrained de Finetti theorems.} An asymptotic theorem for quantum channels was proved by Fuchs, Schack and
Scudo~\cite{FSS}. Finite versions are contained in~\cite{BBFS,YBD}. For local constraints and one-sided extensions,
finite theorems with the rate $1/\sqrt n$ were proved for quantum states in~\cite{BBFS,ZKFB,KZ}, also for more than two
systems~\cite{JSFB}, and for arbitrary convex state spaces in~\cite{ZKSP}, the latter with a constructive rounding
procedure. For two-sided extensions to $n$ copies
of both systems the bound in~\cite{KZ} is of order $\sqrt{\log n}/n$, and Theorem~\ref{thm:main} removes the logarithm.
Hierarchies for global polynomial equality constraints were introduced by Pl\'avala, Ligthart and Gross~\cite{PLG}, and
their convergence was proved in~\cite{Comment}. Pl\'avala~\cite{PlavalaTomography} proved that one-sided extensions
converge for inequality constraints that are affine in one variable and polynomial in the other. We compare this proof
with ours in Section~\ref{sec:limit}. The results on global constraints in these works are asymptotic.
Theorem~\ref{thm:main} provides convergence rates (Section~\ref{sec:one-block}). The constrained de Finetti reductions
of Lancien and Winter~\cite{LancienWinter} are statements of a different kind. They bound a permutation-invariant state
from above, in the operator order, by a multiple of a mixture of product states $\sigma^{\otimes n}$ in which the states
$\sigma$ that violate the constraint have a small weight.

\emph{Symmetric extensions of quantum states.} Quantum de Finetti theorems go back to St{\o}rmer~\cite{Stormer} and to
Hudson and Moody~\cite{HudsonMoody}. The rate $1/n$ without constraints was proved in~\cite{CKMR}, also for one-sided
extensions~\cite[Theorem~II.7$'$]{CKMR}. For one-sided extensions there are further proofs in~\cite{NOP,CJYZ}, which mix
the state with a small amount of noise. This preserves linear equality constraints on $A$, see~\cite{HoogstederRiera}
for quantum channels, but not constraints on~$B$. Jeronimo, Wu and Xu~\cite{JWX} recently improved the dependence on the
dimension. For measurements by local operations and one-way classical communication (one-way LOCC) the dependence is
only logarithmic~\cite{BCY,BrandaoHarrow}. This was recently extended to all LOCC
measurements~\cite{JWXLOCC,BakshiRozos} and to all separable measurements~\cite{JWXLOCC}. In
Appendix~\ref{app:dimension} we prove such bounds with local and with global constraints. The effect of additional
positive partial transpose constraints is studied in~\cite{ZBPPT}. A bound of order $1/n$ for the semidefinite programs
of~\cite{BBFS} in fixed dimensions can also be derived from quantum de Finetti theorems with the correction argument for
quantum channels in~\cite[Section~5.5]{ZBPPT}, but with a constant that grows with the output dimension of the channel.

\emph{General probabilistic theories.} Barrett and Leifer~\cite{BarrettLeifer} and Christandl and Toner~\cite{CT} proved
de Finetti theorems beyond quantum theory, see also~\cite{BrandaoHarrow} for non-signalling distributions. Aubrun,
M\"uller-Hermes and Pl\'avala~\cite{AMHP} proved a version for cones. Christandl and Toner ask whether there is a finite
de Finetti theorem for general convex state spaces. A bound of order $N^{-1/2}$ was given in~\cite{ZKSP}. The optimal
order~$1/N$ follows from Theorem~\ref{thm:main} (Section~\ref{sec:overview}) and is proved directly in the companion
paper~\cite{ZAG}.

\emph{Polynomial optimization.} If the state spaces and the constraint are described by polynomial inequalities, as for
quantum systems with semidefinite constraints, then sum-of-squares hierarchies apply to global constraints as well.
Their error at level $\ell$ is bounded by a power of $1/\ell$~\cite{BaldiMourrain}, and according to the recent
preprint~\cite{ZhaoGan} it is at most of order $\ell^{-2}$ up to logarithmic factors, which is better than the orders in
Table~\ref{tab:rates}. For the transmission of classical messages over a quantum channel, a relative error of order
$\ell^{-2}$ is proved in~\cite{TaTran}. These hierarchies are based on positive semidefinite moment matrices, whereas
Theorem~\ref{thm:main} only uses permutation invariance and the constraint and holds for arbitrary convex state spaces.
Wang~\cite{Wang} considers polynomial problems that are affine in one group of variables and restricts the
sum-of-squares multipliers to the other group. Convergence is proved there, and degree bounds are left open. If the
state spaces are polytopes, then Theorem~\ref{thm:main} gives such bounds for the corresponding linear programs. For the
hierarchies of Section~\ref{sec:polynomial} we compare with the degree bounds in~\cite{HKVZ}.

\subsection*{Organization} Section~\ref{sec:setup} introduces feasible extensions. Sections~\ref{sec:coupled}
and~\ref{sec:onesided} contain the two parts of the proof of Theorem~\ref{thm:main} and can be read independently of
each other. Theorem~\ref{thm:copies} is proved in Section~\ref{sec:both}. Sections~\ref{sec:coding}
and~\ref{sec:polynomial} treat the applications, Section~\ref{sec:limit} the infinite limit, and
Section~\ref{sec:outlook} open problems. Appendix~\ref{app:sharp} shows that the second term in Theorem~\ref{thm:main}
is optimal, and Appendix~\ref{app:copies} completes the second part of the proof for several retained copies of $B$.
Appendices~\ref{app:dimension} and~\ref{app:dephasing} treat the dependence on the dimension and the completely
dephasing channel. If an arXiv version is listed for a reference, then theorem and section numbers refer to this
version.

\section{Constrained symmetric extensions}\label{sec:setup}

This section contains the definitions that are used in Theorem~\ref{thm:main}. We first recall state spaces, tensor
products and norms in general probabilistic theories~\cite{Plavala2023}. We then define feasible extensions and show
that a constraint holds conditioned on all other systems if and only if $A_1B_1$ can be regarded as one system with
state space $K_C$ (Lemma~\ref{lem:lift}). Finally, we describe the resulting relaxations of optimization problems. All
vector spaces are real and finite-dimensional.

\subsection{State spaces and tensor products}\label{sec:states}

A \emph{state space} $K$ is a nonempty compact convex set. We write $A(K)$ for the space of affine functions
$K\to\R$ and $A(K)^+$ for the cone of nonnegative functions in $A(K)$. An \emph{effect} is a function $e\in A(K)$ with
values in $[0,1]$, and the constant function $1_K=1$ is the \emph{unit effect}. A \emph{measurement} is a finite
family $(e_i)$ of effects with $\sum_ie_i=1_K$. In the state $x\in K$ the outcome $i$ has probability $e_i(x)$. For a
classical system, $K$ is the simplex of probability distributions on a finite set. For a quantum system, $K$ is the set
of density matrices, and the effects are the functions $\rho\mapsto\tr(E\rho)$ with $0\preceq E\preceq I$.

We identify $x\in K$ with the evaluation $e\mapsto e(x)$ in the dual space $V=A(K)^*$, and we write $e(v)$ for the
pairing of $e\in A(K)$ with $v\in V$. Then
\[
 C=\{v\in V:e(v)\ge0\text{ for all }e\in A(K)^+\}
\]
is the closed convex cone generated by $K$. We call it the \emph{cone over} $K$. The states are its normalized
elements, that is, $K=\{v\in C:1_K(v)=1\}$. Let $r=\dim\aff K$ be the \emph{affine dimension} of $K$. Then
$\dim V=r+1$. For systems $A$ and $B$ we write $K_A,C_A,V_A,1_A,r_A$, and so on. If $A$ is a quantum system whose
Hilbert space has dimension $d_A$, then $V_A$ is the space of Hermitian matrices, $C_A$ is the cone of positive
semidefinite matrices, and $r_A=d_A^2-1$.

The state space of the pair $AB$ is not determined by $K_A$ and $K_B$. It should contain all product states $a\otimes b$,
and products of effects should have nonnegative probabilities. The smallest and the largest choices are
\begin{align}
 K_A\minT K_B&=\conv\{a\otimes b:a\in K_A,\ b\in K_B\},\label{eq:min}\\
 K_A\maxT K_B&=\bigl\{x\in V_A\otimes V_B:(1_A\otimes1_B)(x)=1,\ (e\otimes f)(x)\ge0\notag\\
  &\hspace{8.2em}\text{for all }e\in A(K_A)^+,\ f\in A(K_B)^+\bigr\}.\label{eq:max}
\end{align}
They are called the \emph{minimal} and the \emph{maximal tensor product}. The states in $K_A\minT K_B$ are called
\emph{separable}. For two quantum systems, $K_A\maxT K_B$ contains every density matrix on the joint Hilbert space.
Unless stated otherwise, a state of $AB$ is an element of the maximal tensor product. Our upper bounds therefore hold in
particular for quantum states.

We also need the maximal tensor product of cones. For closed convex cones $\mathcal C_1$ and $\mathcal C_2$ let
$\mathcal C_1\maxT\mathcal C_2$ be the cone of all tensors on which the products $\psi_1\otimes\psi_2$ of elements
$\psi_i$ of the dual cones $\mathcal C_i^*$ are nonnegative. Then $C_A\maxT C_B$ is the cone over $K_A\maxT K_B$.
Its dual cone consists of all finite sums $\sum_je_j\otimes f_j$ with $e_j\in A(K_A)^+$ and $f_j\in A(K_B)^+$. It
follows that the maximal tensor product is associative, and that a normalized tensor belongs to
$K_1\maxT\cdots\maxT K_n$ if and only if it is nonnegative on all products $e_1\otimes\cdots\otimes e_n$ of effects.
The description of the dual cone follows from the bipolar theorem, because the set of these sums is closed. To see this,
fix points $\tau_A$ and $\tau_B$ in the relative interior of $K_A$ and $K_B$. The products $e\otimes f$ with
$e(\tau_A)=f(\tau_B)=1$ form a compact set. Its convex hull is compact and does not contain $0$, so the cone that it
generates is closed.

The \emph{marginals} $x_A=(\id\otimes1_B)(x)$ and $x_B=(1_A\otimes\id)(x)$ of a state $x$ of $AB$ are obtained by
\emph{discarding} one of the systems, that is, by applying its unit effect. For quantum systems this is the partial
trace. If $f$ is an effect on $B$ with probability $p=f(x_B)>0$, then $(\id\otimes f)(x)/p\in K_A$ is the
\emph{conditional state} of $A$ given this outcome. If $p=0$, then $(\id\otimes f)(x)=0$.

We often measure several systems one after the other, where the choice of a measurement may depend on the previous
outcomes. We call these \emph{local measurements}. Every sequence of outcomes corresponds to a product of effects, and
every product of effects occurs in this way, because an effect $e$ belongs to the measurement $(e,1_K-e)$. The products
for all sequences of outcomes add up to the product of the unit effects. The conditional state of a system that has not
been measured is therefore a martingale, that is, its average over the next outcome is its present value.

\subsection{Norms}\label{sec:norms}

The \emph{base norm} of $K$ is the norm on $V$ with unit ball $\conv(K\cup(-K))$. It is the $\ell_1$-norm for classical
systems and the trace norm for quantum systems. The distance between two states is at most $2$. The dual norm is the
maximum norm on $A(K)$. A linear map that sends states to states is a contraction. Examples are the maps
$x\mapsto x_A$ and $x\mapsto x\otimes b$ for a fixed state $b$.

For systems that consist of several parts we write $\norm{\cdot}$ for the base norm of the \emph{maximal} tensor
product of all parts, and $\dist$ for the corresponding distance. The base norm of the minimal tensor product is denoted
by $\norm{\cdot}_\pi$. It is the projective tensor norm. The minimal tensor product is contained in the maximal one, so
$\norm{\cdot}\le\norm{\cdot}_\pi$. For quantum systems, the set of density matrices lies between~\eqref{eq:min}
and~\eqref{eq:max}. The trace norm $\norm{\cdot}_1$ therefore satisfies
\begin{equation}\label{eq:norms}
 \norm{z}\le\norm{z}_1\le\norm{z}_\pi .
\end{equation}
In particular, the bounds in the norm $\norm{\cdot}_\pi$ in Section~\ref{sec:onesided} also hold in the trace norm.
Conversely, every $z\in V_A\otimes V_B^{\otimes k}$ satisfies
\begin{equation}\label{eq:norm-comparison}
 \norm{z}_\pi\le(r_B+1)^k\,\norm{z} .
\end{equation}
To prove this for $k=1$, let $(b_i)$ be an Auerbach basis of $V_B$, that is, a basis with $\norm{b_i}=1$ whose dual basis
$(f_i)$ satisfies $\norm{f_i}_*=1$. The functions $(1_B\pm f_i)/2$ are effects with difference $f_i$, so the map
$\id\otimes f_i$ is a contraction. Since $z=\sum_i(\id\otimes f_i)(z)\otimes b_i$ has $r_B+1$ terms, the claim follows. For
$k\ge2$ we apply this argument to one copy of $B$ after the other. Bounds in the norm $\norm{\cdot}$ thus also hold in the
trace norm, with an additional factor that depends only on $k$ and $r_B$.

We use the same letter for a bilinear form $W$ on $V_A\times V_B$ and for the linear functional on $V_A\otimes V_B$
that it defines, so that $W(a,b)=W(a\otimes b)$. The dual norms are denoted by $\norm{\cdot}_*$ and
$\norm{\cdot}_{\pi,*}$. The second one is the maximum over product states,
\[
 \norm{W}_{\pi,*}=\max\{|W(a,b)|:a\in K_A,\ b\in K_B\}.
\]

The norm $\norm{\cdot}$ describes how well two states can be distinguished by \emph{separable
measurements}~\cite{MWW}. These are the measurements of $AB$ whose effects are products $e_j\otimes f_j$ with
$e_j\in A(K_A)^+$ and $f_j\in A(K_B)^+$. For every $z\in V_A\otimes V_B$ we have
\begin{equation}\label{eq:readout}
 \norm{z}=\max\Bigl\{\sum_j\bigl|(e_j\otimes f_j)(z)\bigr|:\
 \sum_je_j\otimes f_j=1_A\otimes1_B\Bigr\},
\end{equation}
where the maximum is over all separable measurements. If $z$ is the difference of two states, then the sum is the
$\ell_1$-distance between the corresponding distributions of the outcome.

To prove~\eqref{eq:readout}, choose $W$ with $\norm{W}_*=1$ and $W(z)=\norm{z}$. The functionals
$(1_A\otimes1_B\pm W)/2$ are nonnegative on $K_A\maxT K_B$, so by Section~\ref{sec:states} each of them is a finite sum
of products $e_j\otimes f_j$. Together these products form a separable measurement for which the sum
in~\eqref{eq:readout} is at least $W(z)$. Conversely, for every separable measurement and every choice of signs the
functional $\sum_j\pm e_j\otimes f_j$ has dual norm at most one, so the sum is at most $\norm{z}$.

\subsection{Feasible extensions}\label{sec:extensions}

Recall that a \emph{constraint} on the pair $AB$ is a nonempty closed convex set $K_C\subseteq K_A\maxT K_B$ and that
its elements are called \emph{feasible}. We write constraints in the form
\begin{equation}\label{eq:constraint}
 K_C=\{q\in K_A\maxT K_B:G(q)\in\mathcal D\}
\end{equation}
with a linear map $G$ and a closed convex cone $\mathcal D$. For linear equality constraints $\mathcal D=\{0\}$, for
linear inequality constraints $\mathcal D=[0,\infty)^s$, and for semidefinite constraints $\mathcal D$ is the cone of
positive semidefinite matrices. Every constraint has this form, since one can take $G=\id$ and the cone over $K_C$. We
denote by
\[
 \Prod=\{a\otimes b:a\in K_A,\ b\in K_B\},\qquad P_C=\Prod\cap K_C,\qquad S_C=\conv P_C
\]
the sets of product states, of feasible product states and of their mixtures. A pair $(a,b)$ of states is called
\emph{feasible} if $a\otimes b\in P_C$. The set $P_C$ may be empty.

Following Section~\ref{sec:principle}, we regard $K_C$ as a state space in its own right, and we extend $A_1B_1$ as one
system with this state space. We identify $A(K_C)^*$ with $\spanof(K_C)\subseteq V_A\otimes V_B$ and denote the cone over
$K_C$ by $C_C$.

\begin{definition}[Feasible extensions]\label{def:extension}
Let $m,n\ge1$. A \emph{feasible $(m,n)$-extension} is a state $y$ of $A_1\cdots A_mB_1\cdots B_n$ that
is invariant under permutations of $A_1,\dots,A_m$ and under permutations of $B_1,\dots,B_n$ and
satisfies
\begin{equation}\label{eq:extension}
 y\in K_C\maxT K_A^{\maxT(m-1)}\maxT K_B^{\maxT(n-1)},
\end{equation}
where $K_C$ is the state space of $A_1B_1$. We also say that $y$ is an extension of its marginal
$y_{A_1B_1}$. The set of all states of $AB$ that have a feasible $(m,n)$-extension is denoted by
$\Sigma_C^{m,n}$, and by $\Sigma^{m,n}$ if there is no constraint, that is, if $K_C=K_A\maxT K_B$.
\end{definition}

The next lemma shows that this definition agrees with the description in Section~\ref{sec:results}. Condition~(ii) says
that the constraint holds conditioned on all other systems, as in Figure~\ref{fig:extensions}(a) and~(b).
Condition~(iii) is the form that is used in computations.

\begin{lemma}[The constrained pair as one system]\label{lem:lift}
Let $K_C$ be given by~\eqref{eq:constraint}, and let $y$ be a state of $A_1\cdots A_mB_1\cdots B_n$. The following are
equivalent.
\begin{enumerate}[label=(\roman*)]
\item $y$ satisfies~\eqref{eq:extension}.
\item Conditioned on every outcome of nonzero probability of local measurements on the other systems, the state of
      $A_1B_1$ belongs to $K_C$.
\item $(G\otimes\id)(y)\in\mathcal D\maxT C_A^{\maxT(m-1)}\maxT C_B^{\maxT(n-1)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For a product $e$ of effects on $A_2,\dots,A_m,B_2,\dots,B_n$ put $v_e=(\id\otimes e)(y)\in C_A\maxT C_B$. If
$v_e\ne0$, then $v_e$ is a positive multiple of the conditional state of $A_1B_1$ given the outcome~$e$. Since the outcomes
of local measurements correspond to the products of effects, (ii) says that $v_e\in C_C$ for all $e$.

Suppose that this holds. The products $e$ span the dual space of $V_A^{\otimes(m-1)}\otimes V_B^{\otimes(n-1)}$, so $y$
belongs to $\spanof(K_C)\otimes V_A^{\otimes(m-1)}\otimes V_B^{\otimes(n-1)}$. Moreover,
$(h\otimes e)(y)=h(v_e)\ge0$ for all $h\in A(K_C)^+$. This is~(i). Conversely, (i) implies $h(v_e)\ge0$ for all
$h\in A(K_C)^+$ and hence $v_e\in C_C$.

Finally, $v_e\in C_C$ is equivalent to $G(v_e)\in\mathcal D$, that is, to
$(\psi\otimes e)\bigl((G\otimes\id)(y)\bigr)\ge0$ for all $\psi\in\mathcal D^*$. Hence (ii) and~(iii) are equivalent.
\end{proof}

If $y$ is a feasible extension, then by permutation invariance (ii) holds for every pair $A_iB_j$. Several of the other
systems may also be measured jointly, with effects on their maximal tensor product. These effects are sums of products
of effects, and $K_C$ is convex, so the state of $A_1B_1$ conditioned on the outcome still belongs to $K_C$. For quantum
systems such effects are given by separable operators.

The sets $\Sigma_C^{m,n}$ are compact and convex. If $(a,b)$ is a feasible pair, then $a^{\otimes m}\otimes
b^{\otimes n}$ is a feasible extension of $a\otimes b$. A feasible extension remains feasible if copies are discarded.
Hence
\begin{equation}\label{eq:nesting}
 S_C\subseteq\Sigma_C^{m,n}\subseteq\Sigma_C^{m',n'}\qquad(m'\le m,\ n'\le n).
\end{equation}

\subsection{Convex relaxations}\label{sec:optimization}

We now return to the optimization problems of Section~\ref{sec:questions}. Let $f$ be a function on $K_A\times K_B$ that
is affine in each argument. It extends uniquely to a bilinear form on $V_A\times V_B$, which we also denote by $f$. We
want to minimize $f$ over all feasible pairs, that is, to determine
\[
 f^*=\min\{f(a,b):a\in K_A,\ b\in K_B,\ a\otimes b\in K_C\}=\min_{x\in S_C}f(x).
\]
Replacing $S_C$ by the larger set $\Sigma_C^{m,n}$ gives the relaxation
\[
 f_{m,n}=\min\{f(x):x\in\Sigma_C^{m,n}\}\le f^* ,
\]
where $\min\varnothing=+\infty$. By~\eqref{eq:nesting}, $f_{m,n}$ is nondecreasing in $m$ and in $n$. If there is a
feasible pair and every state in $\Sigma_C^{m,n}$ has distance at most $\eps$ from $S_C$, then
$f^*-f_{m,n}\le\eps\,\norm{f}_*$. Theorem~\ref{thm:main} with $k=1$ therefore bounds the error $f^*-f_{m,n}$ of the
relaxation.

The relaxation is a convex program for the extension $y$. It is a linear program if $K_A$ and $K_B$ are polytopes and
$\mathcal D$ is polyhedral. For quantum systems with linear or semidefinite constraints one obtains a semidefinite
program if $y$ is required to be a density matrix and condition~(iii) of Lemma~\ref{lem:lift} is replaced by
$(G\otimes\id)(y)=0$ or $(G\otimes\id)(y)\succeq0$. This condition implies~(iii), and it is satisfied by
$a^{\otimes m}\otimes b^{\otimes n}$ for every feasible pair $(a,b)$. The optimal value of the semidefinite program
therefore lies between $f_{m,n}$ and $f^*$, so our upper bounds for the error remain valid.

\section{Global constraints}\label{sec:coupled}

This section contains the first part of the proof of Theorem~\ref{thm:main}. For a feasible $(m,n)$-extension we
approximate the state of $A_1B_1\cdots B_k$ by a mixture of product states $a\otimes b^{\otimes k}$ with feasible pairs
$(a,b)$. The error is at most of order $\delta+\omega_C(\delta)$ with $\delta=(mn)^{-1/2}$
(Proposition~\ref{prop:coupled}). Section~\ref{sec:modulus} treats the function $\omega_C$ and the resulting
convergence rates, and Section~\ref{sec:conditioning} contains the main step of the proof, which does not involve the
constraint. The other subsections are not needed for Theorem~\ref{thm:main}. They show that the second term is optimal
(Section~\ref{sec:optimal}), compare one-sided extensions with other hierarchies (Section~\ref{sec:one-block}), and
prove Theorem~\ref{thm:copies} (Section~\ref{sec:both}).

\subsection{Measure and repair}\label{sec:coupled-theorem}

The argument has two steps (Figure~\ref{fig:two-step}). In the first step we measure some of the copies. Conditioned on
the outcome, the state of $A_1B_1\cdots B_k$ is on average close to a product state.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
  \newcommand{\products}[2]{plot[domain=#1:#2,samples=60,smooth] (\x,{-0.98+0.105*(\x+1.75)^2})}
  \draw[draw=slate!60,fill=slate!4,rounded corners=7pt] (-5.1,-1.85) rectangle (4.9,1.95);
  \begin{scope}
    \clip[rounded corners=7pt] (-5.1,-1.85) rectangle (4.9,1.95);
    \draw[inkblue,fill=softblue,line width=0.8pt] (-1.35,0) ellipse (2.75 and 1.45);
    \fill[inkgreen!17] \products{-3.9505}{1.3976} -- cycle;
    \draw[inkgreen,densely dashed] (-3.9505,-0.4716) -- (1.3976,0.0603);
    \draw[slate!80,line width=0.8pt] \products{-5.2}{3.6};
    \draw[inkgreen,line width=2pt] \products{-3.9505}{1.3976};
  \end{scope}
  \coordinate (q) at (-1.1,0.80);
  \coordinate (w) at (2.65,1.0528);
  \coordinate (v) at (1.3976,0.0603);
  \draw[->,inkblue,line width=0.9pt,shorten >=2.6pt,shorten <=2.4pt] (q) --
    node[above,pos=0.62,text=black] {$t$} (w);
  \draw[->,inkamber,line width=0.9pt,shorten >=2.6pt,shorten <=2.4pt] (w) to[bend left=30]
    node[right=4pt,pos=0.45,text=black] {$\le\omega_C(t)$} (v);
  \fill[inkblue] (q) circle (2pt) node[left=2pt,text=black] {$q$};
  \fill[inkamber] (w) circle (2pt) node[right=3pt,text=black,yshift=-1.5pt] {$a\otimes b$};
  \fill[inkgreen] (v) circle (2pt) node[anchor=north west,xshift=1pt,yshift=-4pt,text=black] {$a'\otimes b'$};
  \node[anchor=north west] at (-5.0,1.88) {$K_A\maxT K_B$};
  \node at (-3.0,0.62) {$K_C$};
  \node at (-1.35,-0.52) {$S_C$};
  \node at (-1.35,-1.2) {$P_C$};
  \node[anchor=west] at (3.35,1.62) {$\Prod$};
\end{tikzpicture}%
%
\caption{The two steps in the proof of Proposition~\ref{prop:coupled} for $k=1$. The curve $\Prod$ is the set of
product states, $P_C$ is its part in $K_C$, and $S_C=\conv P_C$. The conditional state $q$ is feasible, and its
distance $t$ from the product $a\otimes b$ of its marginals is small on average by Lemma~\ref{lem:conditioning}.
We replace $a\otimes b$ by a closest feasible product state $a'\otimes b'$, at a distance of at most $\omega_C(t)$.}
\label{fig:two-step}
\end{figure}

\begin{lemma}[Conditional states are close to product states]\label{lem:conditioning}
Let $y\in K_A^{\maxT m}\maxT K_B^{\maxT n}$ be invariant under permutations of $A_1,\dots,A_m$ and of
$B_1,\dots,B_n$. Let $k\ge1$ with $(k-1)m<n$ and put
\begin{equation}\label{eq:eps}
 \eps=\frac{2d}{\sqrt{m\,(n-(k-1)m)}},\qquad
 d=\begin{cases}\min\{r_A,r_B\},&k=1,\\ r_B,&k\ge2.\end{cases}
\end{equation}
There is a measurement on the systems $A_2,\dots,A_m,B_{k+1},\dots,B_n$ such that the conditional state
$q$ of $A_1B_1\cdots B_k$ given the outcome, with marginals $a$ on $A_1$ and $b$ on $B_1$, satisfies
\[
 \E\,\norm{q_{A_1B_1\cdots B_j}-a\otimes b^{\otimes j}}\le j\,\eps\qquad(1\le j\le k).
\]
\end{lemma}

Here $\E$ is the expectation over the outcome of the measurement, so that $\E q=y_{A_1B_1\cdots B_k}$. For $k\ge2$ the
measurement may act jointly on several systems. If $y$ is a feasible extension, then $q_{A_1B_1}$ is nevertheless feasible
for every outcome, by Lemma~\ref{lem:lift} and the remark after it. The product
state $a\otimes b$, however, need not be feasible.

In the second step we therefore replace $a\otimes b$ by a closest feasible product state. Recall that $\omega_C$ is the
smallest concave function that satisfies~\eqref{eq:modulus}. It is the infimum of all concave functions with this
property, one of which is the constant~$2$. As a nonnegative concave function on $[0,\infty)$ it is nondecreasing. Hence,
if $a\otimes b$ has distance at most $t$ from $K_C$, then there is a feasible pair $(a',b')$ with
$\norm{a\otimes b-a'\otimes b'}\le\omega_C(t)$.

\begin{proposition}[Explicit bounds for global constraints]\label{prop:coupled}
Let $y$ be a feasible $(m,n)$-extension for the constraint $K_C$, and let $k$ and $\eps$ be as in
Lemma~\ref{lem:conditioning}.
\begin{enumerate}[label=(\roman*)]
\item If $P_C\ne\varnothing$, then there is a probability measure $\mu$ on the set of feasible pairs with
      \[
       \Bigl\lVert y_{A_1B_1\cdots B_k}-\int a\otimes b^{\otimes k}\dd\mu(a,b)\Bigr\rVert
       \le k\,\bigl(\eps+\omega_C(\eps)\bigr).
      \]
\item If $q_A\otimes q_B\in K_C$ for every $q\in K_C$, then there is such a measure $\mu$ for which the left-hand side
      is at most $k\eps$ and both marginals are preserved, that is, $\int a\dd\mu=y_{A_1}$ and
      $\int b\dd\mu=y_{B_1}$.
\item If $P_C=\varnothing$, then $\eps\ge\dist(\Prod,K_C)>0$. In particular, there is no feasible $(m,n)$-extension if
      $mn$ is large enough.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $q$ be the conditional state from Lemma~\ref{lem:conditioning}, with marginals $a$ and $b$, and put
$t=\norm{q_{A_1B_1}-a\otimes b}$. Then $\E t\le\eps$. Since $q_{A_1B_1}$ is feasible, the distance of $a\otimes b$ from
$K_C$ is at most $t$.

(i) For every outcome we choose a feasible pair $(a',b')$ with $\norm{a\otimes b-a'\otimes b'}\le\omega_C(t)$. For
several copies of $B$ we use the estimate
\begin{equation}\label{eq:copies}
 \norm{a\otimes b^{\otimes k}-a'\otimes b'^{\otimes k}}\le k\,\norm{a\otimes b-a'\otimes b'} ,
\end{equation}
which holds for arbitrary states. To see this, we first replace $a\otimes b$ by $a'\otimes b'$ and then the remaining
$k-1$ factors $b$ by $b'$, one after the other. Each replacement changes the state by at most
$\norm{a\otimes b-a'\otimes b'}$, since $\norm{b-b'}$ is not larger than this number. Let $\mu$ be the distribution of
$(a',b')$. Since $\E q=y_{A_1B_1\cdots B_k}$, Lemma~\ref{lem:conditioning} and Jensen's inequality show that the error is
at most
\[
 \E\,\norm{q-a\otimes b^{\otimes k}}+k\,\E\,\omega_C(t)\le k\eps+k\,\omega_C(\eps).
\]

(ii) By assumption $(a,b)$ is feasible for every outcome. Let $\mu$ be the distribution of $(a,b)$. The claims follow
from Lemma~\ref{lem:conditioning} and $\E q=y_{A_1B_1\cdots B_k}$.

(iii) The sets $\Prod$ and $K_C$ are compact and disjoint, so their distance is positive. It is at most $t$ for every
outcome, and $\E t\le\eps$. The last statement follows from the case $k=1$, in which
$\eps=2\min\{r_A,r_B\}/\sqrt{mn}$.
\end{proof}

Part~(ii) applies to all constraints that involve only the marginals of $q$. Examples are local constraints on $q_A$ and
on $q_B$, the constraint $q_A=q_B$, and a bound on the sum of two local energies. For these constraints
$\omega_C(t)\le2t$. Indeed, for $q\in K_C$ the product state $q_A\otimes q_B$ is feasible, and its distance from
$a\otimes b$ is at most $\norm{a-q_A}+\norm{b-q_B}\le2\,\norm{a\otimes b-q}$. For other constraints the bound depends on
the behaviour of $\omega_C$ near zero.

\subsection{The function $\omega_C$}\label{sec:modulus}

The next lemma contains the properties of $\omega_C$ that we need. Part~(i) gives convergence for every constraint.
Part~(ii) compares the two terms $\eps$ and $\omega_C(\eps)$ in Proposition~\ref{prop:coupled}(i) and is used in the proof
of Theorem~\ref{thm:main}. Part~(iii) gives a convergence rate for all quantum systems with linear or semidefinite
constraints.

\begin{lemma}[Properties of $\omega_C$]\label{lem:modulus}
Let $K_C$ be a constraint with $P_C\ne\varnothing$.
\begin{enumerate}[label=(\roman*)]
\item We have $\omega_C(0)=0$ and $\omega_C(t)\to0$ as $t\to0$.
\item If some product state has distance at least $t$ from $K_C$, then $\omega_C(t)\ge t$.
\item If $K_A$, $K_B$ and $K_C$ are semialgebraic, then there are $L\ge0$ and $0<\theta\le1$ with
      $\omega_C(t)\le Lt^\theta$ for all $t\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $\eta(t)$ be the maximum of $\dist(w,P_C)$ over all $w\in\Prod$ with $\dist(w,K_C)\le t$. Since $P_C$ consists
of the states $w\in\Prod$ with $\dist(w,K_C)=0$, compactness gives $\eta(t)\to0$ as $t\to0$. The function
\[
 \omega(t)=\inf_{s>0}\Bigl(\eta(s)+\frac{2t}{s}\Bigr)
\]
is concave as an infimum of affine functions. It satisfies $\omega(0)=0$ and tends to $0$ as $t\to0$. Moreover,
$\omega(t)\ge\eta(t)$, because $\eta(s)\ge\eta(t)$ for $s\ge t$ and $2t/s>2\ge\eta(t)$ for $s<t$. Hence $\omega$
satisfies~\eqref{eq:modulus}, so that $\omega_C\le\omega$, and the claim follows.

(ii) The set $\Prod$ is connected and contains points of $K_C$. By continuity there is $w\in\Prod$ with
$\dist(w,K_C)=t$. Since $P_C\subseteq K_C$, we get $\omega_C(t)\ge\dist(w,P_C)\ge t$.

(iii) By the Tarski--Seidenberg theorem, $\Prod$ and $P_C$ are compact semialgebraic sets. The distances from $P_C$ and
from $K_C$, measured in a Euclidean norm, are continuous semialgebraic functions on $\Prod$ with the same zero set
$P_C$. The {\L}ojasiewicz inequality~\cite[Section~2.6]{BCR} gives
\begin{equation}\label{eq:hoelder}
 \dist(w,P_C)\le L\,\dist(w,K_C)^\theta\qquad\text{for all }w\in\Prod
\end{equation}
for these distances and hence, with another constant $L$, for all equivalent norms. Since $t\mapsto Lt^\theta$ is concave,
\eqref{eq:hoelder} is equivalent to $\omega_C(t)\le Lt^\theta$ for all $t\ge0$.
\end{proof}

By part~(i) and Proposition~\ref{prop:coupled}, one-sided extensions converge for every constraint, that is,
\begin{equation}\label{eq:intersection}
 \bigcap_{n\ge1}\Sigma_C^{1,n}=S_C .
\end{equation}
Both sides are empty if there is no feasible pair. If $\omega_C$ is bounded by a power of $t$, then we obtain explicit
rates.

\begin{corollary}[Convergence rates]\label{cor:rates}
Suppose that $P_C\neq\varnothing$ and that~\eqref{eq:hoelder} holds with $L\ge0$ and $0<\theta\le1$. With
$\eps=2\min\{r_A,r_B\}/\sqrt{mn}$ we have
\[
 \max_{x\in\Sigma_C^{m,n}}\dist(x,S_C)\le\eps+L\eps^\theta=O\bigl((mn)^{-\theta/2}\bigr),
 \qquad 0\le f^*-f_{m,n}\le\norm{f}_*\,(\eps+L\eps^\theta).
\]
\end{corollary}

\begin{proof}
The first estimate is Proposition~\ref{prop:coupled}(i) with $k=1$. The second one follows from the first as explained in
Section~\ref{sec:optimization}.
\end{proof}

The exponents do not depend on the choice of the norm, because all norms on $V_A\otimes V_B$ are equivalent. The
advantage of $\norm{\cdot}$ is that $\eps$ is linear in the smaller of the two affine dimensions. For quantum states,
Proposition~\ref{prop:log-global} contains a bound that depends only logarithmically on the dimension, but with a
smaller exponent.

The proof of Lemma~\ref{lem:modulus}(iii) does not give a value for $\theta$. If $K_A$, $K_B$ and $K_C$ are described by
linear matrix inequalities, then the feasible pairs $(a,b)$ are the solutions of a single inequality $H(a,b)\preceq0$,
where $H$ is a real symmetric $p\times p$ matrix whose entries are polynomials of degree at most two in $N=r_A+r_B$
coordinates. The largest eigenvalue of $H(a,b)$ is at most a constant times $\dist(a\otimes b,K_C)$,
so~\cite[Theorem~4.1]{DinhPham} gives~\eqref{eq:hoelder} with the exponent $\theta=\frac15\,12^{1-2N-p(N+1)}$. This
value is very small, but there is no positive exponent that is valid for semidefinite constraints in all dimensions
(Remark~\ref{rem:matrix}).

The following example shows that a single inequality typically has the exponent $\theta=1$.

\begin{example}[A single inequality]\label{ex:inequality}
Let $K_C=\{q:g(q)\ge0\}$ with a bilinear form $g$, and let $P_C\ne\varnothing$. Suppose that every pair $(a,b)$ with
$g(a,b)=0$ can be made strictly feasible by changing one of the two states, that is, $g(a',b)>0$ for some $a'\in K_A$ or
$g(a,b')>0$ for some $b'\in K_B$. Then~\eqref{eq:hoelder} holds with $\theta=1$.

To prove this, we use that by compactness there is $\eta>0$ such that for every pair with $-\eta\le g(a,b)\le0$ we have
$g(a',b)\ge\eta$ for some $a'$ or $g(a,b')\ge\eta$ for some $b'$. Let $g(a,b)=-\delta$ with $\delta>0$. If
$\delta\le\eta$ and, say, $g(a',b)\ge\eta$, then the state $a''=(\eta a+\delta a')/(\eta+\delta)$ satisfies
$g(a'',b)\ge0$ and $\norm{a\otimes b-a''\otimes b}\le2\delta/\eta$. If $\delta>\eta$, then $2\delta/\eta>2$, whereas the
distance between two states is at most $2$. In both cases the distance of $a\otimes b$ from $P_C$ is at most
$2\delta/\eta$. Since $\delta\le\norm{g}_*\dist(a\otimes b,K_C)$, the claim follows with $L=2\norm{g}_*/\eta$.

Now let $K_A$ and $K_B$ be semialgebraic, and let $g=f-c$ with a bilinear form $f$ and a number $c\le\max f$. For example,
$c$ can be a prescribed value for the fidelity $f$ of a code. The assumption fails only if $f(a,b)=c$ for states $a$ and
$b$ that are optimal for each other, which means that $a$ maximizes $f(\cdot,b)$ and $b$ maximizes $f(a,\cdot)$. This
happens for finitely many values of $c$ only. Indeed, the set of all pairs that are optimal for each other, with any value
of $f$, is semialgebraic. It has finitely many connected components, and two points of the same component can be joined by
a piecewise smooth curve $(a_s,b_s)$ in the set~\cite[Chapter~2]{BCR}. Optimality of $a_s$ implies $f(\dot a_s,b_s)=0$,
and optimality of $b_s$ implies $f(a_s,\dot b_s)=0$. Hence $f$ is constant on each component. For all but finitely many
$c\le\max f$ the error is therefore $O((mn)^{-1/2})$.
\end{example}

\subsection{Proof of Lemma~\ref{lem:conditioning}}\label{sec:conditioning}

The idea is the following. If the state $q$ of a pair $AB$ is far from the product of its marginals, then a suitable
measurement of $B$ changes the state of $A$ considerably. We measure $B_1,B_2,\dots$ one after the other in this way
(Figure~\ref{fig:order}). The conditional state of $A$ is a martingale in a bounded set, so the sum of its expected
squared changes is bounded. After a suitable number of measurements, the state of $A$ and the next copy of $B$ is
therefore close to a product state. If there are several copies of $A$, then we measure some of them first, which reduces
the bound for the sum by a factor of order $1/m$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=8.6mm,y=10mm]
  \newcommand{\gap}[2]{\node at (#1,#2) {$\cdots$};}
  \node[measured,minimum size=8mm] at (0,0) {$A_{\ell+1}$};
  \gap{1.0}{0}
  \node[measured,minimum size=8mm] at (2.0,0) {$A_m$};
  \node[measured,minimum size=8mm] at (4.0,0) {$B_1$};
  \node[measured,minimum size=8mm] at (6.0,0) {$B_2$};
  \gap{7.75}{0}
  \node[measured,minimum size=8mm] at (9.5,0) {$B_n$};
  \node[sys,minimum size=8mm] at (11.5,0) {$A_1$};
  \gap{12.5}{0}
  \node[sys,minimum size=8mm] at (13.5,0) {$A_\ell$};
  \node[anchor=base] at (1.0,1.18) {early copies of $A$};
  \node[anchor=base,font=\footnotesize] at (1.0,0.72) {measured as in Step 1};
  \node[anchor=base] at (6.75,1.18) {copies of $B$};
  \node[anchor=base,font=\footnotesize] at (6.75,0.72) {one after the other, as in Step 2};
  \node[anchor=base] at (12.5,1.18) {late copies of $A$};
  \node[anchor=base,font=\footnotesize] at (12.5,0.72) {measured as in Step 1};
  \draw[->,slate] (-0.5,-0.95) -- (14.1,-0.95);
  \foreach \x/\l in {3.0/a_0,5.0/a_1,7.0/a_2,8.5/a_{n-1},10.5/a_n}{
    \fill[inkblue] (\x,-0.95) circle (1.8pt);
    \node[anchor=north] at (\x,-1.03) {$\l$};}
  \draw[inkamber,line width=0.9pt] (3.0,-1.62) -- (3.0,-1.74) -- (10.5,-1.74) -- (10.5,-1.62);
  \node[anchor=north] at (6.75,-1.78) {total change $\,\E|a_n-a_0|^2\le4r^2/m$};
  \node[anchor=north east,font=\footnotesize,text=slate] at (14.2,-1.03) {time};
\end{tikzpicture}%
%
\caption{The order of the measurements in the proof of Lemma~\ref{lem:conditioning}. The point $a_j$ is the conditional
state of a late copy of $A$ after $j$ copies of $B$ have been measured. The expected squared changes of this state in the
$n$ steps add up to at most $4r^2/m$, so at least one of them is at most $4r^2/(mn)$. At this time the state of $A_1$ and
the next copy of $B$ is close to a product state.}
\label{fig:order}
\end{figure}

We first consider $k=1$. If $r_A=0$ or $r_B=0$, then all states of $AB$ are product states and there is nothing to prove.
Let $r=r_A\ge1$. By symmetry between $A$ and $B$ it is enough to prove the bound with $r_A$ in place of
$\min\{r_A,r_B\}$.

\smallskip
\noindent\emph{Step 1. A fixed measurement of $A$.}
By John's theorem~\cite[Theorem~3.1]{Ball}, we can choose coordinates in $\aff K_A\cong\R^r$ such that the Euclidean unit
ball is contained in $K_A$ and such that there are unit vectors $w_i$ and weights $c_i>0$ with
\begin{equation}\label{eq:john}
 w_i\cdot a\le1\quad(a\in K_A),\qquad \sum_ic_iw_i=0,\qquad \sum_ic_iw_iw_i^{\mathsf T}=I_r .
\end{equation}
Taking the trace gives $\sum_ic_i=r$. The functions $e_i(a)=c_i(1-w_i\cdot a)/r$ therefore form a measurement. We call it
the \emph{fixed measurement}, and we assign the result $Y=-rw_i\in\R^r$ to the outcome $i$. Then
\[
 |Y|=r\qquad\text{and}\qquad\E Y=a
\]
for every state $a\in K_A$. The result is thus an unbiased estimate of the state.

\smallskip
\noindent\emph{Step 2. A measurement of $B$ that changes the state of $A$.}
Let $q\in K_A\maxT K_B$ have marginals $a$ and $b$. We claim that there is a measurement of $B$, depending on $q$, such
that the conditional state $a'$ of $A$ given the outcome satisfies
\begin{equation}\label{eq:movement}
 \norm{q-a\otimes b}^2\le\E\,|a'-a|^2 .
\end{equation}
To prove this, choose a separable measurement $(e_j\otimes f_j)$ that attains the maximum in~\eqref{eq:readout} for
$z=q-a\otimes b$, and omit zero terms. Since the unit ball is contained in $K_A$, the function $e_j$ is nonnegative on it.
We can therefore write $e_j(x)=e_j(0)(1+v_j\cdot x)$ with $e_j(0)>0$ and $|v_j|\le1$. Evaluating
$\sum_je_j\otimes f_j=1_A\otimes1_B$ at $x=0$ gives $\sum_je_j(0)f_j=1_B$, so the functions $g_j=e_j(0)f_j$ form a
measurement of $B$. Let $p_j=g_j(b)$ be the probability of the outcome $j$, and let $a_j'$ be the conditional state of $A$,
so that $p_ja_j'=(\id\otimes g_j)(q)$. Then
\[
 (e_j\otimes f_j)(q-a\otimes b)=p_j(1+v_j\cdot a_j')-p_j(1+v_j\cdot a)=p_j\,v_j\cdot(a_j'-a).
\]
By~\eqref{eq:readout} we obtain $\norm{q-a\otimes b}\le\sum_jp_j|a_j'-a|=\E\,|a'-a|$, and~\eqref{eq:movement} follows from
the Cauchy--Schwarz inequality.

\smallskip
\noindent\emph{Step 3. The order of the measurements.}
We measure the systems in the order shown in Figure~\ref{fig:order}. First we apply the fixed measurement to some copies
of $A$, the \emph{early} copies. Then we measure $B_1,\dots,B_n$ one after the other. Finally, and only for the
analysis, we apply the fixed measurement to the other copies of $A$, the \emph{late} copies. Let $Y_1,\dots,Y_m$ be the
results for $A_1,\dots,A_m$. Their joint distribution depends neither on the order nor on the measurements of the copies
of $B$, because the effects of these measurements add up to the unit effect. By symmetry the number
$\gamma=\E\,Y_i\cdot Y_j$ is the same for all $i\ne j$.

Let $A_1,\dots,A_\ell$ be the late copies, where $\ell=\lceil m/2\rceil$ if $m\ge2$ and $\gamma\ge0$, and $\ell=m$
otherwise. If $\gamma\ge0$, then the results for the early copies serve as an estimate for the late ones. If $\gamma<0$,
this is not needed, and there are no early copies. Put
\[
 Z=\sum_{i\text{ late}}Y_i-\sum_{i\text{ early}}Y_i .
\]
Then $\E|Z|^2=mr^2+\bigl((2\ell-m)^2-m\bigr)\gamma$ for $m\ge2$. The second term is not positive, because
$(2\ell-m)^2\le1$ if $\gamma\ge0$, and $2\ell-m=m$ if $\gamma<0$. Since $\ell\ge m/2$, we obtain for all $m\ge1$
\begin{equation}\label{eq:Z}
 \E|Z|^2\le mr^2\le\frac{4\ell^2r^2}{m} .
\end{equation}

For $0\le j\le n$ let $\mathcal F_j$ be the information that is available after $j$ copies of $B$ have been measured, and
let $a_j$ be the conditional state of the late copy $A_1$ at this time. For $j<n$ let $q_j$ be the conditional state of
$A_1B_{j+1}$. We measure $B_{j+1}$ with the measurement of Step~2 for the state $q_j$. Since $(a_j)$ is a martingale, its
increments are orthogonal, and~\eqref{eq:movement} yields
\begin{equation}\label{eq:sum}
 \sum_{j=0}^{n-1}\E\bigl\lVert q_j-(q_j)_A\otimes(q_j)_B\bigr\rVert^2
 \le\sum_{j=0}^{n-1}\E|a_{j+1}-a_j|^2=\E|a_n-a_0|^2 .
\end{equation}

It remains to bound the right-hand side. All late copies have the same conditional state, so
$\E[Z\mid\mathcal F_j]=\ell a_j-\sum_{i\text{ early}}Y_i$ for $0\le j\le n$. Hence
$\ell(a_n-a_0)=\E[Z\mid\mathcal F_n]-\E[Z\mid\mathcal F_0]$. Conditional expectations are orthogonal projections, and
with~\eqref{eq:Z} we get
\[
 \ell^2\,\E|a_n-a_0|^2\le\E|Z|^2\le\frac{4\ell^2r^2}{m} .
\]
The right-hand side of~\eqref{eq:sum} is therefore at most $4r^2/m$. Hence there is an index $j$ for which $q=q_j$ satisfies
$\E\norm{q-q_A\otimes q_B}^2\le4r^2/(mn)$ and, by Jensen's inequality, $\E\norm{q-q_A\otimes q_B}\le2r/\sqrt{mn}$. By
permutation invariance we may exchange the names of $B_1$ and $B_{j+1}$. The measurement then acts on systems among
$A_2,\dots,A_m,B_2,\dots,B_n$, and the lemma is proved for $k=1$.

\smallskip
\noindent\emph{Step 4. Several copies as one system.}
Let $k\ge2$ and $n'=n-(k-1)m$. We divide the systems into $m$ blocks, each of which consists of one copy of $A$ and $k-1$
copies of $B$, and into $n'$ further copies of $B$. Let $A_1B_1\cdots B_{k-1}$ be the first block and $B_k$ the first of
the further copies. We regard a block as one system with state space $K_A\maxT K_B^{\maxT(k-1)}$, whose affine dimension
is at least $r_B$. The state $y$ is invariant under permutations of the blocks and of the further copies. The case $k=1$
for this pair of systems therefore gives a measurement on the other systems such that the conditional state $q$ of
$A_1B_1\cdots B_k$ satisfies
\[
 \E\,\norm{q-q_{A_1B_1\cdots B_{k-1}}\otimes b}\le\frac{2r_B}{\sqrt{mn'}}=\eps .
\]
By the symmetry of $y$ the state $q$ is invariant under permutations of $B_1,\dots,B_k$. We put $q_0=a$ and
$q_i=q_{A_1B_1\cdots B_i}$. Then $q_i-q_{i-1}\otimes b$ is a marginal of $q-q_{k-1}\otimes b$ for $1\le i\le k$. Since
taking marginals and tensoring with a state are contractions, the identity
\[
 q_j-a\otimes b^{\otimes j}=\sum_{i=1}^j(q_i-q_{i-1}\otimes b)\otimes b^{\otimes(j-i)}
\]
proves the lemma. \qed

\subsection{Optimality of the second term}\label{sec:optimal}

We now show that the second term in Theorem~\ref{thm:main} cannot be improved in general. We begin with a local equality
constraint on $B$ that is imposed after $A$ has been discarded (Figure~\ref{fig:extensions}(d)). For one-sided
extensions Proposition~\ref{prop:coupled}(ii) gives the rate $1/\sqrt n$ in this case. The following example shows that
this is optimal, and that a single global inequality has the same optimal rate. By a \emph{sign} we mean a classical
system with values in $\{-1,1\}$, and $\E_q$ is the expectation in the state $q$.

\begin{example}[Signs]\label{ex:signs}
Let $A$ and $B$ be signs and let $K_C=\{q:\E_qB=0\}$. A product state $a\otimes b$ is feasible if and only if $b$ is
uniform. If we replace $b$ by the uniform distribution, then $a\otimes b$ changes by $|\E_bB|\le\dist(a\otimes b,K_C)$.
Hence $\omega_C(t)\le t$.

For odd $n$ let $B_1,\dots,B_n$ be independent uniform signs and $A=\sign(B_1+\dots+B_n)$. Conditioned on
$B_2,\dots,B_n$, the sign $B_1$ is still uniform, so this distribution is a feasible $(1,n)$-extension. The value of $B_1$
affects $A$ only if the other $n-1$ signs add up to zero. Hence
\begin{equation}\label{eq:beta}
 \E[AB_1]=\beta_n:=2^{-(n-1)}\binom{n-1}{(n-1)/2}\sim\sqrt{\frac{2}{\pi n}} .
\end{equation}
Since $\E[AB]=0$ for all states in $S_C$, the marginal on $AB_1$ has distance at least $\beta_n$ from $S_C$. For even $n$
one discards a copy from level $n+1$.

The same rate occurs for a single global inequality. Let $K_C'=\{q:\E_q[(3+A)B]\ge0\}$. Since $3+A$ is
positive, a product state is feasible if and only if $\E B\ge0$, and~\eqref{eq:hoelder} holds with $\theta=1$ by
Example~\ref{ex:inequality}. We multiply the distribution above by the density $(3-A)/3$. Since $(3+A)(3-A)=8$, the
expectation of $(3+A)B_1$ conditioned on $B_2,\dots,B_n$ is then zero, so we obtain a feasible $(1,n)$-extension. It has
$\E B_1=-\beta_n/3$, whereas $\E B\ge0$ for all feasible product states. The same extension is feasible for the equality
constraint $\E_q[(3+A)B]=0$.
\end{example}

In the first example $B_1$ is uniform conditioned on the other copies of $B$, but not conditioned on $A$. If we require
that it is uniform conditioned on $A$ as well, then $\E[AB_1]=0$ and the relaxation is exact. We return to this
difference in Section~\ref{sec:separate}.

For global constraints the second term is optimal as well. Proposition~\ref{prop:sharp} shows this for all $m$ and $n$
and for constraints whose function $\omega_C(t)$ equals any given power $t^\theta$ with $0<\theta\le1$ up to constant
factors or tends to zero arbitrarily slowly. The exponents $\theta=2^{-j}$ already occur for semidefinite constraints
(Remark~\ref{rem:matrix}). For particular constraints, however, the convergence can be faster than Theorem~\ref{thm:main}
states.

\begin{remark}[Equal marginals]\label{rem:equal}
Let $K_A=K_B=K$ and $K_C=\{q:q_A=q_B\}$. The feasible product states are the states $b\otimes b$, and
$\omega_C(t)\le2t$. If $y$ is a feasible $(1,n)$-extension, then conditioning on $B_2,\dots,B_n$ shows
$y_{AB_2\cdots B_n}=y_{B_1B_2\cdots B_n}$. Hence $y_{AB_2\cdots B_n}$ is a permutation-invariant state of $n$ copies of
$K$. If we divide these copies into two groups of about the same size, we obtain a feasible two-sided extension of
$y_{AB_1}$, for which the error in Theorem~\ref{thm:main} is of order $1/n$. Applied directly to $y$, the theorem only
gives $1/\sqrt n$.
\end{remark}

\subsection{Comparison with other hierarchies}\label{sec:one-block}

By~\eqref{eq:intersection}, it suffices for convergence that one of the two systems is extended. We compare one-sided
extensions with two-sided extensions and with other hierarchies for bilinear problems.

\emph{Size of the programs.} The permutation-invariant tensors at level $(m,n)$ form a space of dimension
$\binom{m+r_A}{r_A}\binom{n+r_B}{r_B}$. For fixed $r_A$ and $r_B$ this is of order $n^{r_A+r_B}$ at level $(n,n)$ and of
order $n^{r_B}$ at level $(1,n)$. The bound in Corollary~\ref{cor:rates} is of order $n^{-\theta}$ in the first case and of
order $n^{-\theta/2}$ in the second. For the same number of variables the second bound is at least as good if
$r_B\le r_A$. In this comparison, which only counts variables, it is therefore never worse to extend only the system with
the smaller affine dimension.

\emph{Linear programs for polytopes.} Let $K_A$ and $K_B$ be polytopes defined by affine inequalities $\ell_i(a)\ge0$ and
$h_j(b)\ge0$, and let $K_C$ be given by $g_i(a,b)\ge0$ with bilinear forms $g_i$. A permutation-invariant tensor on
$AB_1\cdots B_n$ is the same as a linear functional $\mathcal L$ on the polynomials that have degree at most one in $a$ and
at most $n$ in $b$. In this language $f_{1,n}$ is the minimum of $\mathcal L(f)$ subject to $\mathcal L(1)=1$ and
\[
 \mathcal L(\ell_ih^\beta)\ge0,\quad\mathcal L(h^\beta)\ge0\quad(|\beta|\le n),\qquad
 \mathcal L(g_ih^\beta)\ge0\quad(|\beta|\le n-1),
\]
where $h^\beta=\prod_jh_j^{\beta_j}$. The global constraints are multiplied by products of the constraints on $b$ only. In
hierarchies of Sherali--Adams type~\cite{SheraliAdams,SheraliTuncbilek,LasserreRLT} one multiplies by products of
constraints on both variables, and in~\cite[Eq.~(29)]{PLG} both systems are extended. Wang~\cite{Wang} proves convergence
for sum-of-squares multipliers that depend on one group of variables. Since polytopes are semialgebraic,
Corollary~\ref{cor:rates} gives a convergence rate for these linear programs.

\emph{Polynomial constraints in $b$.} Pl\'avala~\cite{PlavalaTomography} considers inequalities that are affine in $a$ and
polynomial of degree $\ell$ in $b$, and shows that one-sided extensions converge. This case is contained in
Theorem~\ref{thm:main}, because such inequalities are linear constraints on permutation-invariant states of several
copies. We replace $A$ by $A'=AB_1\cdots B_{\ell-1}$ and let $K_C$ be the set of states of $A'B_\ell$ that are invariant
under permutations of $B_1,\dots,B_\ell$ and satisfy the inequalities. By this invariance, a product state $a'\otimes b$ in
$K_C$ has the form $a\otimes b^{\otimes\ell}$. An extension to $n\ge\ell$ copies of $B$ is a feasible
$(1,n-\ell+1)$-extension for the pair $A'B$. Proposition~\ref{prop:coupled}(i) gives the error $\eps+\omega_C(\eps)$ with
$\eps\le2r_B/\sqrt{n-\ell+1}$.

\subsection{Several copies of both systems}\label{sec:both}

In this section we prove Theorem~\ref{thm:copies}. We apply the fixed measurement from Section~\ref{sec:conditioning} to
about half of the copies of each system. The outcome determines the average of the results that one would obtain on the
remaining copies up to an error of order $1/\sqrt m$ for $A$ and $1/\sqrt n$ for $B$. The conditional state of $A_1B_1$
differs from the product of its marginals by the covariance of these two averages, which is at most of order
$1/\sqrt{mn}$ by the Cauchy--Schwarz inequality.

\begin{lemma}[Conditional states of several copies]\label{lem:both}
Let $y\in K_A^{\maxT m}\maxT K_B^{\maxT n}$ be invariant under permutations of $A_1,\dots,A_m$ and of
$B_1,\dots,B_n$. Put $M=\lceil m/2\rceil$ and $N=\lceil n/2\rceil$, and let $1\le j\le M$ and $1\le k\le N$.
There is a measurement on the systems $A_{M+1},\dots,A_m,B_{N+1},\dots,B_n$ such that the conditional state $q$
of the other systems given the outcome, with marginals $a$ on $A_1$ and $b$ on $B_1$, satisfies
\begin{align}
 \E\,\norm{q_{A_1B_1}-a\otimes b}_\pi&\le\frac{9\,r_Ar_B}{\sqrt{mn}},\label{eq:both-pair}\\
 \E\,\norm{q_{A_1\cdots A_jB_1\cdots B_k}-a^{\otimes j}\otimes b^{\otimes k}}_\pi
 &\le c\,\Bigl(\frac{j-1}m+\frac{k-1}n+\frac1{\sqrt{mn}}\Bigr),\label{eq:both-several}
\end{align}
where $c$ depends only on $j$, $k$, $r_A$ and $r_B$.
\end{lemma}

\begin{proof}
\emph{Step 1. The conditional state as an expectation.} We use the fixed measurement for both systems, with the
corresponding coordinates in $\aff K_A\cong\R^{r_A}$ and $\aff K_B\cong\R^{r_B}$. If one of the affine dimensions is
zero, then the system has only one state, and we use the trivial measurement with the result~$0$. Points of $\R^{r_A}$
and $\R^{r_B}$ are also regarded as elements of $V_A$ and $V_B$. Let $e_i$ be the effects of the fixed measurement of
$A$ and $\xi_i$ the corresponding results. Since $\sum_ie_i(a)\xi_i=a$ for all $a\in K_A$, the linear map
$v\mapsto\sum_ie_i(v)\xi_i$ is the identity on $V_A$. The same holds for $B$.

We measure the copies $A_i$ with $i>M$ and $B_l$ with $l>N$, and we denote by $\mathcal F$ the information given by the
outcomes. For the analysis suppose that the remaining copies are measured in the same way afterwards, and let
$Y_1,\dots,Y_m$ and $Z_1,\dots,Z_n$ be the results for all copies of $A$ and of $B$. We apply the identity maps from above
to $j$ copies of $A$ and $k$ copies of $B$ in the state $q$. As $q$ is permutation invariant, this gives
\begin{equation}\label{eq:both-reproduce}
 q_{A_1\cdots A_jB_1\cdots B_k}
 =\E\bigl[Y_{i_1}\otimes\cdots\otimes Y_{i_j}\otimes Z_{l_1}\otimes\cdots\otimes Z_{l_k}\bigm|\mathcal F\bigr]
\end{equation}
for all distinct indices $i_1,\dots,i_j\le M$ and all distinct indices $l_1,\dots,l_k\le N$. In particular,
$a=\E[Y_i\mid\mathcal F]$ for $i\le M$ and $b=\E[Z_l\mid\mathcal F]$ for $l\le N$.

\smallskip
\noindent\emph{Step 2. The averages of the results.}
Let $\overline Y$ be the average of $Y_1,\dots,Y_M$ and $\overline Z$ the average of $Z_1,\dots,Z_N$. We put
$U=\overline Y-a$ and $W=\overline Z-b$, so that $\E[U\mid\mathcal F]=0$ and $\E[W\mid\mathcal F]=0$, and claim that
\begin{equation}\label{eq:both-variance}
 \E|U|^2\le\frac{9r_A^2}m,\qquad\E|W|^2\le\frac{9r_B^2}n .
\end{equation}
By symmetry it suffices to consider $U$. For $m=1$ we have $\E|U|^2\le\E|Y_1|^2=r_A^2$. Let $m\ge2$, and let
$\widetilde Y$ be the average of the results $Y_i$ with $i>M$. Both $\widetilde Y$ and $a=\E[\overline Y\mid\mathcal F]$ are
determined by $\mathcal F$, and among all such vectors $a$ has the smallest mean squared distance from $\overline Y$. Since
the joint distribution of $Y_1,\dots,Y_m$ is invariant under permutations, we obtain
\[
 \E|U|^2\le\E|\overline Y-\widetilde Y|^2=\bigl(r_A^2-\E\,Y_1\cdot Y_2\bigr)\Bigl(\frac1M+\frac1{m-M}\Bigr)
 \le2r_A^2\Bigl(\frac1M+\frac1{m-M}\Bigr)\le\frac{9r_A^2}m .
\]

\smallskip
\noindent\emph{Step 3. One copy of each system.}
The Euclidean unit balls are contained in $K_A$ and in $K_B$. Hence $\norm v\le|v|$ for all $v$ in the kernels of
$1_A$ and $1_B$, for example for $v=U$ and $v=W$. If we average~\eqref{eq:both-reproduce} for $j=k=1$ over all
$i_1\le M$ and $l_1\le N$, we get $q_{A_1B_1}=\E[\overline Y\otimes\overline Z\mid\mathcal F]$. Therefore
\[
 q_{A_1B_1}-a\otimes b=\E[U\otimes W\mid\mathcal F],\qquad
 \norm{q_{A_1B_1}-a\otimes b}_\pi\le\E\bigl[|U||W|\bigm|\mathcal F\bigr],
\]
and~\eqref{eq:both-pair} follows from~\eqref{eq:both-variance} and the Cauchy--Schwarz inequality.

\smallskip
\noindent\emph{Step 4. Several copies.}
To prove~\eqref{eq:both-several}, we average~\eqref{eq:both-reproduce} over all tuples of distinct indices. If tuples
with repeated indices are included, then the average is
$\E[\overline Y^{\otimes j}\otimes\overline Z^{\otimes k}\mid\mathcal F]$. The fraction of such tuples is at most
$j(j-1)/m+k(k-1)/n$, and the norms of all products are bounded by a constant that depends only on $j$, $k$, $r_A$ and
$r_B$. Hence the average changes by at most a constant times $(j-1)/m+(k-1)/n$. We now insert $\overline Y=a+U$ and
$\overline Z=b+W$ and expand the product. The first term is $a^{\otimes j}\otimes b^{\otimes k}$, and the terms with
exactly one factor $U$ or $W$ vanish in the conditional expectation. All other terms contain at least two such factors.
Since $|U|\le2r_A$ and $|W|\le2r_B$, their norms are bounded by a constant times $|U|^2$, $|W|^2$ or $|U||W|$, where
$|U|^2$ occurs only for $j\ge2$ and $|W|^2$ only for $k\ge2$. We take the expectation and use~\eqref{eq:both-variance}
and the Cauchy--Schwarz inequality again.
\end{proof}

For one copy of each system, Lemma~\ref{lem:conditioning} has the better constant $2\min\{r_A,r_B\}$, although only in the
smaller norm $\norm{\cdot}$. This is why we used adaptive measurements there.

\begin{proof}[Proof of Theorem~\ref{thm:copies}]
For $j=1$ and $m\le n$ the claim follows from Theorem~\ref{thm:main}, whose proof is completed in
Section~\ref{sec:onesided-theorem} and does not use the present section. For $k=1$ and $n\le m$ we exchange the
roles of $A$ and $B$. In all other cases we have
\begin{equation}\label{eq:both-cases}
 \frac1{\sqrt{mn}}\le\frac{j-1}m+\frac{k-1}n .
\end{equation}
Indeed, the right-hand side is at least $1/m+1/n$ if $j,k\ge2$. It is at least $1/m$ if $j\ge2$ and $m<n$, and at
least $1/n$ if $k\ge2$ and $n<m$.

If $j>\lceil m/2\rceil$ or $k>\lceil n/2\rceil$, then the right-hand side of~\eqref{eq:both-cases} is at least
$1/2$. For $c\ge4$ the bound~\eqref{eq:both} is then larger than $2$, and we can take the point measure at any
feasible pair. Otherwise let $q$ be the conditional state from Lemma~\ref{lem:both}, with marginals $a$ and $b$, and put
$t=\norm{q_{A_1B_1}-a\otimes b}$. As in the proof of Proposition~\ref{prop:coupled}(i), the state $q_{A_1B_1}$ is
feasible for every outcome, and there is a feasible pair $(a',b')$ with
$\norm{a\otimes b-a'\otimes b'}\le\omega_C(t)$. If we replace the factors one after the other as
in~\eqref{eq:copies}, we get
\[
 \norm{a^{\otimes j}\otimes b^{\otimes k}-a'^{\otimes j}\otimes b'^{\otimes k}}
 \le\max\{j,k\}\,\norm{a\otimes b-a'\otimes b'} .
\]
Let $\mu$ be the distribution of $(a',b')$. Since $\E\,q_{A_1\cdots A_jB_1\cdots B_k}=y_{A_1\cdots A_jB_1\cdots B_k}$,
the error is at most
\[
 \E\,\norm{q_{A_1\cdots A_jB_1\cdots B_k}-a^{\otimes j}\otimes b^{\otimes k}}+\max\{j,k\}\,\E\,\omega_C(t).
\]
By~\eqref{eq:both-several} and~\eqref{eq:both-cases} the first term is at most a constant times
$(j-1)/m+(k-1)/n$. The function $\omega_C$ is concave and nondecreasing with $\omega_C(0)=0$. With Jensen's
inequality and~\eqref{eq:both-pair} we obtain
\[
 \E\,\omega_C(t)\le\omega_C\Bigl(\frac{9r_Ar_B}{\sqrt{mn}}\Bigr)
 \le(1+9r_Ar_B)\,\omega_C\Bigl(\frac1{\sqrt{mn}}\Bigr).\qedhere
\]
\end{proof}

\begin{example}[Optimality of Theorem~\ref{thm:copies}]\label{ex:additional}
We show that for fixed $j$ and $k$ the order of the right-hand side of~\eqref{eq:both} cannot be improved. It suffices to
find for each of the four terms extensions whose error is at least of the order of this term. For the first term let $m$
be even, and let the signs $A_1,\dots,A_m$ be uniformly distributed over all strings with $A_1+\dots+A_m=0$. The square of
this sum has the expectation $m+m(m-1)\E[A_1A_2]=0$, so that $\E[A_1A_2]=-1/(m-1)$. For a mixture of product states
$a\otimes a$ we have $\E[A_1A_2]=\int(\E_aA)^2\dd\mu\ge0$. If at least two copies of $A$ are retained, the error is
therefore at least $1/(m-1)$. For odd $m$ one discards a copy from level $m+1$. The same applies to $B$ and the second
term. For the third term we refer to Example~\ref{ex:singlet}.

For the last term we use the constraint from the proof of Proposition~\ref{prop:sharp}. The proposition shows that the
largest error for $j=k=1$ is of the order of this term. For other $j$ and $k$ it is at least as large, because one can
discard copies. For this constraint the largest error even has the order of the whole right-hand side
of~\eqref{eq:both}, for all $m$ and $n$. Indeed, the third term is smaller than the last one, since
$1/\max\{m,n\}\le(mn)^{-1/2}\le\varphi((mn)^{-1/2})$. For the first term we use that the copies of $A$ contain signs
$R_1,\dots,R_m$. We give them the distribution of $A_1,\dots,A_m$ above, put $T=U=0$, choose independent uniform signs
$S$, and take independent copies of a feasible product state for the second group of variables. Both sides
of~\eqref{eq:sharp-constraint} for the first group then vanish conditioned on all other copies, so this is a feasible
extension. With the two groups exchanged, the same works for $B$ and the second term. For the local inequality
constraints in Example~\ref{ex:local-inequalities} the largest error also has the order of the right-hand side
of~\eqref{eq:both} if one adds a further sign without a constraint to each system.
\end{example}

\section{Local constraints and the rate \texorpdfstring{$1/n$}{1/n}}\label{sec:onesided}

This section contains the second part of the proof of Theorem~\ref{thm:main}. We show that one-sided extensions without
constraints converge with the rate $1/n$ (Proposition~\ref{prop:onesided}). The state spaces are arbitrary, so this also
covers local equality constraints, which can be built into the state spaces (Section~\ref{sec:separate}). The proof of
Theorem~\ref{thm:main} is completed in Section~\ref{sec:onesided-theorem}. In Section~\ref{sec:marginals} we show that the
rate $1/n$ is optimal and that the mixtures from Section~\ref{sec:coupled} do not reach it.
Sections~\ref{sec:reduction} and~\ref{sec:barrier} contain the main part of the proof of Proposition~\ref{prop:onesided}.

\subsection{Local constraints}\label{sec:separate}

Let $L_A\subseteq K_A$ and $L_B\subseteq K_B$ be nonempty closed convex sets, and consider the local constraints
$a\in L_A$ and $b\in L_B$. There are two ways to impose them on an extension. The first is to use the constraint
$K_C=\{q:q_A\in L_A,\ q_B\in L_B\}$ on the pair $AB$. In a feasible $(1,n)$-extension the state of $B_1$ then belongs to
$L_B$ conditioned on the other copies of $B$, but not necessarily conditioned on $A$ (Figure~\ref{fig:extensions}(d)).
Proposition~\ref{prop:coupled}(ii) gives the rate $1/\sqrt n$, and this is optimal by Example~\ref{ex:signs}. For linear
equality constraints on $B$, conditions on the joint state of only two copies of $B$ already suffice for this rate
(Proposition~\ref{prop:two-copies}). The second way is to require that the state of $B_1$ belongs to $L_B$ conditioned
on all other systems, including $A$ (Figure~\ref{fig:extensions}(c)). For linear equality constraints the rate then
improves to $1/n$.

The reason is that $L_A$ and $L_B$ are state spaces themselves. If they replace $K_A$ and $K_B$, then no constraint is
left, and we only have to study permutation-invariant states $y\in L_A\maxT L_B^{\maxT n}$. In applications one usually
starts with an extension over the original state spaces, for example a density matrix, that satisfies the constraints
conditioned on all other systems. For linear equality constraints the two descriptions agree, also for several copies
of $A$.

\begin{lemma}[Local equality constraints]\label{lem:affine}
Suppose that $L_A$ and $L_B$ are given by linear equality constraints, that is, $L_A=K_A\cap\aff L_A$ and
$L_B=K_B\cap\aff L_B$. Let $y\in K_A^{\maxT m}\maxT K_B^{\maxT n}$ be such that, conditioned on every outcome of nonzero
probability of local measurements on the other systems, the state of each $A_i$ belongs to $L_A$ and the state of each
$B_i$ belongs to $L_B$. Then $y\in L_A^{\maxT m}\maxT L_B^{\maxT n}$.
\end{lemma}

\begin{proof}
As in the proof of Lemma~\ref{lem:lift}, the assumption implies
$y\in\spanof(L_A)^{\otimes m}\otimes\spanof(L_B)^{\otimes n}$. It remains to show that $y$ is nonnegative on products of
functions in $A(L_A)^+$ and $A(L_B)^+$. Since $L_A=K_A\cap\aff L_A$, the cone over $L_A$ is $C_A\cap\spanof(L_A)$. By
the bipolar theorem in $\spanof(L_A)$, every function in $A(L_A)^+$ is therefore a limit of restrictions of functions in
$A(K_A)^+$. The same holds for $B$. Since $y$ is nonnegative on products of functions in $A(K_A)^+$ and $A(K_B)^+$, the
claim follows by continuity.
\end{proof}

For inequality constraints the lemma is false, because nonnegative functions on $L_B$ need not be limits of restrictions
of nonnegative functions on $K_B$ (Figure~\ref{fig:slices}). The assumption of the lemma is then weaker than its
conclusion, and the rate $1/n$ is lost.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
  \begin{scope}
    \fill[slate!5] (0,0) circle (1.5);
    \fill[inkamber!28] (-17.46:1.5) arc[start angle=-17.46,end angle=125,radius=1.5] -- cycle;
    \draw[slate,line width=0.8pt] (0,0) circle (1.5);
    \coordinate (p) at (-17.46:1.5);
    \coordinate (s) at (125:1.5);
    \draw[slate!80,densely dashed] (-2.05,-0.45) -- (2.05,-0.45) node[right,text=black] {$h=0$};
    \draw[inkamber,line width=0.9pt] ($(p)!-0.17!(s)$) -- ($(p)!1.17!(s)$) node[left=1pt,text=black] {$f=0$};
    \draw[inkblue,line width=0.9pt] ($(p)+(72.54:-0.75)$) -- ($(p)+(72.54:1.75)$)
      node[right=2pt,text=black] {$f+\lambda h=0$};
    \draw[inkgreen,line width=2pt] (-1.4309,-0.45) -- (1.4309,-0.45);
    \fill[inkgreen] (p) circle (2pt);
    \node at (0,-0.78) {$L_B$};
    \node at (-0.82,0.28) {$K_B$};
    \node at (0.54,0.80) {$f<0$};
    \node[anchor=base] at (0,-2.1) {(a) linear equality $h=0$};
  \end{scope}
  \begin{scope}[xshift=74mm]
    \fill[inkgreen!14] (0,0) circle (1.5);
    \fill[inkamber!28] (-17.46:1.5) arc[start angle=-17.46,end angle=-162.54,radius=1.5] -- cycle;
    \draw[slate,line width=0.8pt] (0,0) circle (1.5);
    \draw[slate!80,densely dashed] (-2.05,-0.45) -- (2.05,-0.45) node[right,text=black] {$g=0$};
    \draw[inkgreen,line width=2pt] (-162.54:1.5) arc[start angle=-162.54,end angle=-377.46,radius=1.5] -- cycle;
    \node at (0,0.45) {$L_B$};
    \node at (0,-0.95) {$g<0$};
    \node[anchor=base] at (0,-2.1) {(b) linear inequality $g\ge0$};
  \end{scope}
\end{tikzpicture}%
%
\caption{Nonnegative functions on a constrained set $L_B$ inside a state space $K_B$. (a) The function $f$ is
nonnegative on $L_B=\{h=0\}$ and negative on the shaded part of $K_B$. If we add a suitable multiple of $h$, then $f$ does
not change on $L_B$ and becomes nonnegative on $K_B$. (b) The function $g$ is nonnegative on $L_B=\{g\ge0\}$ and negative
on the shaded part of $K_B$. Its values on $L_B$ determine it everywhere, so it cannot be corrected in this way.}
\label{fig:slices}
\end{figure}

\begin{example}[Inequality constraints]\label{ex:local-inequalities}
Let $A$ and $B$ be signs with the constraints $\E A\ge0$ and $\E B\ge0$. The sets $L_A$ and $L_B$ are segments, that is,
state spaces of classical bits. With these state spaces the relaxation is exact without any extension, because
$L_A\maxT L_B=L_A\minT L_B$.

Now suppose that the constraints only hold conditioned on all other systems. Let $m$ and $n$ be odd, let
$A_1,\dots,A_m,B_1,\dots,B_n$ be independent uniform signs, and condition on the event that $A_1+\dots+A_m>0$ or
$B_1+\dots+B_n>0$. This event is increasing in each sign, so every sign has nonnegative mean conditioned on all others.
It has probability $3/4$. On its complement both sums are negative, and with $\beta_n$ as in~\eqref{eq:beta} the
complement contributes $\beta_m\beta_n/4$ to the original mean of $A_1B_1$, which is zero. Hence
$\E[A_1B_1]=-\beta_m\beta_n/3$ after conditioning, whereas $\E[AB]\ge0$ for all states in $L_A\minT L_B$. The error is
therefore at least of order $(mn)^{-1/2}$, also for even $m$ or $n$, since copies can be discarded. By
Proposition~\ref{prop:coupled}(ii) this is the exact order.
\end{example}

\subsection{Extensions without constraints}\label{sec:onesided-theorem}

We now consider extensions without constraints over arbitrary state spaces $K_A$ and $K_B$. By Lemma~\ref{lem:affine}
this includes local equality constraints. The following proposition is stated for the norm $\norm{\cdot}_\pi$, which is
at least as large as $\norm{\cdot}$.

\begin{proposition}[The rate $1/n$ without constraints]\label{prop:onesided}
Let $y\in K_A\maxT K_B^{\maxT n}$ be invariant under permutations of $B_1,\dots,B_n$.
\begin{enumerate}[label=(\roman*)]
\item Let $d=\min\{r_A,r_B\}$. There is a separable state $s\in K_A\minT K_B$ with
      \[
       s_A=y_A,\qquad\norm{y_{AB_1}-s}_\pi\le\frac{84\,d(d+2)}{n}.
      \]
\item For every $1\le k\le n$ there is a probability measure $\nu$ on $K_A\times K_B$ with
      \[
       \int a\dd\nu(a,b)=y_A,\qquad
       \Bigl\lVert y_{AB_1\cdots B_k}-\int a\otimes b^{\otimes k}\dd\nu(a,b)\Bigr\rVert_\pi
       \le\frac{c(k,r_B)}{n},
      \]
      where $c(k,r_B)$ depends only on $k$ and $r_B$.
\end{enumerate}
\end{proposition}

Both parts preserve the marginal on $A$, and the constant in~(ii) does not depend on $A$. For $k=1$, part~(ii) follows
from part~(i). We prove part~(i), which contains the main idea and has an explicit constant, in
Sections~\ref{sec:reduction} and~\ref{sec:barrier}. The additional steps for $k\ge2$ are given in
Appendix~\ref{app:copies}. We now combine the proposition with the results of Section~\ref{sec:coupled}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Put $\delta=(mn)^{-1/2}$. If $n<2k$, then the right-hand side of~\eqref{eq:main} with $c=4k$ is larger than $2$, and we can
take the point measure at any feasible pair. Let $n\ge2k$.

\smallskip
\noindent\emph{Case 1. Some product state has distance at least $\delta$ from $K_C$.} Then $\delta\le\omega_C(\delta)$ by
Lemma~\ref{lem:modulus}(ii), and it suffices to use Proposition~\ref{prop:coupled}. We keep
$m'=\min\{m,\lfloor n/(2k)\rfloor\}$ copies of $A$ and discard the others. Since $m'\ge m/(4k)$ and $n-(k-1)m'\ge n/2$, the
number $\eps$ in~\eqref{eq:eps} for $m'$ and $n$ is at most $c_1\delta$ with $c_1=\max\{1,4\sqrt{2k}\,r_B\}$. The function
$\omega_C$ is concave and nondecreasing with $\omega_C(0)=0$, so $\omega_C(\eps)\le c_1\omega_C(\delta)$. By
Proposition~\ref{prop:coupled}(i) the error is at most
\[
 k\bigl(\eps+\omega_C(\eps)\bigr)\le kc_1\bigl(\delta+\omega_C(\delta)\bigr)\le2kc_1\,\omega_C(\delta).
\]

\noindent\emph{Case 2. Every product state has distance less than $\delta$ from $K_C$.} By~\eqref{eq:modulus} its distance
from $P_C$ is then at most $\omega_C(\delta)$. We discard all copies of $A$ but one and first ignore the constraint.
Proposition~\ref{prop:onesided}(ii) gives a mixture of product states $a\otimes b^{\otimes k}$ that has distance at most
$c(k,r_B)/n$ from $y_{A_1B_1\cdots B_k}$. By Carath\'eodory's theorem we may assume that this mixture is finite. We
replace every pair $(a,b)$ in it by a feasible pair $(a',b')$ with $\norm{a\otimes b-a'\otimes b'}\le\omega_C(\delta)$.
By~\eqref{eq:copies} this changes the mixture by at most $k\,\omega_C(\delta)$. The error is therefore at most
$c(k,r_B)/n+k\,\omega_C(\delta)$.

\smallskip
\noindent\emph{The explicit bound for $k=1$.} Let $d=\min\{r_A,r_B\}$. If $d=0$, then all states of $AB$ are product states
and the error is zero. Let $d\ge1$. In Case~1 we need not discard copies of $A$. We then have $\eps=2d\delta$, and the
error is at most $\eps+\omega_C(\eps)\le4d\,\omega_C(\delta)$. In Case~2 we use Proposition~\ref{prop:onesided}(i). This
gives~\eqref{eq:explicit}.
\end{proof}

\emph{Quantum states.} By~\eqref{eq:norms} the bounds in Proposition~\ref{prop:onesided} also hold in the trace norm. With
Lemma~\ref{lem:affine} we obtain the following statement about local equality constraints.

\begin{corollary}[Quantum states with local equality constraints]\label{cor:quantum}
Let $\Lambda_A$ and $\Lambda_B$ be linear maps on the operators on $A$ and on $B$. Let $\rho$ be a density matrix on
$AB_1\cdots B_n$ that is invariant under permutations of $B_1,\dots,B_n$ and satisfies
\[
 (\Lambda_A\otimes\id)(\rho)=0,\qquad
 (\id_{AB_1\cdots B_{n-1}}\otimes\Lambda_B)(\rho)=0 .
\]
For $1\le k\le n$ there is a probability measure $\nu$ on pairs of density matrices $(\alpha,\beta)$ with
$\Lambda_A(\alpha)=0$ and $\Lambda_B(\beta)=0$ such that $\int\alpha\dd\nu=\rho_A$ and
\[
 \Bigl\lVert\rho_{AB_1\cdots B_k}-\int\alpha\otimes\beta^{\otimes k}\dd\nu\Bigr\rVert_1
 \le\frac cn ,
\]
where $c$ depends only on $k$ and on the dimension of $B$. For $k=1$ one can take $c=84\,d(d+2)$, where $d$ is the smaller
affine dimension of the two constrained sets.
\end{corollary}

\begin{proof}
Let $L_A$ and $L_B$ be the sets of density matrices that satisfy the linear constraints. Conditioned on any outcome of
measurements on the other systems, the state of $A$ is annihilated by $\Lambda_A$ and the state of $B_n$ by $\Lambda_B$.
By permutation invariance the latter holds for every copy of $B$. Lemma~\ref{lem:affine} gives
$\rho\in L_A\maxT L_B^{\maxT n}$, and Proposition~\ref{prop:onesided} applies with the state spaces $L_A$ and $L_B$. The
norm $\norm{\cdot}_\pi$ formed with $L_A$ and $L_B$ is at least as large as the trace norm.
\end{proof}

If $\Lambda_B=\mathcal T-\id$ with a channel $\mathcal T$, then the second constraint says that $\rho$ is a fixed point
of $\mathcal T$ acting on one copy of $B$. This is the situation in~\cite[Theorem~5.4]{KZ}, where
$\rho_{AB_1\cdots B_k}$ is approximated by products of conditional states with an error of order $1/\sqrt n$.
In~\cite[Section~8]{KZ} it is asked whether this rate is optimal. For fixed $k$ the answer depends on the approximation.
The mixture in~\cite{KZ} has the same marginals on $A$ and on $B$ as $\rho$, and for such mixtures the rate is optimal
by Proposition~\ref{prop:marginals}(ii) below, already for $\mathcal T=\id$. If the marginal on $B$ may change, then the
optimal rate is $1/n$ by Corollary~\ref{cor:quantum} and Example~\ref{ex:singlet}. For fixed points this upper bound
also follows from bounds without constraints and the projection argument in~\cite[Section~5.5]{ZBPPT}. The equality
constraints that define quantum channels are not of this form if the input and the output have dimension at least two.
Since the maximally mixed state satisfies them, the channel $\mathcal T$ would be unital, and the fixed points of a
unital channel form an algebra. The operators whose marginal on the input is a multiple of the identity do not form an
algebra. For quantum states without constraints, bounds with a better dependence on the dimension are
known~\cite{CKMR,JWX}. For local constraints, Proposition~\ref{prop:log-local} contains a bound of order $1/\sqrt n$ in
the norm $\norm{\cdot}$ that depends only logarithmically on the dimension.

\emph{Convex relaxations.} Consider the relaxation $f_{1,n}$ of Section~\ref{sec:optimization} without constraints besides
those contained in $K_A$ and $K_B$. Adding a constant to $f$, we may assume that $\max f=-\min f$ on $K_A\times K_B$. Then
Proposition~\ref{prop:onesided}(i) gives
\begin{equation}\label{eq:gap}
 0\le f^*-f_{1,n}\le\frac{42\,d(d+2)}{n}\,\Bigl(\max_{K_A\times K_B}f-\min_{K_A\times K_B}f\Bigr).
\end{equation}

\emph{Two-sided extensions.} If both systems are extended, then we can discard all copies but one of the system with fewer
copies. This gives the rate $1/\max\{m,n\}$, which is known for quantum states without constraints~\cite{ZBPPT}.
Proposition~\ref{prop:coupled}(ii) with $K_C=K_A\maxT K_B$ gives the bound $2d/\sqrt{mn}$ in the norm $\norm{\cdot}$, and it
preserves both marginals. For $m=n$ this is again of order $1/n$, with a constant that is only linear in $d$. For quantum
states of fixed dimensions it removes the logarithm from the bound of order $\sqrt{\log n}/n$
in~\cite[Theorem~5.1]{KZ}.

\subsection{Marginals and optimality}\label{sec:marginals}

The mixtures in Proposition~\ref{prop:coupled}(ii) and the approximations in~\cite{BBFS,ZKSP,KZ} consist of products of
conditional states, so they have the same marginals as $y_{A_1B_1}$ on $A$ and on $B$. For one-sided extensions this
limits the rate to $1/\sqrt n$, as the following proposition shows. Proposition~\ref{prop:onesided} preserves only the
marginal on $A$.

\begin{proposition}[Preserving both marginals]\label{prop:marginals}
Let $n\ge1$.
\begin{enumerate}[label=(\roman*)]
\item For every $x\in\Sigma^{1,n}$ there is a separable state $s$ with $s_A=x_A$, $s_B=x_B$ and
      $\norm{x-s}_\pi\le d/\sqrt n$, where $d=\min\{r_A,r_B\}$.
\item Let $A$ and $B$ be qubits. There is a state $x\in\Sigma^{1,n}$ such that all separable states $s$ with $s_B=x_B$
      satisfy $\norm{x-s}\ge(1-1/\sqrt2)/\sqrt n$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(i) is proved in Appendix~\ref{app:both}. For part~(ii), let $|\psi_n\rangle$ be the normalized sum of the $n$
computational basis vectors of Hamming weight one, and let $x$ be the marginal on $AB_1$ of the pure state
\[
 \tfrac{1}{\sqrt2}\bigl(|1\rangle|0\rangle^{\otimes n}+|0\rangle|\psi_n\rangle\bigr).
\]
With the Pauli matrices $X$ and $Y$ let $W=(X\otimes X+Y\otimes Y)/2$. Since $(I\otimes I\pm W)/2$ are sums of products of
positive operators, $\norm{W}_*\le1$. The operator $W$ exchanges $|01\rangle$ and $|10\rangle$ and annihilates
$|00\rangle$ and $|11\rangle$. A direct computation gives
\[
 W(x)=\frac{1}{\sqrt n},\qquad\langle1|x_B|1\rangle=\frac{1}{2n}.
\]
For a product state $\alpha\otimes\beta$ with $p=\langle1|\beta|1\rangle$ we have
$W(\alpha,\beta)\le2|\alpha_{01}||\beta_{01}|\le\sqrt p$. Since the square root is concave, every separable state $s$ with
$s_B=x_B$ satisfies $W(s)\le\sqrt{\langle1|s_B|1\rangle}=1/\sqrt{2n}$. Hence
$\norm{x-s}\ge W(x)-W(s)\ge(1-1/\sqrt2)/\sqrt n$.
\end{proof}

The rate $1/n$ in Proposition~\ref{prop:onesided} is optimal, even if no marginal has to be preserved. We state the
example for general dimension $M$, because it is used again in Section~\ref{sec:coding}.

\begin{example}[The rate $1/n$ is optimal]\label{ex:singlet}
Let $\Pi_n$ be the projection onto the symmetric subspace of $(\CC^M)^{\otimes n}$, whose dimension is
$h_n=\binom{M+n-1}{n}$, and let $\operatorname{vec}(T)=\sum_{i,j}T_{ij}|i\rangle\otimes|j\rangle$. The unit vector
$h_n^{-1/2}\operatorname{vec}(\Pi_n)$ is a state of $A_1\cdots A_nB_1\cdots B_n$ that is invariant under permutations of
the copies of $A$ and of the copies of $B$. Let $x_n$ be its marginal on $A_1B_1$, and let $\Phi$ be the projection onto
$|\phi\rangle=M^{-1/2}\sum_j|jj\rangle$. Then
\begin{equation}\label{eq:overlap}
 \tr(\Phi x_n)=\frac{M+n-1}{Mn}=\frac1M+\frac{M-1}{Mn}.
\end{equation}
To see this, write $\Pi_n=n^{-1}\sum_{j=1}^nS_{1j}(I\otimes\Pi_{n-1})$, where $S_{1j}$ exchanges the factors $1$ and $j$
and $S_{11}=I$. Taking the partial trace over the first factor gives $\tr_1\Pi_n=\frac{M+n-1}{n}\,\Pi_{n-1}$. The
projection of $h_n^{-1/2}\operatorname{vec}(\Pi_n)$ onto $|\phi\rangle$ in the systems $A_1B_1$ is
$(Mh_n)^{-1/2}\operatorname{vec}(\tr_1\Pi_n)$, and its squared norm is~\eqref{eq:overlap}, because
$h_n=\frac{M+n-1}{n}h_{n-1}$. For extensions that are density matrices, the value~\eqref{eq:overlap} is the known
threshold for the $(1,n)$-extendibility of isotropic states~\cite[Theorem~III.8]{JV}, see also~\cite{Werner}.

For $M=2$ let $W=(4\Phi-I)/3=(X\otimes X-Y\otimes Y+Z\otimes Z)/3$, so that $\norm{W}_*\le1$. Separable states satisfy
$\tr(\Phi s)\le1/2$ and hence $W(s)\le1/3$, while $W(x_n)=1/3+2/(3n)$. Thus $x_n\in\Sigma^{1,n}$ has distance at least
$2/(3n)$ from all separable states. The same bound applies if $k>1$ copies are retained, because one can discard all but
one of them. Since $x_n$ even belongs to $\Sigma^{n,n}$, the rate $1/\max\{m,n\}$ for two-sided extensions is optimal as
well.
\end{example}

\subsection{Reduction to a single inequality}\label{sec:reduction}

We now prove Proposition~\ref{prop:onesided}(i). By duality it is a statement about linear inequalities that hold for
all separable states. We have to bound by how much a state with a $(1,n)$-extension can violate such an inequality.

\begin{proposition}[Violation of an inequality]\label{prop:scalar}
Let $g$ be a bilinear form on $V_A\times V_B$ and $u\in A(K_A)$ such that
\[
 0\le g(a,b)\le u(a)\qquad\text{for all }a\in K_A,\ b\in K_B .
\]
Then every $x\in\Sigma^{1,n}$ satisfies
\[
 -g(x)\le\frac{42\,d(d+2)}{n}\,u(x_A),\qquad d=\min\{r_A,r_B\}.
\]
\end{proposition}

For $g=f-\min f$ and $u=\max f-\min f$ we recover~\eqref{eq:gap}. For Proposition~\ref{prop:onesided} it is important
that $u$ may depend on $a$. This is what allows us to preserve the marginal on $A$.

\begin{proof}[Proof of Proposition~\ref{prop:onesided}(i)]
Put $x=y_{AB_1}$ and $\delta=42d(d+2)/n$, and suppose that no separable state $s$ with $s_A=x_A$ satisfies
$\norm{x-s}_\pi\le2\delta$. Then $(x_A,x)$ does not belong to the compact convex set
\[
 \bigl\{(s_A,s+v):s\in K_A\minT K_B,\ \norm{v}_\pi\le2\delta\bigr\}\subseteq
 V_A\times(V_A\otimes V_B).
\]
By separation there are a linear functional $\lambda$ on $V_A$ and a bilinear form $W$ with
\[
 W(x)-\lambda(x_A)>\max_s\bigl(W(s)-\lambda(s_A)\bigr)+2\delta\norm{W}_{\pi,*},
\]
where the maximum is over all separable states. The choice $s=x_A\otimes x_B$ shows that $W$ is not zero. We may
therefore assume $\norm{W}_{\pi,*}=1$, that is, $|W|\le1$ on $K_A\times K_B$. Let $\gamma$ be the maximum on the right-hand
side and put $\ell=\lambda+\gamma1_A$. Then
\begin{equation}\label{eq:separation}
 \ell(a)\ge W(a,b)\quad(a\in K_A,\ b\in K_B),\qquad W(x)-\ell(x_A)>2\delta .
\end{equation}
We may also assume $\ell(x_A)\le1$. Otherwise we replace $\ell$ by $1_A$, which preserves both properties
in~\eqref{eq:separation}. Now let $g=\ell\otimes1_B-W$ and $u=\ell+1_A$. Then $0\le g(a,b)\le u(a)$ on $K_A\times K_B$, and
Proposition~\ref{prop:scalar} gives
\[
 W(x)-\ell(x_A)=-g(x)\le\delta u(x_A)=\delta(\ell(x_A)+1)\le2\delta .
\]
This contradicts~\eqref{eq:separation}.
\end{proof}

Proposition~\ref{prop:scalar} follows from the case of constant $u$, in which the bound may depend on $r_A$.

\begin{lemma}[Constant upper bound]\label{lem:bounded}
Let $g$ be a bilinear form with $0\le g(a,b)\le1$ on $K_A\times K_B$, and let $x\in\Sigma^{1,n}$. Then
\[
 -g(x)\le\frac{42(r_A+1)d}{n},\qquad d=\min\{r_A,r_B\}.
\]
\end{lemma}

\begin{proof}[Proof of Proposition~\ref{prop:scalar} from Lemma~\ref{lem:bounded}]
Adding a small positive constant to $u$, we may assume $u>0$ on $K_A$. We forget everything about the state of $A$ except
for the numbers $u(a)$ and $g(a,b)$, $b\in K_B$. This replaces $K_A$ by a state space whose affine dimension is bounded in
terms of $r_B$. Formally, consider the linear map
\[
 T\colon V_A\to\R\times V_B^*,\qquad T(v)=\bigl(u(v),g(v,\cdot)\bigr).
\]
The set $K'=\{T(v):v\in C_A,\ u(v)=1\}$ is compact and convex, because $u$ is positive on $C_A\setminus\{0\}$. It is a
state space whose unit effect is the first coordinate. Its affine dimension $r'$ satisfies $r'\le r_A$ and
$r'\le r_B+1$, so $r'+1\le d+2$. The bilinear form $g'((t,h),b)=h(b)$ satisfies $0\le g'\le1$ on $K'\times K_B$. If $y$ is a
$(1,n)$-extension of $x$, then $(T\otimes\id)(y)/u(x_A)$ is a $(1,n)$-extension of $x'=(T\otimes\id)(x)/u(x_A)$ over $K'$
and $K_B$. Since $g'(x')=g(x)/u(x_A)$, Lemma~\ref{lem:bounded} for $K'$ and $K_B$ proves the claim.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:bounded}}\label{sec:barrier}

\emph{The idea.} As in Section~\ref{sec:conditioning}, we measure $B_1,B_2,\dots$ one after the other and follow the
conditional state $a$ of $A$. Let $q$ be the conditional state of $A$ and the next copy of $B$, with marginals $a$ and
$b$, and let $X=g(a,b)-g(q)$. If $g(q)<0$, then $X>g(a,b)\ge0$. In particular, $q$ is not a product state, and a
measurement of $B$ can change $a$. In Section~\ref{sec:conditioning} the mean squared change in each step was at least
the square of the distance between $q$ and $a\otimes b$, and this led to the rate $1/\sqrt n$. Now we use that $g$ is
nonnegative on product states. Consider effects of the form $g(v,\cdot)$, where $v$ and $a-v$ belong to $C_A$. The
probability $p=g(v,b)$ of such an effect is at most $g(a,b)$ and hence smaller than $X$. If the outcome changes the state
of $A$ by a distance of order $X/p$, then its contribution to the mean squared change is of order $X^2/p\ge X$, that is, at
least linear in the violation. If the total change is bounded, then the violation is $O(1/n)$ after $n$ steps.

There are two difficulties. First, the vectors $v$ that can be used depend on $a$. If $a$ is close to the boundary of
$C_A$, then $v$ is short in the directions that lead out of the cone, and the change of the state may be small in a fixed
norm. We therefore use a norm that depends on $a$ and becomes large near the boundary. The Hessian of a barrier function
for $C_A$ defines such a norm. Second, the barrier function is unbounded. To bound the total change, we evaluate it at
$a_*+a$ with a fixed reference state $a_*$. The probability $p$ is then only bounded by $g(a,b)+g(a_*,b)$, and the second
term can be much larger than $X$. We therefore use the first half of the measurements to find a reference state for which
this term is small on average, and argue by induction on~$n$.

\smallskip
\noindent\emph{The barrier function.} Let $C=C_A$, let $C^*=A(K_A)^+$ be the dual cone, and put $D=\dim V_A=r_A+1$. We may
assume $r_A,r_B\ge1$, since otherwise all states of $AB$ are product states and $g(x)\ge0$. For $z$ in the interior of $C$
let
\begin{equation}\label{eq:barrier}
 \Psi(z)=\log\int_{C^*}e^{-\ell(z)}\dd\ell ,
\end{equation}
where $\dd\ell$ is a fixed Lebesgue measure on $V_A^*$. Up to additive constants, this is $-\sum_i\log z_i$ for a classical
system and $-N\log\det z$ for a quantum system with an $N$-dimensional Hilbert space. Let $Z$ be a random element of
$C^*$ with density $e^{-\ell(z)-\Psi(z)}$. Differentiation shows that the gradient of $\Psi$ at $z$ is $-\E Z$ and that the
Hessian is the covariance of $Z$. We write
\[
 \norm{v}_z=\Var\bigl(Z(v)\bigr)^{1/2}\qquad(v\in V_A)
\]
for the corresponding norm (Figure~\ref{fig:barrier}). We need two properties of $\Psi$.
\begin{enumerate}[label=(P\arabic*),leftmargin=3em]
\item $\Psi(cz)=\Psi(z)-D\log c$ for $c>0$, and $\Psi(z+v)\le\Psi(z)$ for $v\in C$.
\item If $z$ and $z+h$ are interior points of $C$, then
      \[
       \Psi(z+h)\ge\Psi(z)+\nabla\Psi(z)[h]+\frac{\norm{h}_z^2}{2(1+\norm{h}_z)} .
      \]
\end{enumerate}
Property~(P1) follows from~\eqref{eq:barrier}. For~(P2) let $\varphi(t)=\Psi(z+th)$. Up to the sign, $\varphi'''(t)$ is the
third central moment of $Z(h)$, where $Z$ now has the density for the point $z+th$. Since $Z(h)$ is a log-concave random
variable, $|\varphi'''|\le2(\varphi'')^{3/2}$ by~\cite[Lemma~2]{BubeckEldan}. This means that the derivative of
$(\varphi'')^{-1/2}$ has modulus at most one. With $s=\norm{h}_z$ we get $\varphi''(t)\ge s^2/(1+ts)^2$ for
$0\le t\le1$, and hence
\[
 \varphi(1)-\varphi(0)-\varphi'(0)\ge\int_0^1\frac{(1-t)s^2}{(1+ts)^2}\dd t
 =s-\log(1+s)\ge\frac{s^2}{2(1+s)} .
\]
Thus $\Psi$ is self-concordant, and up to a constant it is the universal barrier of $C$~\cite{LeeYue}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
  \begin{scope}[scale=2.15,yshift=-1.75mm]
    \draw[slate,fill=slate!5,line width=0.8pt] (0.7071,-0.4082) -- (-0.7071,-0.4082) -- (0,0.8165) -- cycle;
    \foreach \x/\y/\a/\b/\t in {0/0/0.1667/0.1667/0,
      0.495/-0.2858/0.0853/0.05/-30,-0.495/-0.2858/0.0853/0.05/30,0/0.5715/0.0853/0.05/90,
      0/-0.3103/0.23/0.0486/0,0.2687/0.1551/0.23/0.0486/-60,-0.2687/0.1551/0.23/0.0486/60}{
      \draw[inkblue,fill=inkblue!14,rotate around={\t:(\x,\y)}] (\x,\y) ellipse ({\a} and {\b});
      \fill[inkblue] (\x,\y) circle (0.55pt);}
  \end{scope}
  \begin{scope}[xshift=62mm,scale=1.45]
    \draw[slate,fill=slate!5,line width=0.8pt] (0,0) circle (1);
    \draw[inkblue,fill=inkblue!14] (0,0) circle (0.25);
    \fill[inkblue] (0,0) circle (0.8pt);
    \foreach \t in {0,60,120,180,240,300}{
      \begin{scope}[rotate=\t]
        \draw[inkblue,fill=inkblue!14] (0.78,0) ellipse (0.0772 and 0.1564);
        \fill[inkblue] (0.78,0) circle (0.8pt);
      \end{scope}}
  \end{scope}
  \node[anchor=base] at (0,-1.95) {(a) classical, three values};
  \node[anchor=base] at (6.2,-1.95) {(b) qubit};
\end{tikzpicture}%
%
\caption{Balls of radius $\frac12$ in the norm $\norm{\cdot}_a$ around several states $a$ of a classical system with
three values and of a qubit (section through the centre of the Bloch ball). Near the boundary the balls are short in the
directions that lead out of the state space, so changes in these directions have a large norm.}
\label{fig:barrier}
\end{figure}

The next lemma provides the vectors $v$ for the effects $g(v,\cdot)$. It will be applied to a map $M$ that describes the
change of the state of $A$ and has the trace $g(q)-g(a,b)$.

\begin{lemma}[A trace inequality]\label{lem:trace}
Let $z$ be an interior point of $C$ and let $M\ne0$ be a linear map on $V_A$. There is $v\in V_A$ with
\[
 z\pm v\in C\qquad\text{and}\qquad\norm{Mv}_z\ge\frac{|\tr M|}{\sqrt{2\rank M}} .
\]
\end{lemma}

\begin{proof}
Identify $V_A$ with $\R^D$ such that $\norm{\cdot}_z$ is the Euclidean norm, and identify $V_A^*$ with $\R^D$ by the dual
coordinates. Let $Z$ and $Z'$ be independent with density $e^{-\ell(z)-\Psi(z)}$ on $C^*$.
Then $Y=Z-Z'$ has mean zero and covariance $2I$. Its density $f$ satisfies
\begin{equation}\label{eq:shift}
 f(y\pm k)\ge e^{-k(z)}f(y)\qquad(y\in\R^D,\ k\in C^*).
\end{equation}
Indeed, a shift of $Z$ by $k$ stays in $C^*$ and changes the density by the factor $e^{-k(z)}$. This gives the bound for
$+k$, and shifting $Z'$ gives it for $-k$. Since $f$ does not vanish identically and $C^*$ spans $\R^D$, \eqref{eq:shift}
shows that $f$ is positive and that $\log f$ is Lipschitz continuous. At almost every point $y$ the vector
$v(y)=-\nabla\log f(y)$ therefore exists, and~\eqref{eq:shift} gives $|k(v(y))|\le k(z)$ for all $k\in C^*$, that is,
$z\pm v(y)\in C$.

Integration by parts yields $\E\bigl[v(Y)Y^{\mathsf T}\bigr]=I$. There are no boundary terms, because $v$ is bounded and
$\E|Y|<\infty$. Let $P$ be the orthogonal projection onto the range of $M$. Then
\[
 |\tr M|=\bigl|\E\bigl[Mv(Y)\cdot PY\bigr]\bigr|
 \le\bigl(\E|Mv(Y)|^2\bigr)^{1/2}\bigl(\E|PY|^2\bigr)^{1/2}
 =\bigl(\E|Mv(Y)|^2\bigr)^{1/2}\sqrt{2\rank M} .
\]
Hence some $y$ satisfies $|Mv(y)|\ge|\tr M|/\sqrt{2\rank M}$, and we take $v=v(y)$.
\end{proof}

\noindent\emph{One measurement.} The next lemma gives a lower bound for the expected increase of the barrier function in
one step. The reference state $a_*$ is an interior point of $C$ that is kept fixed while $a$ changes. By~(P1) we have
$\Psi(a_*+a)\le\Psi(a_*)$, so the total increase is bounded.

\begin{lemma}[One measurement]\label{lem:step}
Let $g$ be a bilinear form with $0\le g\le1$ on $K_A\times K_B$. Let $q\in K_A\maxT K_B$ have marginals $a$ and $b$, let
$a_*\in K_A$ be an interior point of $C$, and put
\[
 R=g(a,b),\qquad R_*=g(a_*,b),\qquad X=g(a,b)-g(q).
\]
There is a measurement of $B$ such that the conditional state $a'$ of $A$ satisfies
\[
 \E\Psi(a_*+a')-\Psi(a_*+a)\ge\frac{X^2}{8d\,\bigl(R+R_*+|X|/\sqrt2\bigr)} ,
\]
where the right-hand side is read as zero if $X=0$.
\end{lemma}

\begin{proof}
We may assume $X\ne0$. Let $z=a_*+a$ and define
\[
 Mv=(\id\otimes g(v,\cdot))(q-a\otimes b)\qquad(v\in V_A).
\]
This is a linear map on $V_A$. Writing $q-a\otimes b=\sum_iu_i\otimes w_i$ we see that
$\tr M=\sum_ig(u_i,w_i)=g(q-a\otimes b)=-X$. Both marginals of $q-a\otimes b$ are zero. Hence the $u_i$ can be chosen in a
space of dimension $r_A$ and the $w_i$ in a space of dimension $r_B$, and $\rank M\le d$. By Lemma~\ref{lem:trace} there is
$v$ with $z\pm v\in C$ and $\norm{Mv}_z\ge|X|/\sqrt{2d}$.

Put $w_\pm=(z\pm v)/4$. These vectors belong to $C$, and $w_++w_-=(a_*+a)/2$ is a state. The functions
$e_\pm=g(w_\pm,\cdot)$ are therefore nonnegative on $K_B$, and $e_++e_-\le1$. We measure $(e_+,e_-,1_B-e_+-e_-)$. The
first two outcomes have probabilities $p_\pm$ with $p_++p_-=(R+R_*)/2$. For the corresponding conditional states $a_\pm$
we have $p_\pm(a_\pm-a)=Mw_\pm$, and an outcome with probability zero does not contribute, since then $Mw_\pm=0$. Put
$S_\pm=\norm{Mw_\pm}_z$. Since $Mw_+-Mw_-=Mv/2$,
\[
 S:=S_++S_-\ge\tfrac12\norm{Mv}_z\ge\frac{|X|}{2\sqrt{2d}} .
\]
We apply~(P2) with $h=a'-a$ and take the expectation. The linear term vanishes because $\E a'=a$. If we keep only the
first two outcomes, the Cauchy--Schwarz inequality yields
\[
 \E\Psi(a_*+a')-\Psi(z)\ge\sum_\pm\frac{S_\pm^2}{2(p_\pm+S_\pm)}
 \ge\frac{S^2}{2(p_++p_-+S)}=\frac{S^2}{R+R_*+2S} .
\]
The right-hand side is increasing in $S$. Inserting the lower bound for $S$ gives
\[
 \frac{X^2/(8d)}{R+R_*+|X|/\sqrt{2d}},
\]
and $d\ge1$ completes the proof.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:bounded}]
Let $y$ be a $(1,n)$-extension of $x$, and let $t=-g(x)$. We may assume $t>0$. We may also assume that every conditional
state of $A$ given an outcome of measurements on $B_1\cdots B_n$ is an interior point of $C$. Otherwise we replace $y$ by
$(1-\eta)y+\eta\,\tau\otimes y_{B_1\cdots B_n}$ with an interior state $\tau$ of $A$ and $0<\eta<1$. Every conditional state
of $A$ then contains $\tau$ with weight $\eta$, and the claim for $y$ follows as $\eta\to0$.

\smallskip
\noindent\emph{Step 1. The claim.} For adaptive measurements of $B_1,B_2,\dots$ let $q_i$ be the conditional state of
$AB_{i+1}$ after $i$ measurements, with marginals $a_i$ and $b_i$, and put
\[
 R_i=g(a_i,b_i)\ge0,\qquad X_i=R_i-g(q_i).
\]
By permutation invariance, all copies of $B$ that have not been measured have the same conditional state together with
$A$. Hence $(q_i)$ is a martingale, and $\E X_i=\E R_i+t$. We prove by induction on $n$ that there are adaptive
measurements and an index $j\in\{0,\dots,n-1\}$ with
\begin{equation}\label{eq:claim}
 \E R_j+t\le T_n:=\frac{42Dd}{n} .
\end{equation}
Since $R_j\ge0$, this implies $-g(x)\le T_n$, which is the statement of the lemma.

\smallskip
\noindent\emph{Step 2. The case $n=1$.} Here $j=0$, $R_0\le1$ and $t\le D$, which implies~\eqref{eq:claim}. Indeed,
$-t=g(x)$ is the trace of the map $v\mapsto(\id\otimes g(v,\cdot))(x)$ on $V_A$. It sends $K_A$ to
$\{pa:a\in K_A,\ 0\le p\le1\}$, so it is a contraction for the base norm, and its eigenvalues have modulus at most one.

\smallskip
\noindent\emph{Step 3. The induction step.} We use the first half of the copies to find a time $j$ at which $\E R_j$ is
small. The state $a_j$ then serves as the reference state for the second half. Let $n\ge2$ and $H=\lceil n/2\rceil$. By the
induction hypothesis, applied to the marginal of $y$ on $AB_1\cdots B_H$, there are measurements and an index $j<H$ with
$\E R_j\le T_H\le2T_n$. After $j$ measurements we fix the reference state $a_*=a_j$ and perform $H$ further measurements,
each chosen according to Lemma~\ref{lem:step}. This is possible because $j+H\le2H-1\le n$. For $j\le i<j+H$ the number
$R_*$ in the lemma is $g(a_j,b_i)$. Since $(b_i)$ is a martingale, its expectation is $\E R_j$.

During these $H$ steps the barrier function changes from $\Psi(2a_j)$ to $\Psi(a_j+a_{j+H})$. By~(P1),
\[
 \Psi(a_j+a_{j+H})-\Psi(2a_j)\le\Psi(a_j)-\Psi(2a_j)=D\log2 .
\]
Let $\overline\E$ denote the expectation together with the average over $j\le i<j+H$, and put $U=\overline\E|X_i|$. Then
$\overline\E R_i+t=\overline\E X_i\le U$. Lemma~\ref{lem:step} and the Cauchy--Schwarz inequality give
\[
 \frac{D\log2}{H}\ge\overline\E\,\frac{X_i^2}{8d\,(R_i+g(a_j,b_i)+|X_i|/\sqrt2)}
 \ge\frac{U^2}{8d\,\bigl(2T_n+(1+1/\sqrt2)U\bigr)} .
\]
If $U>T_n$, then the right-hand side would be larger than $T_n/\bigl(8d(3+1/\sqrt2)\bigr)$, and since $H\ge n/2$ this would
imply
\[
 T_n<16\log2\,\Bigl(3+\frac1{\sqrt2}\Bigr)\frac{Dd}{n}<\frac{42Dd}{n},
\]
a contradiction. Hence $\overline\E R_i+t\le U\le T_n$, and~\eqref{eq:claim} holds for at least one of the indices $i$.
\end{proof}

\section{Approximate quantum error correction}\label{sec:coding}

We apply our results to the semidefinite programs of Berta, Borderi, Fawzi and Scholz~\cite[Section~4.4]{BBFS} for
approximate quantum error correction. The encoder and the decoder are quantum channels, which is a linear equality
constraint on each Choi matrix. The programs impose these constraints conditioned on all other systems, so by
Section~\ref{sec:onesided} the error is of order $1/n$ (Section~\ref{sec:coding-rate}). With a weaker constraint on the
decoder the optimal rate is only $1/\sqrt n$ (Section~\ref{sec:coding-weak}). A bound on the worst-case error of a code is a
global constraint (Section~\ref{sec:coding-worst}).

\subsection{The semidefinite programs}\label{sec:coding-programs}

Let $\mathcal N$ be a quantum channel from $\bar A$ to $B$. We encode a system $A$ of dimension $M$ into $\bar A$ and
decode $B$ into a system $\bar B$ of dimension $M$. We write $\pi_H$ for the maximally mixed state on $H$, $\Phi$ for the
projection onto the maximally entangled vector $M^{-1/2}\sum_j|jj\rangle$ of $A\bar B$, and $J^{\mathcal N}$ for the
normalized Choi matrix of $\mathcal N$. Encoders and decoders are described by the transposes of their normalized Choi
matrices. These are the density matrices $E$ on $A\bar A$ and $D$ on $B\bar B$ in the sets
\[
 L_E=\{E:E_A=\pi_A\},\qquad L_D=\{D:D_B=\pi_B\}.
\]
Both sets are given by linear equality constraints. As in Section~\ref{sec:separate} we regard them as state spaces, so
$A\bar A$ and $B\bar B$ take the place of the systems $A$ and $B$ in the previous sections. The affine dimensions are
$r_E=M^2(d_{\bar A}^2-1)$ and $r_D=d_B^2(M^2-1)$. By~\cite[Lemma~4.2]{BBFS} the entanglement fidelity of a \emph{code}
$(E,D)\in L_E\times L_D$ is $F(E\otimes D)$ with
\begin{equation}\label{eq:fidelity}
 F(q)=d_{\bar A}d_B\tr\bigl[(J^{\mathcal N}_{\bar AB}\otimes\Phi_{A\bar B})\,q\bigr].
\end{equation}
Let $F^*$ be the optimal fidelity of a code. Maximally mixed states show that $F^*\ge M^{-2}>0$.

For $n\ge1$ let $\SDP_n$ be the maximum of $F(\sigma_{A\bar AB_1\bar B_1})$ over all density matrices $\sigma$ on
$A\bar A(B\bar B)^n$ that are invariant under permutations of the copies of $B\bar B$ and satisfy
\begin{equation}\label{eq:coding-constraints}
 \tr_{\bar A}\sigma=\pi_A\otimes\tr_{A\bar A}\sigma,\qquad
 \tr_{\bar B_n}\sigma=\tr_{B_n\bar B_n}\sigma\otimes\pi_{B_n}.
\end{equation}
Every such $\sigma$ is a one-sided extension, and the constraints say that, conditioned on all other systems, the state of
$A\bar A$ belongs to $L_E$ and the state of each copy of $B\bar B$ belongs to $L_D$.

\subsection{The rate \texorpdfstring{$1/n$}{1/n}}\label{sec:coding-rate}

We now apply the results of Section~\ref{sec:onesided} to the state spaces $L_E$ and $L_D$.

\begin{corollary}[Error of the semidefinite programs]\label{cor:coding}
For every channel $\mathcal N$ and every $n\ge1$,
\[
 0\le\frac{\SDP_n-F^*}{F^*}\le\frac{42\,d(d+2)}{n},\qquad d=\min\{r_E,r_D\}\le M^2(d_{\bar A}^2-1).
\]
\end{corollary}

\begin{proof}
For every code $(E,D)$ the density matrix $E\otimes D^{\otimes n}$ satisfies~\eqref{eq:coding-constraints}, so
$\SDP_n\ge F^*$. Now let $\sigma$ be a maximizer. By Lemma~\ref{lem:affine} it belongs to $L_E\maxT L_D^{\maxT n}$. Since
$0\le F(E\otimes D)\le F^*$ for every code, we can apply Proposition~\ref{prop:scalar} to $g=1-F/F^*$ and $u=1$. This
gives
\[
 \frac{\SDP_n}{F^*}-1=-g(\sigma_{A\bar AB_1\bar B_1})\le\frac{42\,d(d+2)}{n} .\qedhere
\]
\end{proof}

The bound is relative and does not depend on the output dimension $d_B$ of the channel. In~\cite[Theorem~4.8]{BBFS} the
additive error of the same programs is bounded by $1/\sqrt n$ times a polynomial in the dimensions. We have not
optimized the numerical constant. For ${M=d_{\bar A}=2}$, for example, the bound is at most $7056/n$, whereas the relative
error is never larger than ${M^2-1=3}$, because $F^*\ge M^{-2}$ and because the second constraint
in~\eqref{eq:coding-constraints} implies $\SDP_n\le1$. The corollary thus describes the rate and the dependence on the
dimensions, but it gives no useful numbers for small $n$. The following proposition shows that the order $1/n$ is
optimal.

\begin{proposition}[Complete dephasing]\label{prop:dephasing}
Let $\mathcal N$ be the completely dephasing channel in dimension $M^2$, where $M\ge2$. Then
\[
 F^*=\frac1M\qquad\text{and}\qquad\SDP_n=\frac1M+\frac{M-1}{Mn}\qquad(n\ge1).
\]
\end{proposition}

The proof is given in Appendix~\ref{app:dephasing}. It reduces the program to the maximum of
$\tr(\Phi\rho_{A\bar B_1})$ over all density matrices $\rho$ on $A\bar B_1\cdots\bar B_n$ that are invariant under
permutations of $\bar B_1,\dots,\bar B_n$. This maximum is the value in Example~\ref{ex:singlet}.

\subsection{Weaker constraints on the decoder}\label{sec:coding-weak}

How much of the second constraint in~\eqref{eq:coding-constraints} is needed for convergence? It conditions on all other
systems, including $A\bar A$. If the encoder is discarded first, then we condition only on the other copies of $B\bar B$
and obtain
\begin{equation}\label{eq:weak-condition}
 \tr_{A\bar A\bar B_n}\sigma=\tr_{A\bar AB_n\bar B_n}\sigma\otimes\pi_{B_n}.
\end{equation}
The two constraints correspond to the two ways to impose a local constraint in Section~\ref{sec:separate}. The
constraint~\eqref{eq:weak-condition} is sufficient for the de Finetti theorem in~\cite[Theorem~4.4]{BBFS}. Even weaker is
the constraint that the inputs of the decoders are independent and maximally mixed,
\begin{equation}\label{eq:weakest-condition}
 \sigma_{B_1\cdots B_n}=\pi_{B_1}\otimes\dots\otimes\pi_{B_n} .
\end{equation}
Whether constraints of this kind are sufficient was left open in~\cite[Section~5]{BBFS}. For a general linear equality
constraint $\Gamma(b)=v$ on $B$ they have the form $\Gamma^{\otimes k}(y_{B_1\cdots B_k})=v^{\otimes k}$ for $k\le n$. The
following proposition shows that they are sufficient, and that only the cases $k=1$ and $k=2$ are needed. The case $k=1$
alone is not sufficient~\cite[Example~4.6]{BBFS}.

\begin{proposition}[Constraints on two copies]\label{prop:two-copies}
Let $\Gamma$ be a linear map on $V_B$ and $L_B=\{b\in K_B:\Gamma(b)=v\}$. Let $n\ge2$, let $y\in K_A\maxT K_B^{\maxT n}$ be
invariant under permutations of $B_1,\dots,B_n$, and suppose that
\[
 \Gamma(y_{B_1})=v,\qquad(\Gamma\otimes\Gamma)(y_{B_1B_2})=v\otimes v .
\]
Then $y_{AB_1}$ has distance at most $c/\sqrt n$ from a mixture of product states $a\otimes b$ with $a\in K_A$ and
$b\in L_B$, where $c$ depends only on $K_B$, $\Gamma$ and $v$.
\end{proposition}

\begin{proof}
We apply Lemma~\ref{lem:conditioning} with $m=k=1$ to $A$ and the first $\lceil n/2\rceil$ copies of $B$. The expected
distance between the conditional state $q$ of $AB_1$ and the product $a\otimes b$ of its marginals is $O(1/\sqrt n)$. It
remains to show that $b$ is on average close to $L_B$.

\smallskip
\noindent\emph{Step 1. The violation of the constraint.} Including $B_1$ there are $N\ge n/2$ unmeasured copies of $B$, and by
permutation invariance they all have the conditional state $b$. Every component of $\Gamma(b)-v$ is an affine function of
$b$ and hence a multiple of the expectation of a measurement with results $\pm1$. Suppose that this measurement is applied
to the $N$ copies, and let $\overline X$ be the average of the results. By assumption the results have mean zero and are
uncorrelated, so $\E\overline X{}^2=1/N\le2/n$. The component of $\Gamma(b)-v$ is a multiple of the conditional expectation
of $\overline X$. By Jensen's inequality we obtain $\E|\Gamma(b)-v|^2=O(1/n)$.

\smallskip
\noindent\emph{Step 2. Correction.} Let $b_0$ be a point in the relative interior of $L_B$, and let $H$ be the smallest face of
$K_B$ that contains $b_0$. Then $L_B\subseteq H$, because every other point of $L_B$ is an end point of a segment in
$L_B$ that contains $b_0$ in its interior. In particular $y_{B_1}\in H$. Since $y_{B_1}$ is the average of the states
$b$, all of them belong to the face $H$.

Let $U$ be the linear space spanned by $H-b_0$. There is a constant $c_1$ such that for every $b\in H$ some $u\in U$
satisfies $\Gamma(u)=\Gamma(b)-v$ and $\norm u\le c_1|\Gamma(b)-v|$, because $\Gamma(b)-v=\Gamma(b-b_0)$ belongs to
$\Gamma(U)$. Since $b_0$ is in the relative interior of $H$, there is $\varrho>0$ such that $b_0+w\in H$ for all
$w\in U$ with $\norm w\le\varrho$. If $u\ne0$, we put $\lambda=\norm u/\varrho$ and
\[
 b'=\frac{b+\lambda z}{1+\lambda},\qquad z=b_0-\frac u\lambda\in H .
\]
Then $\Gamma(z)=v-(\Gamma(b)-v)/\lambda$, and hence $b'\in L_B$. Moreover, $\norm{b-b'}\le\lambda\norm{b-z}\le2\lambda$.
For $u=0$ let $b'=b$. In both cases $\norm{b-b'}\le(2c_1/\varrho)\,|\Gamma(b)-v|$, and Step~1 gives
$\E\norm{b-b'}=O(1/\sqrt n)$. The state $y_{AB_1}=\E q$ therefore has distance $O(1/\sqrt n)$ from the average of the
states $a\otimes b'$.
\end{proof}

We now return to the programs. Let $\SDP_n'$ and $\SDP_n''$ be the values that we obtain if the second constraint
in~\eqref{eq:coding-constraints} is replaced by~\eqref{eq:weak-condition} and by~\eqref{eq:weakest-condition},
respectively. Both programs still converge, but the optimal rate is only $1/\sqrt n$.

\begin{proposition}[Weaker constraints on the decoder]\label{prop:weak}
For every channel we have $F^*\le\SDP_n\le\SDP_n'\le\SDP_n''$ and $\SDP_n''-F^*=O(1/\sqrt n)$. For the
completely dephasing channel in dimension $4$ and $M=2$,
\[
 \SDP_n'-F^*\ge4^{-n}\binom{2n}{n}\sim\frac{1}{\sqrt{\pi n}} .
\]
\end{proposition}

\begin{proof}
The inequalities hold because the constraints become weaker from one program to the next. For the upper bound let
$\sigma$ be a maximizer for $\SDP_n''$. By Lemma~\ref{lem:affine} the state of $A\bar A$ can be regarded as a state with
the state space $L_E$. We apply Proposition~\ref{prop:two-copies} with $K_A=L_E$, with the set of all density matrices
on $B\bar B$ as $K_B$, and with $\Gamma(D)=D_B$ and $v=\pi_B$, so that $L_B=L_D$. Since $F(E\otimes D)\le F^*$ for every
code, the upper bound follows. The example for the lower bound is similar to Example~\ref{ex:signs} and is given in
Appendix~\ref{app:dephasing}.
\end{proof}

Figure~\ref{fig:dephasing} shows the errors for the completely dephasing channel. Since the variable $\sigma$ has the
same size in all three programs, it is better to use the constraints~\eqref{eq:coding-constraints}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
  \draw[slate!22,line width=0.4pt] (-0.25,4.020) -- (7.85,4.020);
  \node[left,font=\footnotesize] at (-0.28,4.020) {$0.5$};
  \draw[slate!22,line width=0.4pt] (-0.25,3.257) -- (7.85,3.257);
  \node[left,font=\footnotesize] at (-0.28,3.257) {$0.2$};
  \draw[slate!22,line width=0.4pt] (-0.25,2.680) -- (7.85,2.680);
  \node[left,font=\footnotesize] at (-0.28,2.680) {$0.1$};
  \draw[slate!22,line width=0.4pt] (-0.25,2.103) -- (7.85,2.103);
  \node[left,font=\footnotesize] at (-0.28,2.103) {$0.05$};
  \draw[slate!22,line width=0.4pt] (-0.25,1.340) -- (7.85,1.340);
  \node[left,font=\footnotesize] at (-0.28,1.340) {$0.02$};
  \draw[slate!22,line width=0.4pt] (-0.25,0.763) -- (7.85,0.763);
  \node[left,font=\footnotesize] at (-0.28,0.763) {$0.01$};
  \draw[slate!22,line width=0.4pt] (-0.25,0.186) -- (7.85,0.186);
  \node[left,font=\footnotesize] at (-0.28,0.186) {$0.005$};
  \draw[slate,line width=0.5pt] (-0.25,0) -- (7.85,0);
  \draw[slate,line width=0.5pt] (0.000,0) -- (0.000,-0.07) node[below,text=black,font=\footnotesize] {$1$};
  \draw[slate,line width=0.5pt] (1.144,0) -- (1.144,-0.07) node[below,text=black,font=\footnotesize] {$2$};
  \draw[slate,line width=0.5pt] (2.656,0) -- (2.656,-0.07) node[below,text=black,font=\footnotesize] {$5$};
  \draw[slate,line width=0.5pt] (3.800,0) -- (3.800,-0.07) node[below,text=black,font=\footnotesize] {$10$};
  \draw[slate,line width=0.5pt] (4.944,0) -- (4.944,-0.07) node[below,text=black,font=\footnotesize] {$20$};
  \draw[slate,line width=0.5pt] (6.456,0) -- (6.456,-0.07) node[below,text=black,font=\footnotesize] {$50$};
  \draw[slate,line width=0.5pt] (7.600,0) -- (7.600,-0.07) node[below,text=black,font=\footnotesize] {$100$};
  \node[below] at (3.80,-0.42) {level $n$};
  \node[rotate=90] at (-1.35,2.15) {error};
  \draw[plotamber,line width=1.1pt,line join=round] (0.000,4.020) -- (1.144,3.780) -- (1.813,3.629) -- (2.288,3.517) -- (2.656,3.430) -- (2.957,3.357)
    -- (3.432,3.242) -- (3.800,3.152) -- (4.233,3.045) -- (4.676,2.935) -- (5.101,2.829) -- (5.613,2.701)
    -- (6.088,2.582) -- (6.456,2.490) -- (6.889,2.381) -- (7.232,2.295) -- (7.600,2.202);
  \draw[plotblue,line width=1.1pt,line join=round] (0.000,4.020) -- (1.144,3.443) -- (1.813,3.105) -- (2.288,2.866) -- (2.656,2.680) -- (2.957,2.528)
    -- (3.432,2.289) -- (3.800,2.103) -- (4.233,1.884) -- (4.676,1.661) -- (5.101,1.446) -- (5.613,1.188)
    -- (6.088,0.949) -- (6.456,0.763) -- (6.889,0.544) -- (7.232,0.372) -- (7.600,0.186);
  \foreach \x/\y in {1.144/3.780,2.656/3.430,3.800/3.152,4.944/2.868,6.456/2.490,7.600/2.202}
    \draw[plotamber,fill=white,line width=0.9pt] (\x,\y) +(-1.7pt,-1.7pt) rectangle +(1.7pt,1.7pt);
  \foreach \x/\y in {0.000/4.020,1.144/3.443,2.656/2.680,3.800/2.103,4.944/1.526,6.456/0.763,7.600/0.186}
    \fill[plotblue] (\x,\y) circle (2pt);
  \node[anchor=west,align=left] at (7.95,2.202)
    {$\SDP_n'-F^*\ge4^{-n}\binom{2n}{n}$\\[1pt]{\footnotesize encoder discarded first}};
  \node[anchor=west,align=left] at (7.95,0.336)
    {$\SDP_n-F^*=\frac1{2n}$\\[1pt]{\footnotesize conditioned on the encoder}};
\end{tikzpicture}%
%
\caption{Errors for the completely dephasing channel in dimension $4$ and $M=2$, on logarithmic scales. The circles
show the error of $\SDP_n$ (Proposition~\ref{prop:dephasing}), the squares a lower bound for the error of $\SDP_n'$
(Proposition~\ref{prop:weak}).}
\label{fig:dephasing}
\end{figure}

\subsection{The worst-case error}\label{sec:coding-worst}

The entanglement fidelity describes the error of a code for a maximally entangled input. If the code is part of a larger
computation, as in Question~(Q1), then the input is not known, and the error for the worst input can be much
larger~\cite{KLDF}. For the quantum capacity both criteria are equivalent~\cite{KretschmannWerner}, but for given
dimensions they differ (Proposition~\ref{prop:marginal-only}). We now show how the worst-case error can be treated as a
global constraint.

For a Hermitian operator $q$ on $A\bar AB\bar B$ let $T_q$ be the linear map from $A$ to $\bar B$ whose transposed
normalized Choi matrix is
\[
 J_q=d_{\bar A}d_B\tr_{\bar AB}\bigl[(J^{\mathcal N}_{\bar AB}\otimes I_{A\bar B})\,q\bigr].
\]
For a code $(E,D)$ this is the coded channel, which applies the encoder, $\mathcal N$ and the decoder one after the
other. The functional~\eqref{eq:fidelity} is $F(q)=\tr(\Phi J_q)$. We put
\[
 h(q)=\max_\rho\tfrac12\bigl\lVert(T_q\otimes\id_R)(\rho)-\rho\bigr\rVert_1=\tfrac12\norm{T_q-\id}_\diamond ,
\]
where the maximum is over all density matrices $\rho$ on $AR$ with an arbitrary reference system $R$, and
$\norm{\cdot}_\diamond$ is the diamond norm. Then $h(E\otimes D)$ is the \emph{worst-case error} of the code, and
\[
 \Delta=\min\{h(E\otimes D):E\in L_E,\ D\in L_D\}
\]
is the smallest worst-case error of a code~\cite[Definition~C.1]{BBFS}.

The function $h$ is convex, so the condition $h(q)\le t$ is closed and convex for every $t$. It is a global constraint,
because it couples the encoder and the decoder. For $q\in L_E\maxT L_D$ the map $T_q$ preserves the trace, so $T_q-\id$ is a
multiple of a difference of two channels. By the semidefinite program for the diamond norm in~\cite{Watrous}, which is
stated for codes in~\cite[Lemma~C.2]{BBFS}, $h(q)\le t$ is then equivalent to the existence of an operator $Z\succeq0$ on
$A\bar B$ with
\begin{equation}\label{eq:worst-case}
 Z+\Phi\succeq J_q,\qquad\tr_{\bar B}Z\preceq\frac tM\,I_A .
\end{equation}
As in the previous sections we impose this constraint conditioned on the other copies. Let $\Delta_n$ be the smallest $t$
for which there are a density matrix $\sigma$ that is feasible for $\SDP_n$ and an operator $Z\succeq0$ on
$A\bar B_1B_2\bar B_2\cdots B_n\bar B_n$ with
\begin{equation}\label{eq:worst-case-program}
 Z+\Phi_{A\bar B_1}\otimes\sigma'\succeq
 d_{\bar A}d_B\tr_{\bar AB_1}\bigl[(J^{\mathcal N}_{\bar AB_1}\otimes I)\,\sigma\bigr],\qquad
 \tr_{\bar B_1}Z\preceq\frac tM\,I_A\otimes\sigma' ,
\end{equation}
where $\sigma'=\tr_{A\bar AB_1\bar B_1}\sigma$. The minimum is attained, because the second inequality implies $\tr Z\le t$.
For fixed $t$ this is a semidefinite program, so $\Delta_n$ can be computed by bisection.

\begin{corollary}[Worst-case error]\label{cor:worst-case}
For every channel $\mathcal N$ and every $n\ge1$,
\[
 0\le\Delta-\Delta_n\le\frac{d(d+1)}{\sqrt n},\qquad d=\min\{r_E,r_D\}\le M^2(d_{\bar A}^2-1).
\]
\end{corollary}

\begin{proof}
Let $(E,D)$ be a code with $h(E\otimes D)=\Delta$, and let $Z_0$ satisfy~\eqref{eq:worst-case} for $q=E\otimes D$ and
$t=\Delta$. Then $E\otimes D^{\otimes n}$ and $Z_0\otimes D^{\otimes(n-1)}$ satisfy~\eqref{eq:worst-case-program} with
$t=\Delta$, so $\Delta_n\le\Delta$.

Now let $t=\Delta_n$, let $\sigma$ and $Z$ be the corresponding operators, and suppose that $t<\Delta$. We first show that
$\sigma$ is a feasible $(1,n)$-extension for the state spaces $L_E$ and $L_D$ and the constraint
$K_t=\{q\in L_E\maxT L_D:h(q)\le t\}$. By Lemma~\ref{lem:affine} it belongs to $L_E\maxT L_D^{\maxT n}$. Let $X$ be a product of
positive semidefinite operators on the other $n-1$ copies of $B\bar B$. We multiply~\eqref{eq:worst-case-program} by $X$ and
take the trace over these copies. The result is~\eqref{eq:worst-case} for $q=w/\tr w$ with
$w=\tr_{B_2\bar B_2\cdots B_n\bar B_n}[(I\otimes X)\sigma]$, so this state belongs to $K_t$ whenever $w\ne0$. By the proof of
Lemma~\ref{lem:affine}, every nonnegative function on $L_D$ is a limit of restrictions of functions $D\mapsto\tr(YD)$ with
$Y\succeq0$. Since $K_t$ is closed, the state of $A\bar AB_1\bar B_1$ conditioned on any outcome of local measurements
belongs to $K_t$, and the claim follows from Lemma~\ref{lem:lift}.

Since $t<\Delta$, there is no product state in $K_t$. By Proposition~\ref{prop:coupled}(iii) there are a code $(E,D)$ and a
state $q\in K_t$ with $\norm{E\otimes D-q}\le2d/\sqrt n$. Let $z=E\otimes D-q$. We have $\norm{T_z}_\diamond\le\norm z_\pi$,
because $T_{E'\otimes D'}$ is a channel for every code $(E',D')$, and $\norm z_\pi\le(d+1)\norm z$
by~\eqref{eq:norm-comparison}, applied to the system with the smaller affine dimension. Hence
\[
 \Delta-t\le h(E\otimes D)-h(q)\le\tfrac12\norm{T_z}_\diamond\le\frac{d+1}2\cdot\frac{2d}{\sqrt n} .\qedhere
\]
\end{proof}

The function $\omega_C$ does not occur in this bound, because we only ask for which $t$ the constraint can be satisfied. If
$A\bar A$ is extended to $m$ copies as well, then the same proof gives the bound $d(d+1)/\sqrt{mn}$.

It is essential that~\eqref{eq:worst-case} holds conditioned on the other copies. In the programs
of~\cite[Appendix~C]{BBFS} this constraint is only imposed on the marginal $\sigma_{A\bar AB_1\bar B_1}$. The next proposition
determines the values of these programs. In general they do not converge to $\Delta$, in contrast
to~\cite[Theorem~C.3]{BBFS}. The proof there approximates the marginal by a single product $E\otimes D$, but the de Finetti
theorem only yields a mixture of such products.

\begin{proposition}[A constraint on the marginal only]\label{prop:marginal-only}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item For every channel and every $n\ge1$, the minimum of $h(\sigma_{A\bar AB_1\bar B_1})$ over all $\sigma$ that are
      feasible for $\SDP_n$ is $1-\SDP_n$.
\item For the noiseless channel of a qubit and $M=3$ we have $1-\SDP_n\le1-F^*=5/9<\Delta$ for all $n\ge1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Let $q$ be the marginal of a feasible $\sigma$. The constraints imply that $J_q$ is a density matrix whose marginal on
$A$ is maximally mixed. If the input is maximally entangled, then the output is $J_q$, up to a transposition that leaves
$\Phi$ invariant. Hence
\begin{equation}\label{eq:average-worst}
 h(q)\ge\tfrac12\norm{\Phi-J_q}_1\ge\tr[\Phi(\Phi-J_q)]=1-F(q)\ge1-\SDP_n .
\end{equation}
Conversely, let $\sigma$ be a maximizer for $\SDP_n$. We conjugate it with $U\otimes\overline U\otimes\dots\otimes\overline U$ on
$A\bar B_1\cdots\bar B_n$ and average over all unitaries $U$ with respect to the Haar measure. The average is feasible as well,
and the fidelity does not change, because $\Phi$ is invariant under $U\otimes\overline U$. Let $q$ be the marginal of the
average. Then $J_q$ commutes with all $U\otimes\overline U$, so it is a linear combination of $\Phi$ and $I-\Phi$. Since
$\tr(\Phi J_q)=\SDP_n$, the operator $Z=J_q-\SDP_n\Phi$ is positive semidefinite, and it satisfies~\eqref{eq:worst-case}
with $t=1-\SDP_n$.

(ii) Let $(E,D)$ be a code. If we transpose $D$ and replace $B$ by $\bar A$ and $\bar B$ by $A$, then we obtain a density
matrix $G$ on $A\bar A$ with $F(E\otimes D)=\frac23\tr(EG)$. Since $E\preceq2\,E_A\otimes I=\frac23I$, this is at most
$\frac49$. The value $\frac49$ is attained by the decoder $\rho\mapsto V\rho V^*$ with an isometry $V\colon\CC^2\to\CC^3$
and the encoder $\rho\mapsto V^*\rho V+\tr[(I-VV^*)\rho]\,\tau$ with any state $\tau$. Hence $F^*=\frac49$, and
$1-\SDP_n\le1-F^*=\frac59$.

Suppose that $h(E\otimes D)\le\frac59$. Then $F(E\otimes D)=\frac49$ by~\eqref{eq:average-worst}, and hence
$EG=\frac23G$. The eigenspace of $E$ for the eigenvalue $\frac23$ has dimension one, because $\tr E=1$. Therefore $G$ and
$D$ have rank one, which means that the decoder is an isometry from $\CC^2$ to $\CC^3$. If the input is orthogonal to the
range of this isometry, then the output is orthogonal to the input. This gives $h(E\otimes D)=1$, a contradiction. Hence
$\Delta>\frac59$.
\end{proof}

By Corollary~\ref{cor:coding} the values $1-\SDP_n$ converge to $1-F^*$. This is the smallest worst-case error of codes with
shared randomness. Indeed, every mixture $q$ of codes satisfies $h(q)\ge1-F(q)\ge1-F^*$, and the average over $U$ can be
realized by a random unitary before the encoder and its inverse after the decoder. A convex function such as $h$ can be
smaller for a mixture of codes than for every code in the mixture.

Other global constraints are linear in $E\otimes D$. An example is a prescribed fidelity $F_2(E\otimes D)\ge c$ for a second
channel. If it is imposed conditioned on the other copies, then Theorem~\ref{thm:main} and Example~\ref{ex:inequality} show
that the best fidelity for $\mathcal N$ under this constraint is approximated with an error of $O(1/\sqrt n)$ for all but
finitely many attainable values of $c$.

\begin{remark}[Positive partial transpose]\label{rem:ppt}
In all programs of this section one can also require that $\sigma$ has a positive partial transpose between $A\bar A$
and the copies of $B\bar B$. For the completely dephasing channel, $\SDP_n$ is then exact for $n=1$ (see
Appendix~\ref{app:dephasing}). A faster rate is known for the hierarchy in~\cite[Eq.~(249)]{KZ}. There both systems are
extended, every copy of $A\bar A$ and of $B\bar B$ is supplemented by an auxiliary system that purifies it, and the
extension is Bose symmetric with respect to these larger copies. If one also requires a positive partial transpose on
half of the copies of each system, then the error is of order $1/n^4$ in fixed dimensions~\cite[Section~5.5]{ZBPPT}.
\end{remark}

\section{Polynomial constraints}\label{sec:polynomial}

So far we have imposed constraints on the state of a pair $AB$. We now consider polynomial constraints on the state $z$
of a single system. Since a polynomial of degree at most $k$ in $z$ is a linear function of $z^{\otimes k}$, such
constraints are linear on the state space of permutation-invariant states of $k$ copies (Section~\ref{sec:principle}). The
argument of Section~\ref{sec:coupled} then gives a convergence rate.

\emph{The relaxations.} Let $K$ be a state space of affine dimension $r$, let $k\ge2$, and let $p,g_1,\dots,g_s$ be
polynomials of degree at most $k$ on $K$. Suppose that the problem
\begin{equation}\label{eq:polynomial}
 p^*=\min\{p(z):z\in K,\ g_1(z)\ge0,\dots,g_s(z)\ge0\}
\end{equation}
is feasible. There are symmetric linear functionals $\bar p$ and $\bar g_i$ on $k$ copies with
$p(z)=\bar p(z^{\otimes k})$ and $g_i(z)=\bar g_i(z^{\otimes k})$. They are obtained by evaluating the factors of a
monomial on different copies and averaging over the permutations of the copies. At level $N\ge k$ we replace
$z^{\otimes N}$ by a permutation-invariant state $y\in K^{\maxT N}$. We call $y$ \emph{feasible} if the state of the
first $k$ copies satisfies $\bar g_i\ge0$ for all $i$, conditioned on every outcome of local measurements on the other
$N-k$ copies. Let $p_N$ be the minimum of $\bar p(y_k)$ over all feasible states $y$, where $y_k$ is the marginal of $y$
on $k$ copies. Then $p_N\le p^*$, and $p_N$ is nondecreasing in $N$. This hierarchy was introduced
in~\cite[Eq.~(26)]{PLG} for polynomial equality constraints and studied in~\cite{PlavalaTomography} for inequality
constraints.

\emph{The convergence rate.} The rate depends on how far $p(z)$ can be below $p^*$ if $z$ violates the constraints only
slightly. Let $\rho(z)=\max\{0,-g_1(z),\dots,-g_s(z)\}$, and suppose that
\begin{equation}\label{eq:polynomial-error}
 p^*-p(z)\le L\,\rho(z)^\theta\qquad(z\in K)
\end{equation}
with $L\ge0$ and $0<\theta\le1$. This is the analogue of~\eqref{eq:exponent}. If $K$ is semialgebraic, then such $L$ and
$\theta$ exist by the {\L}ojasiewicz inequality. Without constraints we can take $L=0$.

\begin{proposition}[Rate for polynomial constraints]\label{prop:polynomial}
Suppose that~\eqref{eq:polynomial-error} holds. Put $\delta=6(k-1)^{3/2}r/N$ and let $\gamma$ be the largest of the
norms $\norm{\bar g_i}_*$, or $\gamma=0$ if there are no constraints. Then
\[
 0\le p^*-p_N\le\norm{\bar p}_*\,\delta+L(\gamma\delta)^\theta=O(N^{-\theta}).
\]
Without constraints the error is $O(1/N)$.
\end{proposition}

\begin{proof}
\emph{Step 1. Conditional states are close to product states.} Let $y\in K^{\maxT N}$ be permutation invariant. We show
that there is a measurement on the last $N-k$ copies such that the conditional state $q$ of the first $k$ copies, with
marginal $z$ on one copy, satisfies
\begin{equation}\label{eq:polynomial-conditional}
 \E\,t\le\delta,\qquad t=\norm{q-z^{\otimes k}} .
\end{equation}
If $r=0$, then $K$ is a point and $t=0$. Let $r\ge1$. If $N<2(k-1)$, then $\delta>2\ge t$, and we can take
$q=y_k$ without a measurement. Otherwise put $m=\lfloor N/(2(k-1))\rfloor$ and $n=N-m$. We call
$m$ of the copies $A_1,\dots,A_m$ and the others $B_1,\dots,B_n$, and apply Lemma~\ref{lem:conditioning} with $k-1$
retained copies of $B$. The conditional state $q$ of $A_1B_1\cdots B_{k-1}$ is invariant under all permutations of these
$k$ systems, because $y$ is permutation invariant. Its marginals on $A_1$ and on $B_1$ therefore coincide, and we obtain
\[
 \E\,t\le(k-1)\,\frac{2r}{\sqrt{m\,(N-(k-1)m)}}\le\frac{4\sqrt2\,(k-1)^{3/2}\,r}{N}\le\delta ,
\]
since $m\ge N/(4(k-1))$ and $N-(k-1)m\ge N/2$.

\smallskip
\noindent\emph{Step 2. The constraints.} Now let $y$ be feasible. For every outcome we have $\bar g_i(q)\ge0$ and hence
$g_i(z)=\bar g_i(z^{\otimes k})\ge-\gamma t$. This shows $\rho(z)\le\gamma t$, and~\eqref{eq:polynomial-error} gives
\[
 p^*-\bar p(q)\le p^*-p(z)+\norm{\bar p}_*t\le L(\gamma t)^\theta+\norm{\bar p}_*t .
\]
We apply this to a minimizer $y$ for $p_N$ and take expectations. Since $\E q=y_k$, the bound follows
from~\eqref{eq:polynomial-conditional} and Jensen's inequality.
\end{proof}

Without constraints the rate $1/N$ is optimal for every $K$ with more than one point. To see this, let $f$ be an affine
function on $K$ with minimum $-1$ and maximum $1$, attained at $z_-$ and at $z_+$. For $p(z)=f(z)^2$ we have $p^*=0$.
For even $N$ let $y$ be the average of all products of $N/2$ factors $z_-$ and $N/2$ factors $z_+$. As in
Example~\ref{ex:additional} the expectation of $f\otimes f$ on two copies is $-1/(N-1)$, so $p_N\le-1/(N-1)$. For odd
$N$ we use $p_N\le p_{N+1}$.

\emph{Polynomials in the states of two systems.} For $K=K_A\times K_B$ the proposition covers constraints that are
polynomial in both $a\in K_A$ and $b\in K_B$. In this case one can also extend both systems to $N$ copies, as is done
for equality constraints in~\cite[Eq.~(26)]{PLG}, and impose the inequalities conditioned on the remaining copies of $A$ and
of~$B$. A nonnegative affine function on $K_A\times K_B$ is the sum of a nonnegative affine function of $a$ and one
of~$b$. If $A_i$ and $B_i$ form the $i$-th copy of~$K$, then each of these extensions therefore defines a feasible state
$y\in K^{\maxT N}$. Hence the optimal value lies between $p_N$ and $p^*$, and the error is again $O(N^{-\theta})$.

In~\cite[Section~V]{PlavalaTomography} it is asked whether this hierarchy is complete for inequality constraints, that is,
whether some level is infeasible if the constraints have no solution. The proof of Proposition~\ref{prop:polynomial} shows
that this is true. Indeed, if no $z\in K$ satisfies all constraints, then $\rho_0=\min_{z\in K}\rho(z)>0$. Every feasible
state $y$ at level~$N$ satisfies $\rho_0\le\E\,\rho(z)\le\gamma\delta$, so there is no feasible state and hence no
extension of this kind for $N>6(k-1)^{3/2}\,r\gamma/\rho_0$.

\begin{remark}[Degree of positivity certificates]\label{rem:handelman}
For $K=[-1,1]^r$ the relaxations are linear programs, and the dual programs yield certificates of positivity. Let $H_N$ be
the cone generated by the products of at most $N$ factors $1\pm z_i$. By duality, $p_N$ is the largest $\lambda$ for which
\[
 p-\lambda\in H_N+\sum_{i=1}^sg_iH_{N-k} .
\]
This is a Handelman-type certificate~\cite{Handelman} in which each term contains at most one $g_i$. Suppose that
$\dist(z,S)^{\kappa}\le c\,\rho(z)$ on $K$ for the feasible set $S$ of~\eqref{eq:polynomial} and some $\kappa\ge1$.
Then~\eqref{eq:polynomial-error} holds with $\theta=1/\kappa$, and Proposition~\ref{prop:polynomial} shows that
$p-p^*+\eps$ has such a certificate with $N=O(\eps^{-\kappa})$. For the more general certificates with arbitrary
products of the $g_i$, the degree bound in~\cite{HKVZ} is of order $\eps^{-2\kappa}$ (Theorem~8), and of order
$\eps^{-\kappa}$ if sums of squares are allowed as additional factors (Theorem~6).
\end{remark}

\section{The infinite limit}\label{sec:limit}

Theorem~\ref{thm:main} implies the asymptotic de Finetti theorem with a global constraint. A state that has feasible
$(1,n)$-extensions for all $n$ is a mixture of feasible product states by~\eqref{eq:intersection}, and if there is no
feasible pair, then there are no feasible $(1,n)$-extensions for large $n$ (Proposition~\ref{prop:coupled}(iii)). For
inequality constraints that are affine in one variable and polynomial in the other, this was proved before
in~\cite{PlavalaTomography}. We now give a short direct proof, which does not use Section~\ref{sec:coupled} and shows the
idea of Section~\ref{sec:principle} in its simplest form. It also describes the extensions themselves.

Let $K_C$ be a constraint on $AB$. We call a sequence $(y_n)_{n\ge1}$ of feasible $(1,n)$-extensions
\emph{compatible} if $y_n$ is the marginal of $y_{n+1}$ on $AB_1\cdots B_n$ for every $n$. By compactness, a state
with feasible $(1,n)$-extensions for all $n$ also has a compatible sequence of them (see~\cite[Lemma~7]{AMHP}).

\begin{proposition}[De Finetti representation with a global constraint]\label{prop:limit}
A sequence $(y_n)_{n\ge1}$ is a compatible sequence of feasible $(1,n)$-extensions if and only if there
are a Borel probability measure $\mu$ on $K_B$ and a Borel map $a\colon K_B\to K_A$ such that
\begin{equation}\label{eq:representation}
 y_n=\int a(b)\otimes b^{\otimes n}\dd\mu(b)\quad(n\ge1),\qquad
 a(b)\otimes b\in K_C\quad\text{for $\mu$-almost every }b .
\end{equation}
The measure $\mu$ is unique, and $a$ is unique up to a set of $\mu$-measure zero.
\end{proposition}

\begin{proof}
If~\eqref{eq:representation} holds, then the $y_n$ are compatible, and each of them is an average of the feasible
extensions $a(b)\otimes b^{\otimes n}$. We prove the converse in Steps~1 and~2 and the uniqueness in Step~3.

\smallskip
\noindent\emph{Step 1. The constrained pair as one system.} We regard $AB_1$ as one system with state space $K_C$. By
Definition~\ref{def:extension}, $y_{n+1}\in K_C\maxT K_B^{\maxT n}$ is a one-sided extension for this system and the copies
$B_2,\dots,B_{n+1}$, and no constraint is left. The de Finetti theorem without
constraints~\cite[Proposition~8]{AMHP} yields, after normalization, a probability measure $\mu$ on $K_B$ and a Borel map
$q\colon K_B\to K_C$ with
\begin{equation}\label{eq:grouped}
 y_{n+1}=\int q(b)\otimes b^{\otimes n}\dd\mu(b)\qquad(n\ge0).
\end{equation}
This also follows from Proposition~\ref{prop:onesided}(ii), applied to $y_{N+1}$. For fixed $k$ let $N\to\infty$ in the
resulting approximation of $y_{k+1}$. By weak-$*$ compactness there is a probability measure $\nu_k$ on
$K_C\times K_B$ with $y_{k+1}=\int q\otimes b^{\otimes k}\dd\nu_k(q,b)$. A limit point $\nu$ of
$(\nu_k)$ represents all $y_{k+1}$ at the same time. Then $\mu$ is the distribution of $b$ under $\nu$,
and $q(b)$ is the conditional expectation of $q$ given $b$, which belongs to $K_C$ because this set is
closed and convex.

\smallskip
\noindent\emph{Step 2. The states $q(b)$ are product states.} The state $y_{n+2}$ is invariant
under the exchange of $B_1$ and $B_{n+2}$. Discarding one or the other of these two systems
therefore gives the same state. By~\eqref{eq:grouped} this means
\[
 \int\bigl(q(b)-q(b)_A\otimes b\bigr)\otimes b^{\otimes n}\dd\mu(b)=0\qquad(n\ge0).
\]
The functions $b\mapsto f_1(b)\cdots f_n(b)$ with $f_i\in A(K_B)$ span the polynomials on $K_B$, which
are dense in the continuous functions. Hence $q(b)=q(b)_A\otimes b$ for $\mu$-almost every $b$. With
$a(b)=q(b)_A$ we obtain $a(b)\otimes b=q(b)\in K_C$ and~\eqref{eq:representation}.

\smallskip
\noindent\emph{Step 3. Uniqueness.} The marginals of the $y_n$ on the copies of $B$ are the moments of
$\mu$, and $y_1,y_2,\dots$ are the moments of the vector measure $a\mu$, apart from its total mass
$(y_1)_A$. Both measures are determined by their moments.
\end{proof}

Step~1 yields feasible states $q(b)$, and Step~2 shows that they are product states. Pl\'avala's
proof~\cite{PlavalaTomography} proceeds in the opposite order. It starts from a representation by product states
$a(b)\otimes b$ and shows by tomography that they are feasible. In both proofs only one of the two systems has to be
extended, in contrast to hierarchies of Sherali--Adams type.

The representation~\eqref{eq:representation} also follows from Theorem~\ref{thm:main}. For fixed $k$ the measures that the
theorem yields for $y_n$ have a limit point as $n\to\infty$, and this measure represents $y_k$ exactly. A limit point of
these measures as $k\to\infty$ represents all $y_k$ at the same time. The conditional expectation $a(b)$ of $a$ given $b$
then satisfies $a(b)\otimes b\in K_C$, because the set of all $a$ with $a\otimes b\in K_C$ is closed and convex.

The proposition contains the usual de Finetti theorem for a single system. If $(z_N)$ is a compatible sequence
of permutation-invariant states of $N$ copies of $K$, then $y_n=z_{n+1}$ defines a compatible sequence of
feasible extensions for the constraint $\{q\in K\maxT K:q_A=q_B\}$. The feasible product states are
$b\otimes b$, and we obtain $z_N=\int b^{\otimes N}\dd\mu(b)$.

\section{Outlook}\label{sec:outlook}

Theorem~\ref{thm:main} shows that symmetric extensions converge for every closed convex constraint with a feasible pair, at
a rate that is controlled by the function $\omega_C$. For local equality constraints that hold conditioned on all other
systems, already one-sided extensions have the optimal rate $1/n$. The following questions remain open.

\begin{enumerate}[label=(\arabic*)]
\item \emph{Which global constraints allow the rate $1/n$ for one-sided extensions?} If $\omega_C\ne0$, then the bound in
      Theorem~\ref{thm:main} for $m=1$ is at best of order $1/\sqrt n$. In Example~\ref{ex:signs} this is the true order,
      but equal marginals allow the rate $1/n$ (Remark~\ref{rem:equal}). We do not know a general criterion.
\item \emph{Is there a constructive proof of Proposition~\ref{prop:onesided}?} Our proof uses a separation argument and
      does not produce the separable state. Mixtures of products of conditional states do not suffice by
      Proposition~\ref{prop:marginals}. An explicit rounding procedure with error $1/n$ would yield good encoders and
      decoders from the optimizers of the programs in Section~\ref{sec:coding}.
\item \emph{What are the optimal constants for quantum channels?} The factor $d(d+2)$ in
      Proposition~\ref{prop:onesided}(i) is of the right order for general state spaces
      (Appendix~\ref{app:dimension}). For the programs in Section~\ref{sec:coding} it gives a bound of order
      $M^4d_{\bar A}^4/n$ for the relative error. For the completely dephasing channel in dimension $M^2$ this error is only
      $(M-1)/n$. We do not know the worst case over all channels as a function of $M$ and $d_{\bar A}$.
\item \emph{How does the error depend on the numbers $j$ and $k$ of retained copies?} Theorems~\ref{thm:main}
      and~\ref{thm:copies} give the optimal rates for fixed $j$ and $k$, but with constants that grow quickly. For quantum
      states without constraints and $j+k\ge3$ the error is of order $(j-1)/m+(k-1)/n$ with constants that depend only on
      the dimensions~\cite[Proposition~3]{ZBPPT}. We do not know whether this is true for all state spaces.
\end{enumerate}

\section*{Statements and declarations}

\begingroup\small
\noindent\textbf{Acknowledgement.} We thank Martin Pl\'avala for insightful discussions.

\smallskip
\noindent\textbf{Funding.}
JZ acknowledges support from the European Research Council (ERC) and the Deutsche Forschungsgemeinschaft (DFG, German
Research Foundation). Funding for this work includes ERC Grant Agreement No.~948139 and DFG support under Germany's
Excellence Strategy~-- \mbox{EXC 2004/2 -- 390534769} (ML4Q-2).

\smallskip
\noindent\textbf{Competing interests.} The authors have no competing interests to declare.

\smallskip
\noindent\textbf{Data availability.} No datasets were generated or analysed during the current study.

\smallskip
\noindent\textbf{Formal verification.} All theorems, propositions, lemmas and corollaries are formalized and proved in
Lean~4~\cite{Lean} with the library mathlib~\cite{mathlib}. The same holds for the claims in the numbered examples and
remarks, except for comparisons with the literature. The proofs assume no result from the literature and use only the
three standard axioms of Lean. Tables, figures and some remarks in the text are not formalized. The Lean files accompany
this paper as ancillary files. They include a list that assigns a Lean statement to every numbered statement and names
the parts of the text that are not formalized.

\smallskip
\noindent\textbf{Use of generative AI.}
The authors conceived the project, identified the research questions, developed the framework and the general ideas of
the proofs, and directed the research. All decisions on the scientific direction, the results and their presentation
were made by the authors. OpenAI's ChatGPT (including GPT-6.3 Astra) and Anthropic's Claude (including Fable 5.2 and
Opus 5.6) assisted in refining the mathematical arguments and developing proofs, in numerical checks and literature
research, and in preparing the manuscript and the code for the figures. Any content not developed by the authors was
reviewed by the authors, who take full responsibility for the published work. The Lean files were written by Claude
Opus 5.6, which also compared the Lean statements with the text of the paper.\par
\endgroup

\appendix

\section{Optimality of the second term}\label{app:sharp}

In this appendix we show that the second term in Theorem~\ref{thm:main} cannot be improved. For nonnegative functions we
write $F\asymp G$ if $c^{-1}G\le F\le cG$ with an absolute constant $c>0$.

\begin{proposition}[Optimality of the second term]\label{prop:sharp}
Let $\varphi\colon[0,1]\to[0,1]$ be a concave and strictly increasing bijection. There are classical
systems $A$ and $B$ with $16$ outcomes each and a constraint $K_C\subseteq K_A\maxT K_B$ with
$P_C\ne\varnothing$ such that
\[
 \omega_C(\eta)\asymp\varphi(\eta)\quad(0\le\eta\le1),\qquad
 \sup_{x\in\Sigma_C^{m,n}}\dist(x,S_C)\asymp\varphi\bigl((mn)^{-1/2}\bigr)\quad(m,n\ge1).
\]
\end{proposition}

With $\varphi(\eta)=\eta^\theta$ this shows that the rate $(mn)^{-\theta/2}$ in Corollary~\ref{cor:rates} is optimal for
every $0<\theta\le1$. Since $\varphi$ may tend to zero arbitrarily slowly as $\eta\to0$, there is no rate that holds for
all constraints. For $m\le n$ the largest error in Theorem~\ref{thm:main} has the same order for every fixed $k$. The lower
bound follows from the case $k=1$ by discarding copies. The upper bound is the theorem itself, because
$\varphi(\eta)\ge\eta$ by concavity and hence $1/n\le(mn)^{-1/2}\le\varphi((mn)^{-1/2})$.

\begin{proof}
By concavity we have $\varphi(\eta)\ge\eta$ and $\varphi(\min\{\alpha\eta,1\})\le\alpha\,\varphi(\eta)$ for
$\alpha\ge1$. The upper bound for the supremum follows from the statement on $\omega_C$. Indeed, both systems have the
affine dimension $15$. For $\eta=(mn)^{-1/2}$ Proposition~\ref{prop:coupled}(i) therefore gives the bound
$\eps+\omega_C(\eps)$ with $\eps=30\,\eta$, and $\omega_C(30\,\eta)\le30\,\omega_C(\eta)$ since $\omega_C$ is concave with
$\omega_C(0)=0$. It remains to construct the constraint and feasible extensions that are far from $S_C$.

We first construct an example for $m\le n$, in which each system has four outcomes. Let $g=\varphi^{-1}$. This function is
convex and strictly increasing with $g(0)=0$ and $g(1)=1$. The system $A$ has the outcomes
$(R,T)\in\{-1,1\}\times\{0,1\}$ and $B$ has the outcomes $(S,U)\in\{-1,1\}\times\{0,1\}$, so that $\norm{\cdot}$ is the
$\ell_1$-norm. Let $K_C$ be the set of all $q$ with
\begin{equation}\label{eq:sharp-constraint}
 \min_{|c|\le1}\E_q\bigl[(R-c)(S-cU)\bigr]\ \ge\ \bigl|\E_q[S-RU]\bigr|+g(\E_qT).
\end{equation}
The left-hand side is concave in $q$ and the right-hand side convex, so $K_C$ is closed and convex.

The idea is the following. For a product state the left-hand side is at most zero, as the choice $c=\E_qR$ shows, and the
constraint forces $T=0$. For the extension we use a hidden parameter $z\in[-1,1]$. Conditioned on $z$ all variables are
independent, $R$ and $S$ have the means $z$ and $\lambda z$, and $U$ has the mean $\lambda$. The left-hand side is then
$\lambda$ times the variance of $z$ conditioned on the outcomes for the other copies. For $\lambda=\sqrt{m/n}$ the copies of
$R$ and the copies of $S$ contain about the same amount of information about $z$, and the variance is typically of order
$1/m$. Hence the constraint allows $g(\E T)$ to be of order $\lambda/m=(mn)^{-1/2}$.

\smallskip
\noindent\emph{Step 1. Feasible product states and the function $\omega_C$.}
Let $p$ be a product state for which $R,T,S,U$ have the expectations $\rho,t,s,u$. Then
$\E_p[(R-c)(S-cU)]=(\rho-c)(s-cu)$. For $c=\rho$ the constraint gives $t=0$ and $s=\rho u$. Conversely, if $t=0$ and
$s=\rho u$, then the left-hand side of~\eqref{eq:sharp-constraint} is $\min_cu(\rho-c)^2=0$, and the right-hand side is zero
as well. Hence $P_C$ consists of the product states with $t=0$ and $s=\rho u$.

Let $\dist(p,K_C)\le\eta\le1$ and let $q\in K_C$ be a closest point. The function $(R-\rho)(S-\rho U)$ is bounded by $4$
and has expectation zero in the state $p$. Its expectation in the state $q$ is therefore at most $4\eta$, and with $c=\rho$
the constraint for $q$ gives
\[
 \bigl|\E_q[S-RU]\bigr|+g(\E_qT)\le4\eta .
\]
Since $|S-RU|\le2$ and $0\le T\le1$, the expectations of $S-RU$ and $T$ in the states $p$ and $q$ differ by at most $2\eta$
and $\eta/2$. Hence $|s-\rho u|\le6\eta$ and $t\le\varphi(\min\{4\eta,1\})+\eta/2$. We obtain a feasible product state from
$p$ by setting $T=0$ and by flipping the sign $S$ with a probability that depends only on its value, such that its mean
becomes $\rho u$. This does not change the distribution of $U$. The distance from $p$ is at most
\[
 2t+|s-\rho u|\le2\varphi(\min\{4\eta,1\})+7\eta\le15\varphi(\eta).
\]
Since the distance between two states is at most $2$, every product state $p$ satisfies
$\dist(p,P_C)\le15\,\varphi(\min\{\dist(p,K_C),1\})$. Here $\varphi(\min\{t,1\})$ is concave in $t\ge0$, so
$\omega_C(t)\le15\,\varphi(\min\{t,1\})$.

For the lower bound let $R$ and $S$ be independent uniform signs, let $U=1$, and let $T$ be independent of them with mean
$t=\varphi(\eta)$. This product state has distance at least $2t=2\varphi(\eta)$ from $P_C$, because $T=0$ for all states in
$P_C$. Now replace the distribution of $(R,S)$ by
\[
 \Pr(R=i,\,S=j)=\frac{1+ij\,g(t)}4\qquad(i,j\in\{-1,1\}),
\]
where $T$ remains independent of $(R,S)$. The resulting state is feasible, since $\E[(R-c)(S-c)]=g(t)+c^2$ and
$\E[S-R]=0$. Its distance from the product state is $g(t)=\eta$. Since $\omega_C$ is nondecreasing, we obtain
$\omega_C(\eta)\ge2\varphi(\eta)$.

\smallskip
\noindent\emph{Step 2. A feasible extension for $m\le n$.} Put
\[
 \lambda=\sqrt{m/n},\qquad \chi(z)=(1-z^2)^2,\qquad
 \delta=\tfrac12\varphi\Bigl(\frac{1}{24\sqrt{mn}}\Bigr).
\]
Let $z$ be uniformly distributed on $[-1,1]$. Conditioned on $z$, let the variables $R_i,T_i$ $(i\le m)$ and $S_j,U_j$
$(j\le n)$ all be independent with expectations
\[
 \E[R_i\mid z]=z,\qquad\E[T_i\mid z]=\delta\chi(z),\qquad
 \E[S_j\mid z]=\lambda z,\qquad\E[U_j\mid z]=\lambda .
\]
This distribution is invariant under permutations. Let $h$ be an outcome of positive probability on
$A_2\cdots A_mB_2\cdots B_n$, and denote by $\E_h$ and $\Var_h$ the expectation and the variance conditioned on $h$. For the
variables of $A_1B_1$ we get $\E_h[S-RU]=0$ and $\E_h[(R-c)(S-cU)]=\lambda\E_h[(z-c)^2]\ge\lambda\Var_h(z)$. We claim that
\begin{equation}\label{eq:sharp-variance}
 \Var_h(z)\ge\frac{\E_h\chi(z)}{48m} .
\end{equation}
Then~\eqref{eq:sharp-constraint} holds conditioned on $h$. Indeed, $\E_hT=\delta\,\E_h\chi(z)$, and the convexity of $g$
gives
\[
 g(\E_hT)\le\tfrac12\E_h\chi(z)\,g(2\delta)=\frac{\E_h\chi(z)}{48\sqrt{mn}}
 =\frac{\lambda\,\E_h\chi(z)}{48m}\le\lambda\Var_h(z).
\]
Every product of effects on $A_2,\dots,A_m,B_2,\dots,B_n$ is a nonnegative combination of such outcomes, and $K_C$ is
convex. By Lemma~\ref{lem:lift} we have constructed a feasible $(m,n)$-extension.

To prove~\eqref{eq:sharp-variance} we use a weighted form of the Cram\'er--Rao inequality, in which the weight $\chi$
removes the boundary terms. Let $f$ be the density of $z$ conditioned on $h$ and $\Lambda=\log f$. Up to a constant, $f$
is a product of $m-1$ factors $1\pm z$, of $n-1$ factors $1\pm\lambda z$, and of $m-1$ factors that are $\delta\chi$ or
$1-\delta\chi$. We have $\chi\le4(1\pm\alpha z)^2$ for $0\le\alpha\le1$, and $\chi\le1$, $\chi''\le8$,
$(\chi')^2\le16\chi$ and $\delta\le1/2$. This gives
\begin{gather*}
 -\bigl(\log(1\pm\alpha z)\bigr)''=\frac{\alpha^2}{(1\pm\alpha z)^2}\le\frac{4\alpha^2}{\chi},\qquad
 -(\log\chi)''=\frac{4(1+z^2)}{\chi}\le\frac8\chi,\\
 -\bigl(\log(1-\delta\chi)\bigr)''=\frac{\delta\chi''}{1-\delta\chi}
 +\frac{\delta^2(\chi')^2}{(1-\delta\chi)^2}\le8+16\le\frac{24}{\chi} .
\end{gather*}
As $n\lambda^2=m$, we obtain $-\Lambda''\le\bigl(4(m-1)+4(n-1)\lambda^2+24(m-1)\bigr)/\chi\le32m/\chi$. The
function $V=\chi'+\chi\Lambda'$ satisfies
\[
 Vf=(\chi f)',\qquad V^2f=(\chi')^2f-\chi^2\Lambda''f+(\chi^2f')' .
\]
Since $f$ is a polynomial and $\chi(\pm1)=0$, the boundary terms in the integrals vanish. Hence
\[
 \E_h\bigl[(z-\E_hz)V\bigr]=-\E_h\chi,\qquad
 \E_hV^2=\E_h\bigl[(\chi')^2-\chi^2\Lambda''\bigr]\le48m\,\E_h\chi ,
\]
and the Cauchy--Schwarz inequality gives~\eqref{eq:sharp-variance}.

\smallskip
\noindent\emph{Step 3. Conclusion.} Let $x$ be the marginal on $A_1B_1$. Since $T=0$ for all states in
$S_C$, we have $\dist(x,S_C)\ge2\,\E T$. With $\frac12\int_{-1}^1\chi(z)\dd z=\frac8{15}$ and the concavity
of $\varphi$ we get
\[
 \dist(x,S_C)\ge\frac{16\,\delta}{15}\ge\frac1{45}\,\varphi\bigl((mn)^{-1/2}\bigr)\qquad(m\le n).
\]

To cover all $m$ and $n$ by the same constraint, let $A$ have the $16$ outcomes $(R,T,S',U')$ and $B$ the $16$ outcomes
$(S,U,R',T')$, and require~\eqref{eq:sharp-constraint} for the group $(R,T;S,U)$ and for the group $(R',T';S',U')$. If a
product state has distance at most $\eta\le1$ from this constraint, then the marginal on each group has distance at most
$\eta$ from~\eqref{eq:sharp-constraint}. We apply the changes of Step~1 to the two groups one after the other. These are
local operations on the variables of one group, so the state remains a product state, and the marginal on the other
group does not change. In total the state changes by at most $30\varphi(\eta)$. For the lower bounds we use the
constructions above for the first group if $m\le n$ and for the second group otherwise, together with independent copies
of a fixed feasible product state of the other group.
\end{proof}

\begin{remark}[Semidefinite constraints]\label{rem:matrix}
For $\varphi(\eta)=\sqrt\eta$ a linear matrix inequality suffices. With the variables $R,T,S,U$ from the proof let $K_C$
be the set of all $q$ with
\begin{equation}\label{eq:matrix}
 \E_qS=\E_q[RU],\qquad
 \begin{pmatrix}\E_q[RS]&\E_qS&\E_qT\\\E_qS&\E_qU&0\\\E_qT&0&1\end{pmatrix}\succeq0 .
\end{equation}
By a Schur complement, this means that $\E_q[S-RU]=0$ and $\E_q[(R-c)(S-cU)]\ge(\E_qT)^2$ for all $c\in\R$. The proof
applies with small changes. It shows that $\omega_C(\eta)\asymp\sqrt\eta$, and that for $m\le n$ the largest error is of
order $(mn)^{-1/4}$.

Smaller exponents are also possible. Let $j\ge1$. We replace $T$ by variables $T_1,\dots,T_j\in\{0,1\}$ of the system $A$,
impose~\eqref{eq:matrix} with $T_1$ in place of $T$, and require in addition
\[
 \begin{pmatrix}\E_qT_i&\E_qT_{i+1}\\\E_qT_{i+1}&1\end{pmatrix}\succeq0\qquad(1\le i<j),
\]
that is, $(\E_qT_{i+1})^2\le\E_qT_i$. Then all $T_i$ vanish in feasible product states, and Step~1 of the proof gives
$\omega_C(\eta)\asymp\eta^\theta$ with $\theta=2^{-j}$, where the constants now depend on $j$. For the extension in
Step~2 let every copy of $T_i$ have the mean $\delta_i\chi(z)$ conditioned on $z$, where $\delta_1$ is a small multiple
of $(mn)^{-1/4}$ and $\delta_{i+1}=\sqrt{\delta_i}$. This only changes the constant in~\eqref{eq:sharp-variance}, and
the additional constraints hold because $\E_h\chi\le1$. Since $\E T_j$ is of order $(mn)^{-\theta/2}$, this is the order
of the largest error for $m\le n$.

These rates also occur for semidefinite programs. Let $A$ and $B$ be quantum systems with Hilbert spaces of dimension
$2^{j+1}$ and $4$, and replace the variables by diagonal matrices. Then $T_j$ has the expectation zero in all feasible
product states. Since dephasing preserves the constraint, the relaxations for the maximum of $\E_qT_j$ have errors of
order $(mn)^{-\theta/2}$ for $m\le n$.
\end{remark}

\section{Several retained copies of \texorpdfstring{$B$}{B}}\label{app:copies}

In this appendix we prove Proposition~\ref{prop:onesided}(ii), that is, the rate $1/n$ for $k$ retained copies of $B$. We
extend the proof of part~(i) in Sections~\ref{sec:reduction} and~\ref{sec:barrier}. We fix $k\ge1$ and put $r=r_B$. If
$r=0$, then all states are product states, so let $r\ge1$. The letters $c,c_0,c_1,\dots$ denote
positive constants that depend only on $k$ and $r$, except for $c_0$, $c_4$ and $c_6$, which also depend on $r_A$.

A multilinear form $W$ on $V_A\times V_B^k$ is identified with a linear functional on
$V_A\otimes V_B^{\otimes k}$. We call it \emph{symmetric} if it is symmetric in the last $k$ arguments, and
we write
\[
 W(v;b)=W(v,b,\dots,b)\qquad(v\in V_A,\ b\in V_B).
\]

\subsection{Reduction and overview}\label{app:copies-reduction}

As in Section~\ref{sec:reduction} we reduce the claim to a single inequality.

\begin{proposition}[Violation of an inequality, $k$ copies]\label{prop:k-scalar}
Let $n\ge k$, let $y\in K_A\maxT K_B^{\maxT n}$ be invariant under permutations of the copies of $B$, and
let $W$ be symmetric with $0\le W(a;b)\le1$ for all $a\in K_A$ and $b\in K_B$. Then
\[
 -W(y_{AB_1\cdots B_k})\le\frac{c_0}n .
\]
\end{proposition}

This proposition corresponds to Lemma~\ref{lem:bounded}. Proposition~\ref{prop:onesided}(ii) follows from it by the two
arguments of Section~\ref{sec:reduction}. First, let $0\le W(a;b)\le u(a)$ with $u\in A(K_A)$. We repeat the proof of
Proposition~\ref{prop:scalar} with the map $T(v)=(u(v),W(v,\cdot))$. The symmetric $k$-linear forms on $V_B$ make up a space
of dimension $\binom{r+k}k$, so the affine dimension of the new state space is at most $\binom{r+k}k$. If $c$ is the
largest constant $c_0$ for these dimensions, we get $-W(y_{AB_1\cdots B_k})\le c\,u(y_A)/n$. Here $c$ depends
only on $k$ and $r$. Second, we apply the separation argument to the point $(y_A,y_{AB_1\cdots B_k})$ and the
compact convex set
\[
 \bigl\{(s_A,s+v):s\in\conv\{a\otimes b^{\otimes k}:a\in K_A,\,b\in K_B\},\ \norm{v}_\pi\le2c/n\bigr\}.
\]
The separating form may be symmetrized, since $y$ and $s$ are symmetric and symmetrization does not increase the norm
$\norm{\cdot}_{\pi,*}$. It is not zero, as the choice $s=y_A\otimes b^{\otimes k}$ with any $b\in K_B$ shows. The rest
of the argument is the same and gives Proposition~\ref{prop:onesided}(ii) with the constant~$2c$.

In the rest of this appendix we prove Proposition~\ref{prop:k-scalar}. As in Section~\ref{sec:barrier}, we measure copies of
$B$ one after the other and follow the conditional state $a$ of $A$ with the barrier function. For $k\ge2$ there are two new
difficulties.

First, let $q$ be the conditional state of $AB_1\cdots B_k$. The number $W(q)$ contains contributions from correlations
among the copies of $B$. We therefore measure a third of the copies at the beginning with a fixed measurement. This
determines the state $b$ of a copy of $B$ so well that these contributions are of order $1/n$ (Lemma~\ref{lem:moments}).

Second, the effects $g(w,\cdot)$ in the proof of Lemma~\ref{lem:step} are replaced by the functions
$W(w,\cdot,b,\dots,b)$ with $w\in C_A$. These can be negative at some points of $K_B$, and then they cannot be measured.
However, $b'\mapsto W(w;b')$ is a nonnegative polynomial, and this implies that the negative part is at most of order
$W(w;b)^{1/2}$. We split the function into a nonnegative function and a remainder of this size
(Lemma~\ref{lem:splitting}). Divided by its size, the remainder can be measured with two outcomes whose probabilities
add up to one. The barrier function then increases by an amount of the same order as for the nonnegative function
(Lemma~\ref{lem:k-step}).

\subsection{Preparations}\label{app:copies-preparations}

\emph{The fixed measurement.} We choose coordinates in $\aff K_B\cong\R^r$ as in~\eqref{eq:john}, so that the unit ball is
contained in $K_B$, and use the fixed measurement from Section~\ref{sec:conditioning}, now for $B$. Its result is a vector
$Y\in\R^r$ with $|Y|=r$ and $\E Y=b$ in the state $b$. In particular, $|b|\le r$ for all $b\in K_B$. Points of
$\R^r\cong\aff K_B$ are also regarded as elements of $V_B$. The origin is then a state $o\in K_B$, and differences of
points belong to the kernel of $1_B$.

Let $e_i$ be the effects of the fixed measurement and $\xi_i$ the corresponding results. The relation $\E Y=b$ says that the
linear map $v\mapsto\sum_ie_i(v)\xi_i$ is the identity on $K_B$ and hence on $V_B$. We apply it to $j$ copies of $B$. If the
fixed measurement of $B_1,\dots,B_j$ gives the results $Y_1,\dots,Y_j$, and if $a'$ is the conditional state of $A$, then
\begin{equation}\label{eq:reproduce}
 y_{AB_1\cdots B_j}=\E[a'\otimes Y_1\otimes\cdots\otimes Y_j].
\end{equation}

\emph{A bound for symmetric forms.} Let $\psi$ be a symmetric $k$-linear form on $V_B$ with $|\psi(b,\dots,b)|\le1$ for
$b\in K_B$. By the polarization formula
\[
 \psi(b_1,\dots,b_k)=\frac1{k!}\sum_{\varnothing\ne I\subseteq\{1,\dots,k\}}(-1)^{k-|I|}\,|I|^k\,
 \psi(b_I,\dots,b_I),\qquad b_I=\frac1{|I|}\sum_{i\in I}b_i ,
\]
we have $|\psi(b_1,\dots,b_k)|\le2^kk^k/k!$ for $b_i\in K_B$. A difference of two points of $\R^r$ with
length at most one is a difference of two states. With $\kappa=4^kk^k/k!$ we therefore have
\begin{equation}\label{eq:kappa}
 |\psi(v_1,\dots,v_k)|\le\kappa
\end{equation}
if each $v_i$ is a state in $K_B$ or an element of the kernel of $1_B$ with $|v_i|\le1$. This applies to
$\psi=W(a,\cdot)$ for $a\in K_A$. Each result $Y_i$ is the sum of the state $o$ and of $r$ times an element
of the kernel of $1_B$ of length one. Expanding the product in~\eqref{eq:reproduce} we get
$|W(y_{AB_1\cdots B_k})|\le\kappa(1+r)^k$.

\emph{Three groups of copies.} We discard at most two copies of $B$, so that their number is $3\ell$. If $\ell<k$, then
$n<3k$, and Proposition~\ref{prop:k-scalar} holds with a suitable constant by the last estimate. Let $\ell\ge k$. We
divide the copies of $B$ into three groups of $\ell$ copies.
\begin{itemize}
\item The copies of the first group are measured at the beginning with the fixed measurement. Let
      $\widehat Y$ be the average of the $\ell$ results.
\item The copies of the second group are measured one after the other. These measurements are adaptive and
      will be chosen below.
\item The copies of the third group are never measured. They ensure that at least $\ell$ copies remain at
      all times.
\end{itemize}
For $0\le i\le\ell$ let $\mathcal F_i$ be the information that is available at \emph{time $i$}, that is, after $i$ copies of
the second group have been measured. The \emph{remaining} copies are all copies of $B$ that have not been
measured at this time, including the third group. Let $q_i$ be the conditional state of $A$ and $k$ remaining copies of
$B$, with marginals $a_i$ and $b_i$ on $A$ and on one copy of $B$. By symmetry it does not matter which copies we take. We
omit the index $i$ at a fixed time.

\begin{lemma}[Conditional states after the fixed measurement]\label{lem:moments}
For every choice of the adaptive measurements on the second group and all $0\le i\le i'\le\ell$ the
following holds.
\begin{enumerate}[label=(\roman*)]
\item We have $\E|b_{i'}-b_i|^2\le4r^2/\ell$.
\item Let $q_{AB}$ be the marginal of $q=q_i$ on $A$ and one copy of $B$, and put
      \[
       R=W(a;b),\qquad\tau=W\bigl((q_{AB}-a\otimes b)\otimes b^{\otimes(k-1)}\bigr).
      \]
      Then $\E\bigl|W(q)-R-k\tau\bigr|\le c_1/\ell$.
\end{enumerate}
\end{lemma}

\begin{proof}
At time $i$ there are $N=2\ell-i\ge\ell$ remaining copies of $B$. Imagine that all of them are measured
with the fixed measurement, let $Y_1,\dots,Y_N$ be the results, and let $\overline Y$ be their average. The
$\ell$ results on the first group and the $N$ results on the remaining copies are exchangeable. Indeed,
the measurements in between may depend on the results on the first group, but for given results their
effects add up to the unit effect, so they do not change the joint distribution. If $Y$ and $\widetilde Y$ are
two different results among these $\ell+N$, then
\[
 \E|\overline Y-\widehat Y|^2=\bigl(\E|Y|^2-\E\,Y\cdot\widetilde Y\bigr)\Bigl(\frac1N+\frac1\ell\Bigr)
 \le\frac{4r^2}{\ell} .
\]
Moreover, $\E[\overline Y\mid\mathcal F_i]=b_i$, and both $\widehat Y$ and $b_i$ are known at time $i$. Hence
$\E|\overline Y-\widehat Y|^2=\E|\overline Y-b_i|^2+\E|b_i-\widehat Y|^2$, and we obtain
\begin{equation}\label{eq:concentration}
 \E|\overline Y-b_i|^2\le\frac{4r^2}\ell,\qquad\E|b_i-\widehat Y|^2\le\frac{4r^2}\ell .
\end{equation}
Since $b_i=\E[b_{i'}\mid\mathcal F_i]$, we have $\E|b_{i'}-b_i|^2\le\E|b_{i'}-\widehat Y|^2$, and~(i) follows
from~\eqref{eq:concentration} at time $i'$.

For~(ii) let $P(v)=v-1_B(v)b$ for $v\in V_B$. Writing $v=P(v)+1_B(v)b$ for each copy of $B$ and using the
symmetry of $q$ and $W$, we get
\[
 W(q)=\sum_{j=0}^k\binom kj\,W\bigl(q^{(j)}\otimes b^{\otimes(k-j)}\bigr),\qquad
 q^{(j)}=(\id_A\otimes P^{\otimes j})(q_{AB_1\cdots B_j}).
\]
The terms with $j=0$ and $j=1$ are $R$ and $k\tau$. We show that the other terms are of order $1/\ell$ on average. Let
$2\le j\le k$, and let $a'$ be the conditional state of $A$ given $\mathcal F_i$ and the results $Y_1,\dots,Y_N$. We
apply~\eqref{eq:reproduce} to the conditional state at time $i$. Since $P(Y_s)=Y_s-b$, we obtain
\[
 W\bigl(q^{(j)}\otimes b^{\otimes(k-j)}\bigr)
 =\E\bigl[W(a',Y_{s_1}-b,\dots,Y_{s_j}-b,b,\dots,b)\bigm|\mathcal F_i\bigr]
\]
for any $j$ different indices $s_1,\dots,s_j$. We average over all choices of these indices. If tuples with
repeated indices are included in the average, it changes by at most $j^2\kappa(2r)^j/N$, because the
fraction of such tuples is at most $\binom j2/N$ and the modulus of $W$ is at most $\kappa(2r)^j$
by~\eqref{eq:kappa}. The average over all tuples is
\[
 \E\bigl[W(a',\overline Y-b,\dots,\overline Y-b,b,\dots,b)\bigm|\mathcal F_i\bigr],
\]
and its modulus is at most $\kappa(2r)^{j-2}\,\E[|\overline Y-b|^2\mid\mathcal F_i]$. Now~(ii) follows
from~\eqref{eq:concentration}.
\end{proof}

\emph{Nonnegative polynomials.} The next lemma will be applied to the polynomials $\phi=W(w;\cdot)$ with $w\in C_A$. The
function $L$ in the lemma is then $W(w,\cdot,b,\dots,b)$.

\begin{lemma}[Splitting]\label{lem:splitting}
There is a constant $\kappa'$, depending only on $k$, with the following property. Let $K$ be a state
space, let $\phi$ be a polynomial of degree at most $k$ on $\aff K$ with $0\le\phi\le1$ on $K$, let $b\in K$
and $\rho=\phi(b)$, and put
\[
 L(x)=\rho+\tfrac1k\,\mathrm d\phi(b)[x-b]\qquad(x\in K).
\]
Then there is $\zeta\in A(K)$ with $\zeta\le L$, $|\zeta|\le\kappa'\sqrt\rho$ and $\zeta(b)\ge0$.
\end{lemma}

\begin{proof}
Suppose that for some $\sigma>0$ there is no $\zeta\in A(K)$ with $\zeta\le L$, $|\zeta|\le\sigma$ and $\zeta(b)\ge0$.
We show that $\sigma<\kappa'\sqrt\rho$ with a constant $\kappa'$. The functions with the last two properties form a
compact convex set that does not meet the closed convex set $L-A(K)^+$. We separate the two sets by a linear functional
on $A(K)$. It is nonnegative on $A(K)^+$, so after normalization it is the evaluation at a point $x\in K$. Hence
\[
 L(x)<-\sigma\mu,\qquad\mu=\max\{-\zeta(x):\zeta\in A(K),\ |\zeta|\le1,\ \zeta(b)\ge0\}.
\]
By duality, $\mu$ is the minimum of the base norm of $x-\lambda b$ over $\lambda\ge0$. For the optimal
$\lambda$ we can write $x-\lambda b=\beta x'-\gamma x''$ with $x',x''\in K$, $\beta,\gamma\ge0$ and
$\beta+\gamma=\mu$. Applying $1_K$ gives $1-\lambda=\beta-\gamma$ and therefore
\[
 x-b=\beta(x'-b)-\gamma(x''-b).
\]
In particular $\mu>0$, since $\mu=0$ would give $x=b$ and $L(x)=\rho\ge0$.

The polynomial $Q(s_1,s_2)=\phi\bigl(b+s_1(x'-b)+s_2(x''-b)\bigr)$ takes values in $[0,1]$ on the triangle
$s_1,s_2\ge0$, $s_1+s_2\le1$. All norms on the space of polynomials of degree at most $k$ in two variables are
equivalent, so the coefficients of $Q$ are bounded in terms of $k$. The homogeneous part $Q_j$ of degree $j$ thus
satisfies $|Q_j(s_1,s_2)|\le C_k(|s_1|+|s_2|)^j$ for all $s_1,s_2\in\R$, with a constant $C_k$ that depends only on $k$.
Let $G=\mathrm d\phi(b)[x-b]=Q_1(\beta,-\gamma)$. For $0<t\le1$ the point $b+t(x-b)$ belongs to $K$. If also $t\mu\le1$,
we get
\[
 0\le\phi\bigl(b+t(x-b)\bigr)=Q(t\beta,-t\gamma)\le\rho+tG+kC_k\,t^2\mu^2 .
\]
If $\rho>0$, we choose $t=\min\{1,\sqrt\rho/\mu\}$ and obtain $-G\le\rho+(1+kC_k)\mu\sqrt\rho$. If $\rho=0$, the same
bound follows by letting $t\to0$. In both cases
\[
 L(x)=\rho+\frac Gk\ge-\frac{1+kC_k}{k}\,\mu\sqrt\rho .
\]
Together with $L(x)<-\sigma\mu$ this shows $\sigma<\kappa'\sqrt\rho$ with $\kappa'=(1+kC_k)/k$. Hence a
function $\zeta$ exists for every $\sigma\ge\kappa'\sqrt\rho$ with $\sigma>0$, and by compactness also for
$\sigma=\kappa'\sqrt\rho$ if $\rho=0$.
\end{proof}

\subsection{One measurement}\label{app:copies-step}

The following lemma replaces Lemma~\ref{lem:step}. The left-hand side of the inequality is the expected increase of the
barrier function.

\begin{lemma}[One measurement, $k$ copies]\label{lem:k-step}
Let $q$ be the conditional state of $A$ and $k$ remaining copies of $B$ at some time, with marginals $a$
and $b$, and let $R$ and $\tau$ be as in Lemma~\ref{lem:moments}. Let $a_*\in K_A$ be an interior point of
$C_A$, and put $R_*=W(a_*;b)$. There is a measurement on one copy of $B$ such that the conditional state
$a'$ of $A$ satisfies
\[
 \E\Psi(a_*+a')-\Psi(a_*+a)\ge\frac{\tau^2}{c_2\,(R+R_*+|\tau|)} ,
\]
where the right-hand side is read as zero if $\tau=0$.
\end{lemma}

\begin{proof}
We may assume $\tau\neq0$. Let $z=a_*+a$, and for $f\in A(K_B)$ put $\Delta(f)=(\id\otimes f)(q_{AB}-a\otimes b)\in V_A$. If
$f$ is an effect with probability $p=f(b)>0$ and conditional state $a_f$, then
\begin{equation}\label{eq:displacement}
 p\,(a_f-a)=\Delta(f),
\end{equation}
and if $f(b)=0$, then $\Delta(f)=0$. Both marginals of $q_{AB}-a\otimes b$ vanish. Hence
$\Delta(1_B)=0$ and, as in the proof of Lemma~\ref{lem:step}, the linear map
$Mv=\Delta(W(v,\cdot,b,\dots,b))$ on $V_A$ has trace $\tau$ and rank at most $r$. By Lemma~\ref{lem:trace}
there is $v$ with $z\pm v\in C_A$ and $\norm{Mv}_z\ge|\tau|/\sqrt{2r}$.

As in that proof let $w_\pm=(z\pm v)/4\in C_A$. Since $w_++w_-$ is a state, the polynomials
$\phi_\pm(b')=W(w_\pm;b')$ satisfy $0\le\phi_\pm\le1$ on $K_B$, and $\rho_\pm=\phi_\pm(b)$ satisfies
$\rho_++\rho_-=(R+R_*)/2$. The function $L$ in Lemma~\ref{lem:splitting} for $\phi_\pm$ is
\[
 L_\pm=W(w_\pm,\cdot,b,\dots,b).
\]
The lemma gives functions $\zeta_\pm$ with $|\zeta_\pm|\le\kappa'\sqrt{\rho_\pm}$ and $\zeta_\pm(b)\ge0$ such that
$L_\pm'=L_\pm-\zeta_\pm$ is nonnegative on $K_B$. Since $v=2(w_+-w_-)$, we have $Mv=2\Delta(L_+)-2\Delta(L_-)$. At least
one of the four functions $f\in\{L_+',\zeta_+,L_-',\zeta_-\}$ therefore satisfies
\begin{equation}\label{eq:large-displacement}
 \norm{\Delta(f)}_z\ge\tfrac18\norm{Mv}_z\ge\frac{|\tau|}{8\sqrt{2r}} .
\end{equation}
Let $\rho=\rho_+$ or $\rho=\rho_-$, depending on the sign in the index of $f$. Then $\rho\le R+R_*$.

Suppose first that $f$ is one of the functions $L_\pm'$. By~\eqref{eq:kappa} we have
$f\le c_3:=\kappa+\kappa'$. We measure $(f/c_3,1_B-f/c_3)$. Since $f(b)\le\rho$ and $c_3\ge1$, the first
outcome has probability $p\le\rho$. With $S=\norm{\Delta(f)}_z/c_3$, the expected increase is at least $S^2/(2(p+S))$
by~\eqref{eq:displacement} and~(P2). This is increasing in $S$. Inserting~\eqref{eq:large-displacement}
gives the claim with $c_2=256\,r\,c_3^2$.

Now suppose that $f$ is one of the functions $\zeta_\pm$. Then $\sigma=\kappa'\sqrt\rho$ is positive, since
otherwise $f=0$. We measure the two effects $(1_B+f/\sigma)/2$ and $(1_B-f/\sigma)/2$. Since
$\Delta(1_B)=0$, \eqref{eq:displacement} shows that $\norm{p\,(a'-a)}_z=S:=\norm{\Delta(f)}_z/(2\sigma)$ for
both outcomes, where $p$ is the probability of the outcome. The two probabilities add up to one. As in the
proof of Lemma~\ref{lem:step}, the expected increase is at least
\[
 \frac{(2S)^2}{2(1+2S)}=\frac{\norm{\Delta(f)}_z^2}{2\sigma^2+2\sigma\norm{\Delta(f)}_z} .
\]
This is increasing in $\norm{\Delta(f)}_z$. We insert~\eqref{eq:large-displacement} and use
$\sigma^2\le\kappa'^2(R+R_*)$ and $\sigma\le\kappa'$. Since $\kappa'\le c_3$ and $c_3\ge1$, the claim holds with
the same constant $c_2$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:k-scalar}}\label{app:copies-conclusion}

Let $t=-W(y_{AB_1\cdots B_k})$ and $D=r_A+1$. We may assume $t>0$. We may also assume, as in
Section~\ref{sec:barrier}, that all conditional states of $A$ are interior points of $C_A$, because the
constants below do not depend on the weight $\eta$ used there. Let $R_i$ and $\tau_i$ be the numbers in
Lemma~\ref{lem:moments} at time $i$. Since $\E W(q_i)=-t$, that lemma gives
\begin{equation}\label{eq:k-balance}
 \E R_i+t\le k\,\E|\tau_i|+\frac{c_1}\ell .
\end{equation}
We claim that there is a constant $c_4$ such that for every $1\le h\le\ell$ there are adaptive measurements
on $h$ copies of the second group and an index $j\in\{0,\dots,h-1\}$ with
\begin{equation}\label{eq:k-claim}
 \E R_j+t\le\frac{c_4}h .
\end{equation}
For $h=\ell$ this gives $t\le c_4/\ell\le5c_4/n$ and proves Proposition~\ref{prop:k-scalar}.

We prove the claim by induction on $h$. For $h=1$ it holds with $j=0$ if $c_4$ is large enough, since $R_0\le1$ and
$t\le\kappa(1+r)^k$. Let $h\ge2$ and $H=\lceil h/2\rceil$. By induction there are measurements and an index $j<H$ with
$\E R_j\le c_4/H\le2c_4/h$. We fix $a_*=a_j$ and perform $H$ further measurements according to
Lemma~\ref{lem:k-step}. This is possible because $j+H\le2H-1\le h$. For $j\le i<j+H$ the number $R_*$ in the
lemma is $W(a_j;b_i)$. We expand it in powers of $b_i-b_j$. The constant term is $R_j$. The linear term has
expectation zero, since $a_j$ and $b_j$ are known at time $j$ and $b_j=\E[b_i\mid\mathcal F_j]$.
By~\eqref{eq:kappa} the other terms are bounded by a constant times $|b_i-b_j|^2$.
Lemma~\ref{lem:moments}(i) and $h\le\ell$ give
\[
 \E W(a_j;b_i)\le\E R_j+\frac{c_5}\ell\le\frac{2c_4+c_5}h .
\]

As in Section~\ref{sec:barrier}, the barrier function increases by at most $D\log2$ during these steps. Let
$\overline\E$ be the expectation together with the average over $j\le i<j+H$, and put
$U=\overline\E|\tau_i|$. By~\eqref{eq:k-balance} we have $\overline\E R_i\le kU+c_1/h$.
Lemma~\ref{lem:k-step} and the Cauchy--Schwarz inequality yield
\[
 \frac{2D\log2}{h}\ge\frac{D\log2}{H}\ge
 \frac{U^2}{c_2\bigl((2c_4+c_5+c_1)/h+(k+1)U\bigr)} .
\]
This is a quadratic inequality for $hU$, and it implies $hU\le c_6(1+\sqrt{c_4})$, where $c_6$ does not
depend on $c_4$. With~\eqref{eq:k-balance} we get
\[
 \overline\E R_i+t\le\frac{k\,c_6(1+\sqrt{c_4})+c_1}{h} .
\]
If $c_4$ is chosen large enough, the right-hand side is at most $c_4/h$, and~\eqref{eq:k-claim} holds for
at least one of the indices $i$. This proves the claim and the proposition. \qed

\section{Dependence on the dimension}\label{app:dimension}

In this appendix we study how our bounds depend on the affine dimensions of the state spaces. We begin with one-sided
extensions without constraints. Let $x\in\Sigma^{1,n}$ and $d=\min\{r_A,r_B\}$. By Propositions~\ref{prop:marginals}(i)
and~\ref{prop:onesided}(i) there is a separable state $s$ with
\[
 \norm{x-s}_\pi\le\min\Bigl\{\frac{d}{\sqrt n},\,\frac{84\,d(d+2)}{n}\Bigr\}.
\]
The second bound is better if $n$ is larger than a multiple of $d^2$. We prove the first bound in
Section~\ref{app:both}. In Section~\ref{app:quadratic} we show that for general state spaces the minimum of the two
bounds in the norm $\norm{\cdot}_\pi$ is optimal up to an absolute constant factor, for every $d\ge2$ and all $n$. We
also show that the factor $\min\{r_A,r_B\}$ in Lemma~\ref{lem:conditioning} cannot be replaced by a function of smaller
order.

For quantum states the dependence on the dimension is better. For the trace norm and without constraints this is shown
in~\cite[Corollary~1.5]{JWX}. In Sections~\ref{app:log-local} and~\ref{app:log-global} we prove bounds in the norm
$\norm{\cdot}$ for local and for global constraints that depend only logarithmically on the dimension. In general they
contain a smaller power of~$1/n$ than our main results.

\subsection{Preserving both marginals}\label{app:both}

As in Section~\ref{sec:conditioning}, we measure the copies of $B$ one after the other and use that the conditional state
of $A$ is a martingale in a bounded set. We now choose the measurements for one bilinear form at a time. This bounds the
norm $\norm{\cdot}_\pi$.

\begin{proof}[Proof of Proposition~\ref{prop:marginals}(i)]
The separable states with the same marginals as $x$ form a compact convex set. By separation it is enough to
find, for every bilinear form $W$ with $\norm{W}_{\pi,*}\le1$, a state $s$ in this set with
$W(x-s)\le d/\sqrt n$.

Let $W$ be given. We describe a state $a\in K_A$ by the restriction of $W(a,\cdot)$ to the kernel of $1_B$. These
restrictions form a compact convex set $K'$ of affine dimension $r'\le d$. If $r'=0$, then
$W(x-x_A\otimes x_B)=0$ and we take $s=x_A\otimes x_B$. Otherwise we choose coordinates in $\aff K'$ such that
the ellipsoid of minimal volume that contains $K'$ is the unit ball in $\R^{r'}$. Let $v(a)$ be the
coordinates of the point corresponding to $a$. Then $|v(a)|\le1$ on $K_A$, and there are states $a_i\in K_A$ and
probabilities $\alpha_i$ such that $v_i=v(a_i)$ satisfy
\begin{equation}\label{eq:loewner}
 |v_i|=1,\qquad\sum_i\alpha_iv_i=0,\qquad\sum_i\alpha_iv_iv_i^{\mathsf T}=\frac1{r'}I .
\end{equation}
This is John's theorem for the minimal ellipsoid. We recall the argument. If~\eqref{eq:loewner} had no
solution, then by separation there would be a vector $p$ and a symmetric matrix $S$ with
$p\cdot v+v^{\mathsf T}Sv<\frac1{r'}\tr S$ for all $v\in K'$ with $|v|=1$. Subtracting a multiple of $I$ from
$S$ we may assume that $\tr S>0$ and $p\cdot v+v^{\mathsf T}Sv<0$ for these $v$. For small $t>0$ the map
$v\mapsto(I+tS)v+tp$ would send $K'$ into the unit ball, and since its determinant is larger than one, the
preimage of the unit ball would be a smaller ellipsoid containing $K'$.

We measure $B_1,\dots,B_n$ one after the other. In each step we choose $i$ with probability $\alpha_i$ and
measure the effects $(1_B\pm W(a_i,\cdot))/2$. Let $q$ be the conditional state of $A$ and the next copy of $B$
before a measurement, with marginals $a$ and $b$, and let $\xi=\pm1$ be the outcome and $a'$ the conditional
state of $A$ after it. Write $q-a\otimes b=\sum_ju_j\otimes w_j$ with $u_j$ and $w_j$ in the kernels of $1_A$ and
$1_B$, and let $T$ be the linear part of the affine map $v$. Given $i$ we have
\[
 \E\bigl[\xi(v(a')-v(a))\bigr]=\sum_jW(a_i,w_j)\,Tu_j=\Lambda(v_i),
\]
where $\Lambda$ is the affine map on $\R^{r'}$ with $\Lambda(v(c))=\sum_jW(c,w_j)Tu_j$. The trace of its linear part
$\Lambda_0$ is $\sum_jW(u_j,w_j)=W(q-a\otimes b)$. With Jensen's inequality and~\eqref{eq:loewner} we obtain
\[
 \E|v(a')-v(a)|^2\ge\sum_i\alpha_i|\Lambda(v_i)|^2\ge\frac{\norm{\Lambda_0}_2^2}{r'}
 \ge\frac{W(q-a\otimes b)^2}{r'^2} .
\]
Since $v(a)$ is a martingale in the unit ball, the sum of these expectations over all $n$ steps is at most one.
Let $q_j$ be the state $q$ before the measurement of $B_{j+1}$ and let
$s=\frac1n\sum_{j<n}\E\,(q_j)_A\otimes(q_j)_B$. This state has the marginals of $x$, and
\[
 W(x-s)=\frac1n\sum_{j<n}\E\,W\bigl(q_j-(q_j)_A\otimes(q_j)_B\bigr)\le\frac{r'}{\sqrt n}\le\frac d{\sqrt n} .
 \qedhere
\]
\end{proof}

\subsection{Optimality for general state spaces}\label{app:quadratic}

The following example shows that the minimum of the two bounds at the beginning of this appendix is optimal up to a
constant factor.

\begin{proposition}[Dependence on the dimension]\label{prop:quadratic}
Let $d\ge2$, let $K_A$ be the Euclidean unit ball in $\R^d$, and let $K_B=\{(t,v)\in\R\times\R^d:|v|\le t\le1\}$. For
every $n\ge1$ there is $x\in\Sigma^{1,n}$ such that all separable states $s$ satisfy
\[
 \norm{x-s}_\pi\ge\min\Bigl\{\frac{d}{32\sqrt n},\,\frac{d^2}{64n}\Bigr\}.
\]
\end{proposition}

\begin{proof}
The bilinear form $W(a,(t,v))=a\cdot v-t$ satisfies $-2\le W\le0$ on $K_A\times K_B$. We construct
$x\in\Sigma^{1,n}$ with $W(x)>0$. Its extension is given by symmetrized products of matrices. Put
\[
 h=\frac1{4n},\qquad\beta=\min\Bigl\{\frac1{4\sqrt n},\frac{d}{8n}\Bigr\},\qquad
 p=\frac{h^2+\beta^2}{2h}=\frac1{8n}+2n\beta^2 .
\]
Then $0<p\le\frac14$ and $p\le\frac12d\beta$. Indeed, if $n\le d^2/4$, then $\beta=1/(4\sqrt n)$, and
$p\le\frac14\le d/(8\sqrt n)=\frac12d\beta$. If $n>d^2/4$, then $\beta=d/(8n)$ and
$p=(4+d^2)/(32n)$, which is at most $d^2/(16n)=\frac12d\beta$ and at most $\frac14$ because $d\ge2$.

Let $e_0,\dots,e_d$ be the standard basis of $\R^{d+1}$, and let $J_i$ be the matrix with $J_ie_0=e_i$,
$J_ie_i=-e_0$ and $J_ie_j=0$ for $j\ne0,i$. We define a linear map $M$ from $A(K_B)$ to the
$(d+1)\times(d+1)$ matrices by
\[
 M(1)=(1-h)I,\qquad M(t)=(p-h)I,\qquad M(v_i)=\beta J_i .
\]
Let $b_0=(p,0)\in K_B$. We claim that the operator norm of $M(f)$ satisfies
\begin{equation}\label{eq:operator-bound}
 \norm{M(f)}_{\mathrm{op}}\le f(b_0)\qquad\text{for all }f\in A(K_B)^+ .
\end{equation}
It is enough to check this for the generators $1-t$ and $t+u\cdot v$ with $|u|\le1$ of the cone $A(K_B)^+$. We have
$M(1-t)=(1-p)I$. Moreover, $M(t+u\cdot v)=(p-h)I+\beta\sum_iu_iJ_i$ has the norm
$\bigl((p-h)^2+\beta^2|u|^2\bigr)^{1/2}\le p$, since $h^2+\beta^2=2hp$.

Let $Q$ be the projection of $\R^{d+1}$ onto the coordinates $1,\dots,d$. We define a tensor $y$ on $AB_1\cdots B_n$ by
prescribing its contraction with $f_1\otimes\cdots\otimes f_n$ on the copies of $B$. In homogeneous coordinates
$(1,a)$ on $K_A$, this is the vector
\[
 \Bigl(\prod_{j=1}^nf_j(b_0),\ \frac1{n!}\sum_{\sigma\in S_n}Q\,M(f_{\sigma(1)})\cdots M(f_{\sigma(n)})e_0\Bigr).
\]
For nonnegative $f_j$, the norm of the second component is at most the first component
by~\eqref{eq:operator-bound}, so the vector belongs to the cone over $K_A$. Hence $y$ is a permutation-invariant
state in $K_A\maxT K_B^{\maxT n}$. Let $x$ be its marginal on $AB_1$. Taking all but one of the $f_j$ equal to one,
we find
\[
 (1_A\otimes t)(x)=p,\qquad(a_i\otimes v_i)(x)=\beta(1-h)^{n-1}\ge\tfrac34\beta .
\]
Therefore $W(x)\ge\frac34d\beta-p\ge\frac14d\beta$. Since $W\le0$ on separable states and
$\norm{W}_{\pi,*}\le2$, the distance of $x$ from the separable states is at least $d\beta/8$.
\end{proof}

\begin{example}[The factor $\min\{r_A,r_B\}$ in Lemma~\ref{lem:conditioning}]\label{ex:cube}
Let $A$ be a classical system with the outcomes $(i,s)$, where $1\le i\le d$ and $s=\pm1$, and let $K_B=[-1,1]^d$, so
that $\min\{r_A,r_B\}=d$. For $z\in\{-1,1\}^d$ let $a_z$ be the uniform distribution on the $d$ outcomes $(i,z_i)$, and
let $y$ be the average of $a_z^{\otimes m}\otimes z^{\otimes n}$ over all $z$. The cone $A(K_B)^+$ is generated by the
functions $1\pm b_i$. Hence every measurement of $A_2,\dots,A_m,B_2,\dots,B_n$ can be refined such that each outcome
determines at most $m+n-2$ of the signs $z_i$, and the others remain independent and uniform. Let $W$ be the bilinear
form that is equal to $s\,b_i$ if $A$ has the value $(i,s)$. The functionals $1_A\otimes1_B\pm W$ are sums of products
of nonnegative functions, so $\norm{W}_*\le1$. For the conditional state $q$ of $A_1B_1$ and its marginals $a$ and $b$
we obtain
\[
 \E\,\norm{q-a\otimes b}\ge\E\,W(q-a\otimes b)=\frac1d\sum_{i=1}^d\E\Var(z_i)\ge1-\frac{m+n-2}d ,
\]
where $\Var(z_i)$ is the variance conditioned on the outcome. For $m=n=\lceil d/4\rceil$ this is larger than $\frac12$,
whereas the bound in Lemma~\ref{lem:conditioning} is $2d/\sqrt{mn}\le8$.
\end{example}

\subsection{Quantum states with local constraints}\label{app:log-local}

In the rest of this appendix $A$ and $B$ are quantum systems with Hilbert spaces of dimension $d_A$ and $d_B$, and
$\log$ is the natural logarithm. In the trace norm, the number of copies that is needed for a fixed error grows at least
linearly with the dimension. For example, the normalized projection onto the antisymmetric subspace of
$\CC^d\otimes\CC^d$ has a symmetric extension to $d-1$ copies of the second system, but its distance from every
separable state in the trace norm is at least one. In the norm $\norm{\cdot}$, which describes separable measurements, a
number of copies that is logarithmic in the dimension suffices. Without constraints this was first proved for local
measurements with one-way communication~\cite{BCY,BrandaoHarrow}. Jeronimo, Wu and Xu~\cite[Theorem~1.3]{JWXLOCC} proved
it for separable measurements, and even for all measurements whose effects have positive partial transposes. We now
include local constraints.

\begin{proposition}[Local constraints]\label{prop:log-local}
Let $\Delta_A$ and $\Delta_B$ be Hermiticity-preserving linear maps from the operators on $A$ and on $B$ to operators on
finite-dimensional Hilbert spaces. Let $\rho$ be a density matrix on $AB_1\cdots B_n$, invariant under permutations of
$B_1,\dots,B_n$, with
\begin{equation}\label{eq:log-local}
 (\Delta_A\otimes\id)(\rho)\succeq0,\qquad
 (\id_{B_1\cdots B_{n-1}}\otimes\Delta_B)(\rho_{B_1\cdots B_n})\succeq0 .
\end{equation}
Then there is a probability measure $\mu$ on pairs $(\alpha,\beta)$ of density matrices with
$\Delta_A(\alpha)\succeq0$ and $\Delta_B(\beta)\succeq0$ such that $\int\alpha\dd\mu=\rho_A$,
$\int\beta\dd\mu=\rho_B$ and, for all $1\le k\le n$,
\[
 \Bigl\lVert\rho_{AB_1\cdots B_k}-\int\alpha\otimes\beta^{\otimes k}\dd\mu\Bigr\rVert
 \le24\sqrt3\,\biggl(\frac{k\,\bigl(\log d_A+(k-1)\log d_B\bigr)}n\biggr)^{1/2} .
\]
\end{proposition}

Linear equality constraints are included, since $\Lambda(\beta)=0$ is equivalent to
$\Lambda(\beta)\oplus(-\Lambda(\beta))\succeq0$ if $\Lambda$ is Hermiticity-preserving. The constraint on $B$ is only
required after $A$ has been discarded. For equality constraints these are the assumptions of~\cite[Theorems~2.3
and~2.4]{BBFS}, where the error is bounded in the trace norm, with an additional factor that is polynomial in the
dimensions.

The bound even holds for all measurements whose effects have positive partial transposes, because the same is true
for~\eqref{eq:forged} by~\cite[proof of Corollary~6.3]{JWXLOCC}. Under the assumptions~\eqref{eq:log-local} the order
$n^{-1/2}$ is optimal. This is shown by Example~\ref{ex:signs} for equality constraints and by
Example~\ref{ex:local-inequalities} with $m=1$ for inequality constraints. If equality constraints hold conditioned on
all other systems, then Corollary~\ref{cor:quantum} gives the better order $1/n$, but already for $k=1$ its constant is
quadratic in the affine dimension.

The proof uses the construction in~\cite{JWXLOCC}. The copies of $B$ are first replaced by a larger number of new copies,
and only some of the new copies are measured. For a positive definite operator $\varphi$ let
\begin{equation}\label{eq:log-derivative}
 \mathcal L_\varphi(Z)=\int_0^\infty(\varphi+s)^{-1}Z(\varphi+s)^{-1}\dd s .
\end{equation}
This is the derivative of the logarithm at $\varphi$ in the direction $Z$. The map $\mathcal L_\varphi$ is completely
positive, and $\mathcal L_\varphi(Z)=\varphi^{-1}Z$ if $Z$ commutes with $\varphi$. Let $\tau$ be a density matrix on
$B'C$. We restrict $C$ to the support of $\tau_C$, so that $\tau_C$ is invertible. The \emph{forging channel}
of $\tau$ is the map
\[
 Z\mapsto\bigl(\tr_C\bigl[\tau\,(I\otimes\mathcal L_{\tau_C}(Z))\bigr]\bigr)^{\mathsf T}
\]
from the operators on $C$ to those on $B'$, where the transposition refers to a fixed product basis. It preserves the trace,
and it is completely positive, because for every operator $\Omega\succeq0$ on $B'C$ the map
$Y\mapsto(\tr_C[\Omega\,(I\otimes Y)])^{\mathsf T}$ has the Choi matrix
$\Omega^{\mathsf T}\succeq0$~\cite[Proposition~3.3]{JWXLOCC}.

\begin{proof}[Proof of Proposition~\ref{prop:log-local}]
\emph{One step of the construction}~\cite[Section~5]{JWXLOCC}\emph{.} Let $\rho$ be a density matrix on $A$ and $6N$
copies of $B$ that is invariant under permutations of these copies. We divide the copies of $B$ into three groups of
$2N$ copies. In each group we choose, independently of the others, a uniformly random number $0\le\ell<N$, keep $\ell$
copies and discard the rest. Let $C$ be the system of these $\ell$ copies, let $B'$ consist of $4N$ new copies of $B$,
and let $\tau$ be the marginal of $\rho$ on $4N+\ell$ copies of $B$, regarded as a density matrix on $B'C$. We replace
$C$ by $B'$ with the forging channel of $\tau$. Finally we permute the $12N$ new copies at random.

\smallskip
\noindent\emph{Constraints are preserved.} Suppose that $\rho$ satisfies~\eqref{eq:log-local}, and let $\rho'$ be
the resulting state of $A$ and $12N$ copies of $B$. We claim that $\rho'$ satisfies~\eqref{eq:log-local} with $\Delta_B$
replaced by the map $\overline\Delta_B(\beta)=\Delta_B(\beta^{\mathsf T})^{\mathsf T}$, where the transpositions refer
to fixed bases. The operator $(\Delta_A\otimes\id)(\rho')$ is the image of $(\Delta_A\otimes\id)(\rho)\succeq0$ under a
completely positive map, since only the copies of $B$ are changed. Now consider one of the new copies of $B$, and let
$\tau$ be the state used for its group. If we apply $\overline\Delta_B$ to this copy, then the forging channel of $\tau$
is replaced by the map
\[
 Z\mapsto\bigl(\tr_C\bigl[\Omega\,(I\otimes\mathcal L_{\tau_C}(Z))\bigr]\bigr)^{\mathsf T},
\]
where $\Omega$ is obtained from $\tau$ by applying $\Delta_B$ to the same copy. Since $\tau$ is a marginal of $\rho$
on copies of $B$, we have $\Omega\succeq0$ by~\eqref{eq:log-local}, and this map is completely positive. Hence
applying $\overline\Delta_B$ to one of the new copies in $\rho'$ gives a positive semidefinite operator, even without
discarding~$A$.

\smallskip
\noindent\emph{Repeating the step.} Now let $\rho$ be as in the proposition, and let $H_k=S(\rho_A)+(k-1)S(\rho_B)$, where
$S$ is the von Neumann entropy. Suppose first that $N=\lfloor n/6\rfloor\ge1$. We start with the marginal of $\rho$ on
$A$ and $6N$ copies of $B$ and repeat the step with $2N,4N,\dots$ in place of $N$. After $j$ steps we have a state
$\rho^{(j)}$ of $A$ and $6\cdot2^jN$ copies of $B$. Let $j$ be even. Then the transpositions cancel, so $\rho^{(j)}$
satisfies~\eqref{eq:log-local} and has the marginals $\rho_A$ and $\rho_B$. By~\cite[Corollary~5.2 and the proof of
Corollary~6.3]{JWXLOCC},
\begin{equation}\label{eq:forged}
 \bigl\lVert\rho_{AB_1\cdots B_k}-\rho^{(j)}_{AB_1\cdots B_k}\bigr\rVert\le12\,\Bigl(\frac{kH_k}N\Bigr)^{1/2}
 \qquad(1\le k\le N).
\end{equation}
We apply Lemma~\ref{lem:conditioning} to $\rho^{(j)}$ with one copy of $A$ and $N$ retained copies of $B$. The states $a$
and $b$ in this lemma are conditional states given an outcome of a measurement on other copies of $B$, so
$\Delta_A(a)\succeq0$ and $\Delta_B(b)\succeq0$ by~\eqref{eq:log-local}. Let $\mu_j$ be the distribution of $(a,b)$. It has
the averages $\rho_A$ and $\rho_B$, and the distance between $\rho^{(j)}_{AB_1\cdots B_k}$ and
$\int a\otimes b^{\otimes k}\dd\mu_j$ tends to zero as $j\to\infty$ for every $k\le N$. The pairs of density matrices that
satisfy the constraints form a compact set, so the measures $\mu_j$ have a limit point $\mu$ on this set. It has the same
averages, and by~\eqref{eq:forged} its error is at most $12(kH_k/N)^{1/2}$ for $k\le N$. Since $N\ge n/12$ and
$H_k\le\log d_A+(k-1)\log d_B$, this is the claimed bound.

\smallskip
\noindent\emph{The remaining cases.} If $n<6$, let $\mu$ be the point measure at $(\rho_A,\rho_B)$, which satisfies the
constraints by~\eqref{eq:log-local}. In this case, and for $k>N$ if $n\ge6$, we have $k>n/6$, and the bound is trivial.
Indeed, let $\sigma$ be a state of $AB_1\cdots B_k$ with the marginals $\rho_A$ and $\rho_B$. By the Araki--Lieb
inequality and subadditivity, its relative entropy with respect to $\rho_A\otimes\rho_B^{\otimes k}$ is
$S(\rho_A)+kS(\rho_B)-S(\sigma)\le H_k+S(\sigma_{AB_1\cdots B_{k-1}})\le2H_k$. By Pinsker's inequality, the distance
between two such states in the trace norm is at most $4\sqrt{H_k}\le24\sqrt3\,(kH_k/n)^{1/2}$.
\end{proof}

\subsection{Quantum states with global constraints}\label{app:log-global}

The construction in the last proof changes the copies of $B$ without regard to $A$, so it need not preserve global
constraints. We therefore return to conditional states, which are always feasible, as in Section~\ref{sec:coupled}. We
follow an idea of Bakshi and Rozos~\cite{BakshiRozos}, who treat LOCC measurements without constraints. Some copies of
$B$ are not measured and form a quantum system $R$. The correlations between $A_1$ and $B_1$ are controlled by the
conditional mutual information given $R$, and measurements of other pairs $A_jB_i$ ensure that a measurement of $A_1B_1$
reveals little about $R$.

\begin{proposition}[Global constraints]\label{prop:log-global}
Let $d=\max\{d_A,d_B\}$, and let $K_C$ be a constraint on $AB$ with at least one feasible pair. Let $y$ be a density
matrix on $A_1\cdots A_mB_1\cdots B_n$ that is a feasible $(m,n)$-extension, where $m\ge2$ and $n\ge2m$. Then there is a
probability measure $\mu$ on the set of feasible pairs such that
\[
 \Bigl\lVert y_{A_1B_1}-\int a\otimes b\dd\mu(a,b)\Bigr\rVert\le\delta+\omega_C(\delta),\qquad
 \delta=\frac{3\sqrt{\log d}}{(m-1)^{1/4}} .
\]
\end{proposition}

If $4\le n<2m$, one can discard copies of $A$ and apply the proposition with $\lfloor n/2\rfloor$ in place of~$m$. For a
fixed value of $\delta$ the number of copies is proportional to $(\log d)^2$. If $\omega_C(t)\le Lt^\theta$, then the
error is of order $m^{-\theta/4}$ in fixed dimensions. Theorem~\ref{thm:main} gives the better order $(mn)^{-\theta/2}$,
but with a constant that is polynomial in $d$. Without constraints the error is at most of order $(\log
d/n)^{1/2}$~\cite[Theorem~1.3]{JWXLOCC}. With global constraints we do not know the optimal power of $m$ in bounds that
depend only logarithmically on the dimension.

For the proof let $S(A)$ be the von Neumann entropy of the marginal on $A$, and so on. For a density matrix $\rho$ on
$ABR$ let $I(A:B|R)=S(AR)+S(BR)-S(ABR)-S(R)$ be the conditional mutual information and $I(A:B)$ the mutual information.
For probability distributions let $D(p\Vert q)=\sum_zp_z\log(p_z/q_z)$ be the relative entropy. For LOCC measurements
the following inequality is due to Bakshi and Rozos~\cite[Lemma~4.2 and Section~4.5]{BakshiRozos}. We need it for
separable measurements.

\begin{lemma}[Separable measurements]\label{lem:separable-information}
Let $\rho$ be a density matrix on $ABR$, and let $E_z\succeq0$ and $F_z\succeq0$ be finitely many operators on $A$ and
on $B$ with $\sum_zE_z\otimes F_z=I$. Let $T$ be the outcome of this measurement, with distributions $p$ and $q$ in the
states $\rho_{AB}$ and $\rho_A\otimes\rho_B$. Then
\[
 D(p\Vert q)\le I(A:B|R)+I(R:T),
\]
where both terms on the right-hand side refer to the state $\rho$.
\end{lemma}

It is essential that every effect is a product of effects on $A$ and on $B$. For example, let $A$, $B$ and $R$ be copies of
one uniformly distributed bit. If $T$ only tells whether the bits of $A$ and $B$ agree, then the right-hand side vanishes,
but the left-hand side is equal to $\log2$.

\begin{proof}[Proof of Proposition~\ref{prop:log-global}]
Let $r=\lceil\sqrt{2(m-1)}\,\rceil$. Then $r\le m\le n-m$. Let $R=B_2\cdots B_{r+1}$. As
in~\cite[Lemma~4.4]{BakshiRozos}, we measure some of the $m-1$ pairs $A_jB_{r+j}$, $2\le j\le m$, one after the other.
Let $W$ be the list of the outcomes so far, and consider separable measurements of the next pair, which may depend on
$W$. If the outcome $T$ of every such measurement satisfies
\begin{equation}\label{eq:little}
 I(R:T|W)\le\frac{r\log d}{m-1},
\end{equation}
then we stop. Otherwise we perform a measurement that violates~\eqref{eq:little} and add its outcome to $W$. After $m-1$
violations the chain rule would give $I(R:W)>r\log d$, which is impossible, because $I(R:W)\le S(R)$ for classical $W$.
Hence we stop before all pairs have been measured.

Let $\rho_w$ be the conditional state of $A_1B_1R$ given the final value $w$ of $W$. Since only products of effects on
single systems occur, the marginal of $\rho_w$ on $A_1B_1$ belongs to $K_C$ by Lemma~\ref{lem:lift}. Let $a_w$ and $b_w$
be the marginals of $\rho_w$ on $A_1$ and $B_1$. By~\eqref{eq:readout} there is a separable measurement of $A_1B_1$,
depending on $w$, whose outcome $T$ has distributions $p$ and $q$ in the states $(\rho_w)_{A_1B_1}$ and $a_w\otimes b_w$
such that $\norm{(\rho_w)_{A_1B_1}-a_w\otimes b_w}=\sum_z|p_z-q_z|$. For $0\le i<r$ let $R_i=B_2\cdots B_{i+1}$.
Lemma~\ref{lem:separable-information} for the state of $A_1B_1R_i$ and the monotonicity of the mutual information give
\[
 D(p\Vert q)\le I(A_1:B_1|R_i)+I(R:T).
\]
Since $\rho_w$ is invariant under permutations of $B_1,\dots,B_{r+1}$, the first term does not change if $B_1$ is
replaced by~$B_{i+2}$. By the chain rule the sum of these terms over~$i$ is $I(A_1:R)\le2\log d$, so for some $i$ the
first term is at most $(2/r)\log d$. By permutation invariance the pair $A_1B_1$ can take the place of the next pair
in~\eqref{eq:little}, so the average of $I(R:T)$ over $w$ is at most $r\log d/(m-1)$. With Pinsker's inequality we
obtain
\[
 \E\,\norm{(\rho_w)_{A_1B_1}-a_w\otimes b_w}^2\le2\,\E D(p\Vert q)
 \le\Bigl(\frac4r+\frac{2r}{m-1}\Bigr)\log d\le\delta^2 .
\]
For the last inequality let $u=\sqrt{2(m-1)}$. Then $u\le r\le u+1$ and $u\ge\sqrt2$, so the term in brackets is at most
$8/u+4/u^2\le11/u\le9/\sqrt{m-1}$.

The proof is completed as for Proposition~\ref{prop:coupled}(i). For every $w$ we replace $(a_w,b_w)$ by a feasible pair,
which changes $a_w\otimes b_w$ by at most $\omega_C(\norm{(\rho_w)_{A_1B_1}-a_w\otimes b_w})$. Since the average of
$(\rho_w)_{A_1B_1}$ is $y_{A_1B_1}$ and $\omega_C$ is concave and nondecreasing, the claim follows from Jensen's inequality.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:separable-information}]
Let $\varphi=\rho_R$. We may assume that $\varphi$ is invertible. The operators
\[
 \alpha_z=\tr_A[E_z\rho_{AR}],\qquad\beta_z=\tr_B[F_z\rho_{BR}],\qquad
 \gamma_z=\tr_{AB}[(E_z\otimes F_z)\rho]
\]
on $R$ are positive semidefinite and satisfy $p_z=\tr\gamma_z$ and $q_z=\tr\alpha_z\tr\beta_z$. Moreover,
\begin{equation}\label{eq:reference}
 I(R:T)=\sum_z\tr\gamma_z(\log\gamma_z-\log p_z-\log\varphi).
\end{equation}

\smallskip
\noindent\emph{Step 1. A lower bound for $I(A:B|R)$.} For every $z$ let $(\Pi_{zx})_x$ be a family of at most $N$ mutually
orthogonal projections on $R$ with $\sum_x\Pi_{zx}=I$, and put
\[
 p_{zx}=\tr[\Pi_{zx}\gamma_z],\qquad q_{zx}=\tr[\Pi_{zx}\alpha_z\Pi_{zx}\mathcal L_\varphi(\beta_z)]
\]
with the map from~\eqref{eq:log-derivative}. We claim that $q_{zx}>0$ if $p_{zx}>0$, and that
\begin{equation}\label{eq:refined}
 I(A:B|R)\ge\sum_{z,x}p_{zx}\log\frac{p_{zx}}{q_{zx}}-\log N .
\end{equation}
For $N=1$ this is the forging lemma of~\cite[Lemma~6.2]{JWXLOCC} for separable measurements. We extend its proof and use
the following facts from~\cite[Eq.~(15) and the proof of Lemma~6.7]{JWXLOCC}. Identity factors are omitted, and
$\norm{\cdot}_2$ is the Hilbert--Schmidt norm. For $X,Y\succeq0$ and $t>0$ let $m_t(X,Y)$ be the minimum of
$\norm{(I-Z)X^{1/2}}_2^2+t\norm{Y^{1/2}Z}_2^2$ over all operators $Z$. Then
\begin{equation}\label{eq:difference}
 I(A:B|R)=\int_0^\infty\bigl(m_t(\rho_{BR},\varphi)-m_t(\rho,\rho_{AR})\bigr)\frac{\dd t}t .
\end{equation}
There are minimizers $Z_t$ for $m_t(\rho_{BR},\varphi)$ that tend to the projection onto the support of $\rho_{BR}$ as
$t\to0$ and to zero as $t\to\infty$, and $\int_0^\infty Z_tZ_t^*\dd t=\mathcal L_\varphi(\rho_{BR})$, where
$\mathcal L_\varphi$ acts on $R$.

For operators $V_z$ on $BR$ the choice $Z=\sum_z(E_z\otimes F_z)V_z$ gives~\cite[Lemma~6.6]{JWXLOCC}
\begin{equation}\label{eq:candidate}
 m_t(\rho,\rho_{AR})\le\sum_z\Bigl(\bigl\lVert(E_z\otimes F_z)^{1/2}(I-V_z)\rho^{1/2}\bigr\rVert_2^2
 +t\tr\bigl[(\alpha_z\otimes F_z)V_zV_z^*\bigr]\Bigr).
\end{equation}
Indeed, if positive semidefinite operators $M_z$ add up to the identity, then $\norm{\sum_zM_zv_z}^2\le\sum_z\langle
v_z,M_zv_z\rangle$ for all vectors $v_z$. The operators $M_z=E_z\otimes F_z$ give the first term. For the second term we
write $\rho_{AR}^{1/2}Z=\sum_zF_z(\rho_{AR}^{1/2}V_z)E_z$ and use the maps $U\mapsto F_zUE_z$ on the space of operators
on $ABR$ with the Hilbert--Schmidt inner product. They are positive semidefinite and add up to the identity, because
$\sum_zE_z^{\mathsf T}\otimes F_z=I$.

We choose $V_z=\sum_x\Pi_{zx}Z_{t/c_{zx}}$ with numbers $c_{zx}>0$ and put
\[
 g_{zx}(t)=\bigl\lVert(E_z\otimes F_z)^{1/2}\Pi_{zx}(I-Z_t)\rho^{1/2}\bigr\rVert_2^2,\qquad
 h_{zx}(t)=\tr\bigl[(\Pi_{zx}\alpha_z\Pi_{zx}\otimes F_z)Z_tZ_t^*\bigr].
\]
The first term in~\eqref{eq:candidate} is $\sum_xg_{zx}(t/c_{zx})$, because the projections $\Pi_{zx}$ are mutually
orthogonal and commute with $E_z\otimes F_z$. The second term is at most $Nt\sum_xh_{zx}(t/c_{zx})$ by the
Cauchy--Schwarz inequality. On the other hand, $m_t(\rho_{BR},\varphi)=\sum_{z,x}g_{zx}(t)+t\tr[\varphi Z_tZ_t^*]$. We
insert this into~\eqref{eq:difference}. Since $g_{zx}$ tends to zero as $t\to0$ and to $p_{zx}$ as $t\to\infty$, we have
\[
 \int_0^\infty\bigl(g_{zx}(t)-g_{zx}(t/c)\bigr)\frac{\dd t}t=p_{zx}\log c,\qquad
 \int_0^\infty h_{zx}(t/c)\dd t=c\,q_{zx}\qquad(c>0).
\]
Moreover, $\int_0^\infty\tr[\varphi Z_tZ_t^*]\dd t=\tr[\varphi\mathcal L_\varphi(\rho_{BR})]=\tr\rho_{BR}=1$. We obtain
\[
 I(A:B|R)\ge\sum_{z,x}\bigl(p_{zx}\log c_{zx}-Nc_{zx}q_{zx}\bigr)+1 .
\]
If $q_{zx}=0<p_{zx}$, then the right-hand side would be unbounded. With $c_{zx}=p_{zx}/(Nq_{zx})$ if $p_{zx}>0$, and
$c_{zx}\to0$ otherwise, we obtain~\eqref{eq:refined}.

\smallskip
\noindent\emph{Step 2. Many copies.} We apply Step~1 to $\rho^{\otimes\ell}$ and to the measurement of all $\ell$ copies of $AB$.
Its outcomes are the sequences $z=(z_1,\dots,z_\ell)$, and we denote the tensor products of the operators belonging to
$z_1,\dots,z_\ell$ again by $\alpha_z$, $\beta_z$ and $\gamma_z$. The left-hand side of~\eqref{eq:refined} is now $\ell
I(A:B|R)$. Let $\beta_z'$ be the sum of the operators $P\beta_zP$ over all spectral projections $P$ of
$\varphi^{\otimes\ell}$. Then $\beta_z'$ commutes with $\varphi^{\otimes\ell}$, and we choose their joint spectral
projections as the $\Pi_{zx}$.

For every $z$ the number of these projections grows at most polynomially in $\ell$. Indeed, $\varphi^{\otimes\ell}$ and
$\beta_z'$ commute with all permutations of the $\ell$ copies of $R$ that do not change the sequence $z$. The operators
with this property form an algebra. It is a tensor product of symmetric powers of the space of operators on $R$, with
one factor for each outcome of the original measurement. Its dimension is therefore at most $N_\ell=(\ell+1)^\kappa$,
where $\kappa$ is the number of these outcomes times the square of the dimension of $R$. The projections $\Pi_{zx}$
belong to this algebra and are linearly independent, so there are at most $N_\ell$ of them.

Let $\lambda_{zx}$ and $b_{zx}$ be the eigenvalues of $\varphi^{\otimes\ell}$ and $\beta_z'$ on the range of $\Pi_{zx}$,
and let $\nu_{zx}=\tr\Pi_{zx}$. By~\eqref{eq:log-derivative}, the operator $\mathcal L_{\varphi^{\otimes\ell}}(\beta_z)$
satisfies
\[
 \Pi_{zx}\mathcal L_{\varphi^{\otimes\ell}}(\beta_z)\Pi_{zx}=\lambda_{zx}^{-1}\Pi_{zx}\beta_z\Pi_{zx}
 =\lambda_{zx}^{-1}b_{zx}\Pi_{zx} .
\]
Since $\nu_{zx}b_{zx}\le\tr\beta_z$, we obtain
\[
 q_{zx}=\frac{b_{zx}}{\lambda_{zx}}\tr[\Pi_{zx}\alpha_z]\le\frac{\tr\alpha_z\tr\beta_z}{\lambda_{zx}\nu_{zx}} .
\]
The map $Y\mapsto\sum_x\nu_{zx}^{-1}\tr[\Pi_{zx}Y]\,\Pi_{zx}$ is positive and preserves the trace and the identity, so
it does not decrease the entropy. For $Y=\gamma_z$ this means that
$\sum_xp_{zx}\log(\nu_{zx}/p_{zx})\ge-\tr\gamma_z\log\gamma_z$. Moreover,
$\sum_xp_{zx}\log p_{zx}\ge p_z\log(p_z/N_\ell)$, because the sum has at most $N_\ell$ terms. Hence
\begin{align*}
 \sum_xp_{zx}\log\frac{p_{zx}}{q_{zx}}
 &\ge\sum_xp_{zx}\log\frac{p_{zx}\nu_{zx}\lambda_{zx}}{\tr\alpha_z\tr\beta_z}\\
 &\ge p_z\log\frac{p_z^2}{N_\ell^2\tr\alpha_z\tr\beta_z}-\tr\gamma_z\bigl(\log\gamma_z-\log\varphi^{\otimes\ell}\bigr) .
\end{align*}
We sum over $z$ and use~\eqref{eq:reference} for $\rho^{\otimes\ell}$. Then~\eqref{eq:refined} yields
\[
 \ell I(A:B|R)\ge\sum_zp_z\log\frac{p_z}{\tr\alpha_z\tr\beta_z}-\ell I(R:T)-3\log N_\ell .
\]
The sum on the right-hand side is $\ell D(p\Vert q)$, where $p$ and $q$ are the distributions for one copy. We divide by
$\ell$ and let $\ell\to\infty$. Since $(\log N_\ell)/\ell\to0$, the lemma is proved.
\end{proof}

\section{The completely dephasing channel}\label{app:dephasing}

In this appendix we prove Proposition~\ref{prop:dephasing}, the claim about the dephasing channel in Remark~\ref{rem:ppt},
and the lower bound in Proposition~\ref{prop:weak}. The main idea is to condition on the inputs and the outputs of the
channel, which can be replaced by classical labels.

\begin{proof}[Proof of Proposition~\ref{prop:dephasing}]
The systems $\bar A$ and $B$ have dimension $M^2$, and the normalized Choi matrix is
$J^{\mathcal N}=M^{-2}\sum_{x=1}^{M^2}|xx\rangle\langle xx|$. The channel is entanglement breaking, so the state of
$A\bar B$ after decoding is separable. Its overlap with $\Phi$ is at most $1/M$. This value is reached if
one measures $A$ in the computational basis, sends the result as one of $M$ basis states, and prepares it
again. Hence $F^*=1/M$.

\smallskip
\noindent\emph{Step 1. Conditioning on the labels.}
Let $\sigma$ be feasible for $\SDP_n$. If we dephase $\bar A$ and $B_1,\dots,B_n$ in the computational basis, then $\sigma$
remains feasible and the objective does not change. We may thus describe these systems by classical labels $X$ and
$Y_1,\dots,Y_n$ with values in $\{1,\dots,M^2\}$. The second constraint in~\eqref{eq:coding-constraints} says that after
discarding $\bar B_i$ the label $Y_i$ is uniform and independent of all other systems, including $A\bar A$. In
particular, $\Pr(X=x,Y_1=\dots=Y_n=x)=M^{-2n}\Pr(X=x)$. For $\Pr(X=x)>0$ let $\rho^x$ be the state of $A\bar
B_1\cdots\bar B_n$ conditioned on $X=Y_1=\dots=Y_n=x$. It is a density matrix that is invariant under permutations of
$\bar B_1,\dots,\bar B_n$. If $\bar B_n$ is discarded, then $Y_n$ is independent of the remaining systems, and the condition
$Y_n=x$ can be dropped. Repeating this for $\bar B_{n-1},\dots,\bar B_2$ shows that $\rho^x_{A\bar B_1}$ is the state
conditioned on $X=Y_1=x$ only. Therefore~\eqref{eq:fidelity} becomes
\begin{equation}\label{eq:label-average}
 F(\sigma_{A\bar AB_1\bar B_1})=M^2\sum_x\Pr(X=x,Y_1=x)\tr(\Phi\rho^x_{A\bar B_1})
 =\sum_x\Pr(X=x)\tr(\Phi\rho^x_{A\bar B_1}).
\end{equation}

\smallskip
\noindent\emph{Step 2. The upper bound.}
Every density matrix $\rho$ on $A\bar B_1\cdots\bar B_n$ that is invariant under permutations of
$\bar B_1,\dots,\bar B_n$ satisfies
\begin{equation}\label{eq:max-overlap}
 \tr(\Phi\rho_{A\bar B_1})\le\frac1M+\frac{M-1}{Mn},
\end{equation}
see also~\cite[Theorem~III.8]{JV}. To prove this, let $V_i$ be the isometry that inserts the maximally entangled vector
$|\phi\rangle$ in the systems $A\bar B_i$ and acts as the identity on the other $n-1$ systems. Then $V_iV_i^*$ is
the projection $\Phi_{A\bar B_i}\otimes I$. For $i\ne j$ the operator $V_i^*V_j$ is $1/M$ times a permutation of the
systems. With $V=(V_1,\dots,V_n)$ the norm of $VV^*=\sum_iV_iV_i^*$ is equal to that of
$V^*V=(V_i^*V_j)_{i,j}$, which is at most $1+(n-1)/M$. By symmetry $n\tr(\Phi\rho_{A\bar
B_1})=\tr\bigl(\rho\sum_iV_iV_i^*\bigr)$, and~\eqref{eq:max-overlap} follows. Together with~\eqref{eq:label-average}
this proves the upper bound for $\SDP_n$.

\smallskip
\noindent\emph{Step 3. The lower bound.}
Equality in~\eqref{eq:max-overlap} holds for the density matrix $\rho^*$ that is obtained from
Example~\ref{ex:singlet} by discarding $n-1$ copies of $A$. Let $U_1,\dots,U_{M^2}$ be the unitary operators
$U_{r,s}|j\rangle=e^{2\pi\mathrm isj/M}|j+r\bmod M\rangle$ in some order. We choose independent and uniform labels
$X,Y_1,\dots,Y_n$, store them in $\bar A,B_1,\dots,B_n$, and apply $U_X$ to $A$ and $\overline U_{Y_i}$ to $\bar B_i$ in the
state $\rho^*$. The result is invariant under permutations of the copies of $B\bar B$. Averaging over $X$ makes
$A$ maximally mixed and independent of all copies of $B\bar B$. If $\bar B_i$ is discarded, the state no longer depends on
$Y_i$. Thus both constraints in~\eqref{eq:coding-constraints} hold. For $X=Y_1$ the operator
$U_X\otimes\overline U_X$ leaves $|\phi\rangle$ invariant, and~\eqref{eq:label-average} gives the value
$\frac1M+\frac{M-1}{Mn}$.
\end{proof}

If $\sigma$ also has a positive partial transpose, then the same holds for the states $\rho^x_{A\bar B_1}$
in~\eqref{eq:label-average}, and their overlap with $\Phi$ is at most $1/M$. This proves the claim in
Remark~\ref{rem:ppt}.

\begin{proof}[Proof of the lower bound in Proposition~\ref{prop:weak}]
Let $M=2$ and let $\bar A$ and $B$ have the basis labels $0,1,2,3$. We define a distribution of classical labels.
Let $Y_1,\dots,Y_n\in\{0,1,2,3\}$ and $A\in\{0,1\}$ be independent and uniform, and let
$\bar B_i=\lfloor Y_i/2\rfloor$. Let $N_j$ be the number of indices $i$ with $Y_i=j$. Finally, let $X$ be the more
frequent of the two values $2A$ and $2A+1$ among $Y_1,\dots,Y_n$, and $X=2A$ if both are equally frequent. The
corresponding diagonal density matrix is invariant under permutations of the copies of $B\bar B$. Without $X$, the bit
$A$ is uniform and independent of all copies of $B\bar B$, and without $A$ and $X$, these copies are independent
with uniform $Y_i$. Hence the first constraint in~\eqref{eq:coding-constraints} and the weaker
constraint~\eqref{eq:weak-condition} hold.

If $X=Y_1$, then $\bar B_1=A$, and the overlap with $\Phi$ is $\frac12$. By symmetry the objective is
\[
 4\cdot\tfrac12\Pr(X=Y_1)=\frac2n\,\E\max\{N_0,N_1\}=\frac1n\,\E\bigl(N_0+N_1+|N_0-N_1|\bigr)
 =\frac12+\frac1n\,\E|N_0-N_1| .
\]
Each index contributes $1$, $-1$ or $0$ to $N_0-N_1$ with probabilities $\frac14,\frac14,\frac12$. Hence
$N_0-N_1$ has the distribution of $\operatorname{Bin}(2n,\frac12)-n$, and
$\E|N_0-N_1|=n4^{-n}\binom{2n}{n}$. This proves the claim.
\end{proof}

\begingroup
\raggedright
\renewcommand{\bibliofont}{\linespread{1}\fontsize{9}{10.5}\selectfont}
\bibliographystyle{amsplain}
\bibliography{references}
\endgroup
\end{document}